\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[section]{placeins}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,decorations.pathreplacing}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\crefname{claim}{Claim}{Claims}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{appendix}{Appendix}{Appendices}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\eps}{\varepsilon}
\newcommand{\Net}{\mathcal{N}}
\newcommand{\anc}{\operatorname{anc}}
\newcommand{\up}{\operatorname{up}}
\newcommand{\len}{\operatorname{len}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\OPTp}{\OPT_{\mathrm{path}}}
\newcommand{\plen}{\operatorname{plen}}
\newcommand{\Left}{\mathsf{L}}
\newcommand{\Right}{\mathsf{R}}
\newcommand{\term}{\diamond}
\newcommand{\Hc}{\mathcal{H}}
\newcommand{\Lc}{\Lambda}
\newcommand{\Dom}{D}
\newcommand{\Cexc}{C_{\mathrm{exc}}}
\newcommand{\Csrc}{C_{\mathrm{src}}}
\newcommand{\Bad}{\mathrm{Bad}}
\newcommand{\Exc}{E}
\newcommand{\jlo}{j_{\mathrm{lo}}}
\newcommand{\jtop}{j_{\mathrm{top}}}
\usepackage{url}
\DeclareUrlCommand\lean{\urlstyle{tt}}

\title{A Constant-Competitive Algorithm for Online Metric TSP}
\author{Jakub Tarnawski\\[2pt] Microsoft Research\\[2pt] \texttt{jatarnaw@microsoft.com}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
In \emph{online metric TSP}, points of a metric space arrive one at a time, and an algorithm must maintain a tour, that is, a cyclic ordering, of all points that have arrived so far. Each arriving point is inserted between two consecutive points of the current tour, and the relative order of the earlier points must stay unchanged. The goal is to keep the length of the tour within a small factor of the length of a shortest tour through the same points; the worst case of this factor is the \emph{competitive ratio}. Insertion algorithms of this kind were analyzed by Rosenkrantz, Stearns, and Lewis in 1977, who showed that inserting every point where it increases the length of the tour the least gives competitive ratio $O(\log n)$ for $n$ points. Later work showed that this greedy rule cannot do better than $\Omega(\log n/\log\log n)$ and asked whether any online algorithm achieves a constant competitive ratio. This question has remained open.

\textbf{We give the first constant-competitive algorithm for online metric TSP. Our algorithm is simple, deterministic, and polynomial-time.} It groups the points into a hierarchy of well-separated clusters at geometrically decreasing distance scales and visits the points in the order of a left-to-right traversal of the resulting tree. To analyze the algorithm, we view a shortest tour as a curve and use ideas from the analyst's traveling salesman theorem of Jones: roughly speaking, a curve of finite length can be far from a straight line only at few places and scales.

Using the same ideas, we show that in the more restrictive \emph{array model}, where every point must be placed upon arrival into an empty cell of an array and the occupied cells are visited from left to right, an array of $n^{1+\delta}$ cells suffices for a constant competitive ratio, for every fixed $\delta>0$. With $n^{1+o(1)}$ cells this was known to be impossible for deterministic algorithms, and we show that it is also impossible for randomized algorithms. As a byproduct of our analysis, we also prove a conjecture of David and Schul on a version of Jones's theorem in metric spaces. Finally, we show that no randomized online algorithm is better than $2$-competitive.

All these results have been formally verified in the Lean proof assistant.
\end{abstract}

\vspace{3ex}
\noindent{\small\textbf{AI Disclosure.}\quad The human author has tried to solve the problem since ICALP in July 2026 (inspired by the talk on~\cite{APV26tsp}), using a custom harness involving multiple frontier models from OpenAI, Anthropic and Google. After GPT 6.3 Astra was added to the harness, it managed to find an initial $O(\log\log n)$-competitive algorithm, building on some ideas developed by the harness earlier. Subsequent interactive research with GPT 6.3 Astra led to a simplified and constant-competitive algorithm, with an 11-page but very terse writeup. GPT 6.2 Sol was then used to create a Lean formalization of this. A much improved writeup was produced by Claude Opus 5.5, asked to trace the Lean proof and write a paper based on it.
A round of multi-model reviews (GPT~6.3 Astra, Gemini Carbon~4, Claude Opus~5.5) led to improvements in attribution and presentation.
During this round, GPT~6.3 Astra proposed (unprompted) the array result (\cref{thm:array}), the proof of the David--Schul conjecture (\cref{thm:ds}), and the randomized lower bound (\cref{thm:lower}).
These were then added in the same way as before (GPT Astra writeup, Lean formalization, Claude Opus paper writing from Lean).
Claude Opus~5.5 suggested the Steiner tree corollary (\cref{cor:steiner}).
In two more similar rounds, more improvements and new results were added, in particular the randomized space lower bound (\cref{thm:space-lower}).
The environment used to access all the above models was GitHub Copilot.\par}

\newpage
\enlargethispage{5\baselineskip}
\tableofcontents
\newpage

\section{Introduction}
\label{sec:intro}

The traveling salesperson problem (TSP) asks for a shortest closed tour through a given set of points. In many settings the points are not known in advance: customers place orders, sensors report events, or new locations become relevant, one after another, and a tour through all points seen so far has to be maintained at all times. Perhaps the most natural way to maintain such a tour is by \emph{insertion}. When a new point arrives, it is spliced into the current tour between two consecutive points. Insertion heuristics are among the oldest and most widely used methods for constructing tours~\cite{RSL77}. An insertion changes the tour as little as any update can: it deletes one edge and adds two, and it never changes the relative order of the points that were already there.

This paper is about the best possible quality of a tour that is maintained in this way, when nothing is known about the future. We call this problem \emph{online metric TSP}; it is defined formally below. Rosenkrantz, Stearns, and Lewis~\cite{RSL77} showed in 1977 that insertions can keep the tour within a factor $O(\log n)$ of optimal, where $n$ is the number of points, and in the almost fifty years since, no better guarantee has been known for general metric spaces. We give the first constant-competitive algorithm for online metric TSP: a deterministic polynomial-time algorithm that keeps its tour within a constant factor of optimal at all times, in every metric space. The same approach gives a constant competitive ratio even when the points must be stored in an array with only polynomially many cells, and it proves a conjecture of David and Schul on the geometry of curves in metric spaces.

\subsection{The problem}
\label{sec:problem}

Let $(M,d)$ be a metric space. A \emph{tour} of a finite multiset of points is a cyclic ordering $(y_1,\dots,y_k)$ of it; its length is $\len(y_1,\dots,y_k)=\sum_{i=1}^{k} d(y_i,y_{i+1})$, where $y_{k+1}=y_1$. We write $\OPT(Y)$ for the length of a shortest tour of a finite multiset $Y$. Similarly, a \emph{path} through $Y$ is a linear ordering $(y_1,\dots,y_k)$ of it, of length $\sum_{i=1}^{k-1}d(y_i,y_{i+1})$, and $\OPTp(Y)$ is the length of a shortest path through $Y$. Deleting one edge of a tour gives a path, and closing a path into a tour at most doubles its length, so $\OPTp(Y)\le\OPT(Y)\le2\,\OPTp(Y)$.

In \emph{online metric TSP}, requests $x_1,x_2,x_3,\dots\in M$ arrive one at a time. After the arrival of $x_t$, an online algorithm has to maintain a tour $T_t$ of $\{x_1,\dots,x_t\}$. The first tour $T_1$ consists of $x_1$ alone. When $x_t$ arrives ($t\ge 2$), the algorithm learns the distances from $x_t$ to $x_1,\dots,x_{t-1}$, and it must form $T_t$ from $T_{t-1}$ by inserting $x_t$ into one of the gaps between two cyclically consecutive points of $T_{t-1}$. The decision is irrevocable: all later tours keep the relative cyclic order of $x_1,\dots,x_t$ as it is in $T_t$. Inserting $y$ between consecutive points $x$ and $z$ increases the length of the tour by
\[
  d(x,y)+d(y,z)-d(x,z),
\]
the amount by which the detour through $y$ is longer than going directly from $x$ to $z$.

An online algorithm is \emph{$c$-competitive} if $\len(T_t)\le c\cdot \OPT(x_1,\dots,x_t)$ for every metric space, every sequence of requests, and every $t\ge1$. The infimum of such $c$ is its \emph{competitive ratio}. This is the usual notion of competitive analysis~\cite{ST85,BE98}. The algorithm knows neither the metric space nor the future requests, and it does not know how many requests will come; the guarantee must hold after every arrival. Requests may repeat.

The choice of the gap is unrestricted: the new point may be inserted anywhere. When we want to stress this, we speak of online metric TSP \emph{with arbitrary insertions}. A more restrictive version is the \emph{array model} of Abrahamsen, Bercea, Beretta, Klausen, and Kozma~\cite{ABBKK24}. There the number $n$ of requests is known in advance, and the algorithm has an array of $m\ge n$ cells. Every request must be placed, upon arrival, into an empty cell, and it stays there forever. The cost is the length of the path that visits the occupied cells from left to right. In~\cite{ABBKK24} and the work that followed it, the cost of the final array, after all $n$ arrivals, is compared with $\OPTp(x_1,\dots,x_n)$. For our algorithm (\cref{thm:array}) we compare the cost after every arrival with $\OPTp(x_1,\dots,x_t)$, which is a stronger guarantee, and our lower bound for the array model (\cref{thm:space-lower}) holds for the final array. An algorithm in the array model maintains a path that changes only by insertions. Conversely, with $m=2^n$ cells every insertion algorithm for paths can be simulated, by placing every new point in the middle of the free cells between its two neighbors. Bertram~\cite{Ber25} uses the name online metric TSP for the array model with $m=n$ cells, and Azar, Panigrahi, and Vardi~\cite{APV26tsp} for the array model with the number $m$ of cells as a parameter. In their terms, online metric TSP with arbitrary insertions is the case of unlimited space, which they call ``the classical setting where arbitrary insertions are allowed''~\cite{APV26tsp}.

In the literature, the name ``online TSP'' is also used for a different problem, introduced by Ausiello, Feuerstein, Leonardi, Stougie, and Talamo~\cite{AFLST01}, in which a server travels through a metric space to serve requests released over time, and the goal is to minimize the completion time. We do not consider that problem here, and its lower bounds do not apply to ours. For example, on the real line its optimal competitive ratios are about $1.64$ for the closed version and about $2.04$ for the open version~\cite{BHDHLMSSS21}, whereas our problem is trivial on the line, as we explain next.

On the real line, online metric TSP is easy: an algorithm can keep the points sorted, and a sorted tour is optimal. The question is whether general metric spaces can also be ``sorted online'' at a constant loss.

\subsection{Previous work}
\label{sec:previous}

\paragraph{Insertion heuristics.}
Rosenkrantz, Stearns, and Lewis~\cite{RSL77} analyzed a family of TSP heuristics in which points are inserted one at a time, each at the position that increases the length of the tour the least. If the heuristic may choose the order of insertion (as in \emph{nearest insertion} and \emph{cheapest insertion}), the final tour is at most twice as long as an optimal one. For \emph{farthest insertion}, which also chooses the order, the best known upper bound is about $\log_2 n$~\cite{Hur23}, and the best known lower bound is $6.5$, for instances that are not Euclidean~\cite{Hur92}. If the order is arbitrary (\emph{arbitrary insertion}), they proved that the tour is at most $\lceil\log_2 n\rceil+1$ times longer than optimal, where $n$ is the number of points; Hurkens~\cite{Hur23} slightly improved this bound, to a piecewise linear interpolation of $\log_2(n-1)$. The minimum-increase position depends only on the current tour and on the distances from the new point to the old ones. Arbitrary insertion is therefore an online algorithm in the above sense, and this was the first $O(\log n)$-competitive algorithm for online metric TSP. Rosenkrantz, Stearns, and Lewis asked whether arbitrary insertion is in fact always within a constant factor of optimal. Bafna, Kalyanasundaram, and Pruhs~\cite{BKP94} and Azar~\cite{Aza94} answered this negatively: there are inputs, even in the Euclidean plane, on which arbitrary insertion produces tours that are $\Omega(\log n/\log\log n)$ times longer than optimal. Azar also showed that inserting the points in a uniformly random order, still at minimum-increase positions, can lose a factor of $\Omega(\log\log n/\log\log\log n)$. Bafna, Kalyanasundaram, and Pruhs studied insertion methods in connection with a question of Imase and Waxman~\cite{IW91} about maintaining short trees online with few changes per new point (see below). They asked whether a constant-factor approximate tree or tour can be maintained in the Euclidean plane with only one edge deletion per new point, and how many deletions are needed in general metric spaces~\cite[Section~3]{BKP94}. For a tour, one edge deletion per new point means exactly an insertion: the tour has one more edge after the arrival, so the two edges at the new point must replace the deleted edge.

\paragraph{Online Steiner tree.}
An $O(\log n)$-competitive algorithm for online metric TSP also follows from the work of Imase and Waxman~\cite{IW91} on the online Steiner tree problem. In that problem every arriving point must be connected to the earlier points by new edges, and edges can never be removed. Imase and Waxman showed that connecting each point to its nearest predecessor is $O(\log n)$-competitive, and that no online algorithm for Steiner tree can be better than $\Omega(\log n)$-competitive (see also Alon and Azar~\cite{AA93} for the Euclidean plane). Inserting each new point $x$ into a tour right next to its nearest predecessor $p$ costs at most $2d(p,x)$, by the triangle inequality. The greedy Steiner tree algorithm therefore gives an $O(\log n)$-competitive algorithm for online metric TSP. This rule, known as arbitrary addition, can indeed lose a factor of about $\log_2 n$, as shown by Hurkens~\cite{Hur23}. The lower bound for Steiner tree, however, does not carry over: a Steiner tree has to keep every edge it ever bought, while an insertion into a tour deletes the edge that it splits. Whether this weaker commitment can be exploited has been open.

Constant competitive ratios become possible if edges may be exchanged after an arrival. For Steiner trees, Imase and Waxman gave an algorithm that stays within a constant factor of the optimum with $O(n^{3/2})$ edge exchanges in total over $n$ arrivals, and they asked whether a constant number of exchanges per arrival suffices~\cite{IW91} (see also~\cite[Section~1]{MSVW16}). Megow, Skutella, Verschae, and Wiese~\cite{MSVW16} showed that this is possible for online minimum spanning tree and TSP with an amortized bound on the number of exchanges; for TSP their competitive ratio is $2+\eps$, with $O(\eps^{-1}\log\eps^{-1})$ exchanges per arrival on average~\cite[Theorem~5.6]{MSVW16}. Gu, Gupta, and Kumar~\cite{GGK16} showed it for Steiner tree with a single exchange per arrival in the worst case, which answers the question of Imase and Waxman, and that of Bafna, Kalyanasundaram, and Pruhs for trees. Megow, Skutella, Verschae, and Wiese also showed how to turn spanning trees that are maintained online into tours, losing a factor of $2$ in the competitive ratio and a factor of $4$ in the number of new edges per arrival~\cite[Theorem~5.1]{MSVW16}. Combining the two results gives a constant-competitive online algorithm that maintains a tour by adding at most eight new edges per arrival (see also~\cite[Section~1.3]{BFT24}). Online metric TSP with arbitrary insertions is the most restrictive model of this kind, which Megow, Skutella, Verschae, and Wiese call online TSP without recourse: every arrival adds only the two edges at the new point and removes the single edge that they replace, so the order of the earlier points never changes. Even if the whole input is known in advance, it is not clear how to keep a tour short by insertions alone. Megow, Skutella, Verschae, and Wiese note that shortcutting a short path through all points gives paths through the prefixes of the input that change by insertions, but that these paths need not be short before the end~\cite{MSVW12}.

\paragraph{Online sorting and the array model.}
The problem of \emph{online sorting} was recently introduced by Aamand, Abrahamsen, Beretta, and Kleist~\cite{AABK23}: real numbers from $[0,1]$ arrive one at a time and must be placed into distinct cells of an array, with the goal of minimizing the sum of the differences between consecutive numbers. Abrahamsen, Bercea, Beretta, Klausen, and Kozma~\cite{ABBKK24} generalized it to the array model of online metric TSP described in \cref{sec:problem}. \Cref{tab:array} summarizes the known bounds; they differ in whether the algorithm knows the optimum in advance (in online sorting, the range of the numbers is usually known, which fixes the optimum), in whether only the final array is scored, and in the arrival order. With $m=n$ cells, the optimal competitive ratio is $\Theta(\sqrt n)$; the upper bound for general metric spaces is due to Bertram~\cite{Ber25}, and the lower bound already holds on the line~\cite{AABK23,ABBKK24}. With $m=(1+\eps)n$ cells, polylogarithmic ratios are possible, for online sorting~\cite{APV26sorting} (see also Nirjhor and Wein~\cite{NW26}) and in general metric spaces~\cite{APV26tsp,AABKKT26}. With $m=n^{1+\delta}$ cells, for $\delta=\Omega(\log\log n/\log n)$, no deterministic algorithm is better than $\Omega(1/\delta)$-competitive if the optimum is not known in advance, as shown by Azar, Panigrahi, and Vardi~\cite{APV26tsp}, whereas $O(n\log^2 n)$ cells suffice for a constant ratio in online sorting with a known range~\cite{APV26sorting}. Azar, Panigrahi, and Vardi~\cite{APV26tsp} also pointed out that a constant-competitive algorithm was not known even with unlimited space, that is, with arbitrary insertions, and that no superconstant lower bound was known either. They wrote that ``it is quite possible that setting $m=n^{1+\eps}$ for some constant $\eps>0$ yields an $O(1)$-competitive algorithm''. Our results confirm both: \cref{thm:main} gives a constant competitive ratio with arbitrary insertions, and \cref{thm:array} with $n^{1+\delta}$ cells, for every arrival order. With $n$ cells, by contrast, a logarithmic factor is lost even when the arrival order is random~\cite{Hu26,HPT26}.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}lllll@{}}
\toprule
Cells & Input & Scored & Competitive ratio & Source \\
\midrule
$n$ & metric & final & $\Theta(\sqrt n)$ & \cite{AABK23,ABBKK24,Ber25} \\
$n$ & metric, random order & final & $\Theta(\log n)$ in expectation & \cite{HPT26,Hu26} \\
$n$ & uniform in $[0,1]^d$, $d\ge2$ & final & $O(1)$ in expectation & \cite{Her26} \\
$\gamma n$ & line, optimum known & final & $\Omega(\log n/(\gamma\log\log n))$ & \cite{AABK23} \\
$(1+\eps)n$ & line, optimum known & final & $O(\log^2 n/\eps)$ & \cite{APV26sorting} \\
$(1+\eps)n$ & metric & final & $O(\log^3 n/\eps)$ & \cite{APV26tsp,AABKKT26} \\
$O(n\log^2 n)$ & line, optimum known & final & $O(1)$ & \cite{APV26sorting} \\
$n^{1+\delta}$ & line & final & $\Omega(1/\delta)$ & \cite{APV26tsp}; randomized: \cref{thm:space-lower} \\
$\lfloor n^{1+\delta}\rfloor$ & metric & every prefix & $O(1)$ for fixed $\delta$ & \cref{thm:array} \\
unlimited & metric & every prefix & $O(1)$, and at least $2$ & \cref{thm:main}; \cref{thm:lower} \\
\bottomrule
\end{tabular}
\caption{Results in the array model, for $n$ requests and $m$ cells. Unless stated otherwise, the arrival order is adversarial, the algorithm does not know the optimum in advance, and lower bounds are for deterministic algorithms; the lower bound $2$ holds for randomized algorithms. The column ``Scored'' says whether only the final array is compared with the optimum, or the contents after every arrival. Unlimited space is online metric TSP with arbitrary insertions. Lower bounds on the line hold in metric spaces, and upper bounds in metric spaces hold on the line.}
\label{tab:array}
\end{table}

\paragraph{Universal TSP.}
Another way to avoid reordering is to fix a single order of the whole metric space in advance and to visit every set of requests in the induced order. This is the \emph{universal TSP} problem, studied by Platzman and Bartholdi~\cite{PB89} for the plane via space-filling curves and by Jia, Lin, Noubir, Rajaraman, and Sundaram~\cite{JLNRS05} for general metric spaces. Platzman and Bartholdi showed that their order loses a factor of $O(\log n)$ on every set of $n$ points of the plane, and Bertsimas and Grigni~\cite{BG89} showed that this is tight for their order. For a general metric space with $N$ points, Jia, Lin, Noubir, Rajaraman, and Sundaram constructed universal orders that lose a factor of $O(\log^4N/\log\log N)$, and Gupta, Hajiaghayi, and R\"acke~\cite{GHR06} improved this to $O(\log^2N)$; see also~\cite{SS08,CS24} for tree metrics and grids. Any universal order of a known metric space yields an online algorithm for that space. Universal orders are necessarily weaker, though. Hajiaghayi, Kleinberg, and Leighton~\cite{HKL06} showed that no universal order of the $n\times n$ grid is constant-competitive, and Kravaris~\cite{Kra26} showed that every universal order of the unit square loses a factor of $\Omega(\sqrt{\log n/\log\log n})$ on some sets of $n$ points. For general metric spaces, Gorodezky, Kleinberg, Shmoys, and Spencer~\cite{GKSS10} and Bhalgat, Chakrabarty, and Khanna~\cite{BCK11} constructed metric spaces with $N$ points in which every universal order loses a factor of $\Omega(\log N)$ on some sets of $\Theta(\log N)$ points; Bhalgat, Chakrabarty, and Khanna showed this even for probability distributions over orders. In terms of the number $k$ of requests, this loss is $\Omega(k)$, which is the largest possible up to a constant factor.

\paragraph{Online embeddings.}
An online algorithm could also embed the requests, upon arrival, into a simpler space such as a line or a tree, and follow the order of that space. Online embeddings into trees and ultrametrics were studied by Indyk, Magen, Sidiropoulos, and Zouzias~\cite{IMSZ10}, by Bartal, Fandina, and Umboh~\cite{BFU20}, and by Bhore, Filtser, and T\'oth~\cite{BFT24}. Their distortion must grow with the number of points or with the ratio between the largest and the smallest distance, even for random embeddings~\cite{IMSZ10,BFU20}. Newman and Rabinovich~\cite{NR25} showed that deterministic online embeddings into the line or into trees must have distortion exponential in the number of points on some inputs, even for metrics that embed offline into the line with constant distortion. So committing online to an embedding is costly, while committing online to the order of a tour costs only a constant factor (\cref{thm:main}).

\paragraph{The analyst's traveling salesman theorem.}
Which sets lie on a curve of finite length? Jones~\cite{Jon90} answered this question in the plane, in terms of numbers $\beta$ that measure how far the set is from a line, at every location and scale: a bounded set lies on such a curve if and only if a sum of the squares of these numbers, weighted by the scale, is finite, and then the length of a shortest such curve is comparable to the diameter plus this sum. Okikiolu~\cite{Oki92} extended the theorem to $\R^n$, Schul~\cite{Sch07hilbert} to Hilbert space, and Chousionis, Li, and Zimmerman~\cite{CLZ19} and Li~\cite{Li22} studied Carnot groups, with modified $\beta$-numbers. A general metric space has no lines, and there flatness is measured by defects in the triangle inequality. Hahlomaa~\cite{Hah05} proved, in terms of Menger curvature, that a finite square sum of such metric $\beta$-numbers suffices for a set to be a Lipschitz image of a subset of an interval (see~\cite[Theorem~1.3]{DS21}). For the converse, square sums are not enough in metric spaces, by an example of Schul~\cite[Section~3.3.1]{Sch07survey} (see~\cite[Remark~1.4]{DS21}). David and Schul~\cite[Theorem~A]{DS21} proved that sums with any exponent $p>2$ are bounded by a constant times the length, for connected metric spaces that are doubling, and they conjectured that the doubling assumption is not needed, suggesting that the techniques of Schul's Hilbert-space paper could be used~\cite[Remark~1.6]{DS21}; the conjecture is restated by Badger and McCurdy~\cite[Remark~1.14]{BM23a} and by Krandel~\cite[Section~1.2.3]{Kra25}. The proof in that paper has gaps, which Badger and McCurdy filled~\cite{BM23a,BM23}, see~\cite[Section~1.1 and Appendix~C]{BM23}; Krandel~\cite{Kra25} proposed another fix. Badger and McCurdy also proved necessary conditions with sharp exponents and without doubling assumptions for curves in uniformly convex Banach spaces. In arbitrary metric spaces, Schul~\cite{Sch09} and Azzam and Schul~\cite{AS14} proved quantitative estimates for Lipschitz maps without doubling assumptions, in terms of flatness numbers that are averaged over the parameter domain; these do not control the $\beta$-numbers of balls in the image, which take into account all arcs of the curve through a ball. We prove the conjecture of David and Schul for all connected metric spaces (\cref{thm:ds}), by a different route. We recall this theory in more detail in \cref{sec:flatness}.

\paragraph{Building curves by insertion.}
The other half of these theorems, that sets with small $\beta$-numbers lie on short curves, is proved by constructing a curve through the set, and these constructions insert points one at a time. As Schul explains, Jones's construction is based on farthest insertion~\cite[Section~4]{Sch07hilbert}, and Schul showed that a local version of farthest insertion gives, in Hilbert space, a connected set whose length is at most a constant times that of a minimum spanning tree~\cite{Sch07hilbert}. In metric spaces, Hahlomaa~\cite[proof of Theorem~5.3]{Hah05} inserts the points of nets into a tree with essentially our side rule (\cref{sec:side-intuition}). Badger, Naples, and Vellis~\cite[Section~3.4]{BNV19} order the points of a finer net along an approximating line, oriented by a pair of points of the coarser net, and Ramirez and Vellis~\cite{RV24} showed that such a construction runs in polynomial time for finite sets in Euclidean space. All these constructions are offline: they insert the points in the order of a hierarchy of nets of the whole set, coarse before fine, and they detect in advance where the set is far from a line. An online algorithm must insert the points in their order of arrival, which may bring fine points before coarse ones, and it must commit to every decision before the geometry that would justify it is known. Our analysis therefore takes a different route: it compares the algorithm with an optimal tour, using that a curve of finite length is mostly flat.

\paragraph{Further related work.}
In the array model, random arrival orders and random points have also been studied. If the adversary chooses only the set of points, which then arrive in uniformly random order, then $n$ cells suffice for a final path that is $O(\log n)$ times longer than optimal in expectation, in every metric space, as shown by Hermansen, Platanos, and Tolias~\cite{HPT26}. This is tight even on the line, by a lower bound of Hu~\cite{Hu26} for points drawn independently and uniformly from an interval; Fan and Kang~\cite{FK26} proved matching bounds with high probability. For points drawn independently and uniformly from a square or a cube, $n$ cells suffice for a constant ratio in expectation, as shown by Hermansen~\cite{Her26}, improving a polylogarithmic bound of Kalavas, Platanos, and Tolias~\cite{KPT26}. Bercea, Brodal, Iacono, Kozma, and Panigrahi~\cite{BBIKP26} studied online sorting and TSP with predictions, and Azar, Bhore, Dey, Panigrahi, Vardi, and Zhang~\cite{ABDPVZ26} studied online sorting in which stored numbers may be moved. Aamand, Abrahamsen, Bartlmae, Khan, Kleist, and T\'oth~\cite{AABKKT26} also introduced \emph{online TSP scheduling}, in which every request must be assigned a visit time when it arrives, the visit times of any two requests must differ by at least their distance, and the goal is to minimize the last visit time. They gave an $O(\log^2 n)$-competitive algorithm, and they noted that deterministic algorithms inherit a lower bound of $\Omega(\sqrt{\log n/\log\log n})$ from online strip packing~\cite{AABK23}. A schedule visits the requests in an order that changes only by insertions, along a path whose length is at most the last visit time. By the path version of our result (\cref{sec:result}), committing to an order is therefore strictly easier than committing to visit times, at least for deterministic algorithms.

\subsection{Our results}
\label{sec:result}

\paragraph{Online metric TSP.}
We show that online metric TSP admits a polynomial-time constant-competitive algorithm.

\begin{theorem}[Main Theorem]
\label{thm:main}
There is a deterministic polynomial-time online algorithm for online metric TSP and an absolute constant $C<5\cdot 10^{24}$ such that the following holds. For every metric space $(M,d)$, every sequence of requests $x_1,x_2,\ldots\in M$ (repetitions allowed), and every $t\ge 1$, the tour maintained by the algorithm after the arrival of $x_t$ has length at most $C\cdot\OPT(x_1,\dots,x_t)$.
\end{theorem}

Here \emph{polynomial-time} means that if all distances are rational numbers whose numerators and denominators have at most $B$ bits, then the algorithm decides where to insert $x_t$ using $O(t^3+t\,B^4)$ bit operations, without knowing $B$ or the number of requests in advance. This bound is far from optimal, but it is the one that we verified formally (\cref{sec:lean}). If arithmetic on distances and rounding their logarithms take unit time, the algorithm needs only $O(t)$ operations for the request $x_t$ (\cref{sec:implementation}). This is linear in the size of the input that arrives with $x_t$, namely its $t-1$ distances to the earlier requests.

The algorithm is short enough to state right away.

\begin{center}
\fbox{\begin{minipage}{0.95\textwidth}
\textbf{The algorithm of \cref{thm:main}.}
Let $r_j=(3/2)^j$ for $j\in\Z$. For every earlier request $p$ other than the first one, the algorithm stores a \emph{parent} $\pi(p)$, which is an earlier request, a \emph{birth level} $b(p)\in\Z$, and a \emph{side} $\sigma(p)\in\{\Left,\Right\}$. The first request $\rho$ has no parent, and $b(\rho)=+\infty$. When a new request $x$ arrives, the algorithm does the following.
\begin{enumerate}[leftmargin=*,label=\arabic*.]
\item If $x$ coincides with an earlier request, insert $x$ next to it in the tour, and stop.
\item Let $\ell$ be the smallest integer $j$ such that some earlier request $p$ with $b(p)\ge j$ satisfies $d(p,x)\le r_j$. Let $\pi(x)$ be the oldest request $p$ with $b(p)\ge\ell$ and $d(p,x)\le r_\ell$, and let $b(x)=\ell-1$.
\item Let $c=\pi(x)$. If $c=\rho$, let $\sigma(x)=\Right$. Otherwise let $a=\pi(c)$, let $\sigma(x)=\sigma(c)$ if $d(a,c)\le d(a,x)$, and let $\sigma(x)$ be the side opposite to $\sigma(c)$ if $d(a,c)>d(a,x)$.
\item Insert $x$ into the tour, which is defined as follows. The parent relation makes the distinct requests a tree with root $\rho$. The \emph{subtree} of a request $c$, consisting of $c$ and its descendants, is listed in the following order: first the subtrees of the children $y$ of $c$ with $\sigma(y)=\Left$, in decreasing order of $b(y)$; then $c$; then the subtrees of the children $y$ of $c$ with $\sigma(y)=\Right$, in increasing order of $b(y)$. Children with the same side and the same birth level are taken in their order of arrival. The tour lists the subtree of $\rho$ and returns to $\rho$.
\end{enumerate}
\end{minipage}}
\end{center}

\noindent The new tour arises from the old one by inserting $x$ into one gap (\cref{lem:legal}), so this is an online algorithm in our sense. \Cref{sec:algorithm} describes the algorithm in detail, and \cref{sec:techniques} explains the ideas behind it.

Some remarks are in order.

\begin{itemize}[leftmargin=*]
\item The theorem resolves the question of whether online metric TSP with arbitrary insertions admits a constant competitive ratio, which was raised by Bafna, Kalyanasundaram, and Pruhs~\cite{BKP94} and again by Azar, Panigrahi, and Vardi~\cite{APV26tsp}. In the terms of~\cite{BKP94}, one edge deletion per new point suffices for a constant-factor approximate tour, in every metric space. Together with the earlier results, it separates online metric TSP from online Steiner tree, which is $\Theta(\log n)$-competitive when edges can never be removed~\cite{IW91}, from greedy insertion, which is $\Omega(\log n/\log\log n)$-competitive~\cite{BKP94,Aza94}, and from universal TSP, which can lose a factor that is linear in the number of requests~\cite{GKSS10,BCK11}. Seeing the requests and adapting to them helps, even when every decision is irrevocable.
\item The constant $C$ is huge. Our analysis is designed for simplicity and verifiability rather than for the constant, and we made no attempt to optimize it. On the other hand, no online algorithm, not even a randomized one, is better than $2$-competitive (\cref{thm:lower}), so the optimal competitive ratio is a constant between $2$ and $C$.
\item The theorem also holds for the \emph{path} version of the problem, in which the tour does not return to its starting point. The first request always comes first in our tour, so deleting the edge that returns to it leaves a path that changes only by legal insertions, of length at most $C\cdot\OPT(x_1,\dots,x_t)$. Closing a shortest path into a tour at most doubles its length, so this path is $2C$-competitive.
\item The algorithm is simple and fully explicit (\cref{sec:algorithm}). Its analysis is not; it combines a hierarchical decomposition of the requests with a quantitative description of where a shortest tour is ``straight''. We have verified the proof formally, in the Lean proof assistant (\cref{sec:lean}).
\end{itemize}

\paragraph{Polynomial space.}
Our algorithm may insert a point deep inside its tour, between two points that are very close to each other. In the array model this is expensive: on a line our algorithm sorts the points if the first request is the leftmost one, and keeping $n$ numbers sorted in an array needs exponentially many cells in the worst case (\cref{sec:array}). Nevertheless, the algorithm can serve as a guide for an algorithm in the array model that uses only slightly more than linear space.

\begin{theorem}[Polynomial space]
\label{thm:array}
For every $\delta>0$ there are a constant $C_\delta$ and a deterministic online algorithm in the array model with the following property. For every $n\ge1$, every metric space, and every sequence of $n$ requests $x_1,\dots,x_n$ (repetitions allowed), the algorithm places the requests into the first $\lfloor n^{1+\delta}\rfloor$ cells of the array, and for every $t\le n$, after the arrival of $x_t$ the path through the occupied cells has length at most $C_\delta\cdot\OPTp(x_1,\dots,x_t)$. For every fixed $\delta$, the algorithm runs in polynomial time.
\end{theorem}

The algorithm does not need to know the optimum, and it is competitive after every arrival, not only for the final array. Azar, Panigrahi, and Vardi~\cite{APV26tsp} showed that for every $\delta\ge\Omega(\log\log n/\log n)$, no deterministic algorithm is better than $\Omega(1/\delta)$-competitive with $n^{1+\delta}$ cells. In other words, for every constant $c$, a deterministic algorithm needs $n^{1+\Omega(1/c)}$ cells to be $c$-competitive. We show that the same holds for randomized algorithms, already for the final array (\cref{thm:space-lower}). Hence a constant competitive ratio is possible with $n^{1+\delta}$ cells for every fixed $\delta>0$, but not with $n^{1+o(1)}$ cells, such as $n(\log n)^{O(1)}$ cells. Our dependence of $C_\delta$ on $\delta$ is much worse than $1/\delta$, however. These lower bounds are for algorithms that do not know the optimum in advance. If the algorithm knows the optimum and only the final array is scored, then $O(n\log^2 n)$ cells suffice on a line for a constant ratio~\cite{APV26sorting}. If every prefix is scored, as in \cref{thm:array}, knowing the optimum of the whole input does not help (\cref{sec:lower-space}).

\paragraph{Online Steiner tree with one swap.}
In online Steiner tree, terminals $x_1,x_2,\dots$ of a metric space arrive one at a time, and an algorithm maintains a spanning tree of the terminals received so far, with edges weighted by distances. Its cost is compared with $\OPT_{\mathrm{ST}}(x_1,\dots,x_t)$, the infimum of the costs of all \emph{Steiner trees} of the terminals, that is, of trees whose vertices are finitely many points of the space, including the terminals. If edges can never be removed, the optimal competitive ratio is $\Theta(\log n)$~\cite{IW91}. Gu, Gupta, and Kumar~\cite[Theorem~1.1]{GGK16} showed that a constant competitive ratio is possible if, upon every arrival, the algorithm adds one edge that connects the new terminal to the tree and then performs at most one \emph{swap}: it removes one edge and adds one edge, such that the result is again a spanning tree. The path version of \cref{thm:main} gives an algorithm of this kind with additional structure.

\begin{corollary}[Online Steiner tree with one swap]
\label{cor:steiner}
There is a deterministic polynomial-time online algorithm for online Steiner tree that maintains, after the arrival of $x_t$, a spanning tree of $x_1,\dots,x_t$ of cost at most $2C\cdot\OPT_{\mathrm{ST}}(x_1,\dots,x_t)$, where $C$ is the constant of \cref{thm:main}. Upon the arrival of a new terminal, other than the first one, it adds one edge at the new terminal and performs at most one swap, and the edge added by the swap is also incident to the new terminal; a repeated terminal leaves the tree unchanged. Moreover, the tree is always a path that starts at $x_1$.
\end{corollary}

\begin{proof}
Maintain the path given by the path version of \cref{thm:main}, that is, the tour of the algorithm without the edge that returns to $x_1$, with all copies of a repeated terminal merged into one point; a repeated terminal therefore changes nothing. If a new terminal $x_t$ is inserted between two consecutive points $u,v$ of the path, add the edge $\{u,x_t\}$ and then swap $\{u,v\}$ for $\{x_t,v\}$; the result is the new path. If $x_t$ is inserted in the gap that closes the tour, the new path arises by adding one edge. The cost of the path is at most the length of the tour, which is at most $C\cdot\OPT(x_1,\dots,x_t)$. Finally, every Steiner tree $T$ gives a tour of the terminals of length at most twice its cost: insert the vertices of $T$ one at a time into a tour, each one right after a neighbor in $T$ that is already in the tour, which increases the length by at most twice the length of the edge between them, and then delete the vertices that are not terminals. Hence $\OPT(x_1,\dots,x_t)\le2\,\OPT_{\mathrm{ST}}(x_1,\dots,x_t)$.
\end{proof}

This gives a new proof of the theorem of Gu, Gupta, and Kumar, with a different algorithm and with additional structure. In their algorithm, a new terminal is joined to the closest earlier terminal, so the tree need not be a path, and the swap upon an arrival may carry out a change that was deferred from earlier arrivals, so the edge it adds need not be incident to the new terminal. In the terminology of Megow, Skutella, Verschae, and Wiese~\cite{MSVW16}, our algorithm has budget~$2$: every arrival adds at most two edges, both incident to the new terminal. They observed that paths that change by insertions have budget~$2$, but the paths that they obtain in this way, even when the whole input is known in advance, are short only at the end~\cite{MSVW12}. They asked whether a simple primal algorithm with a small budget, such as their Algorithm Greedy, is constant-competitive~\cite[Section~6]{MSVW16}, and Gu, Gupta, and Kumar asked a related question in their concluding remarks~\cite{GGK16}. \Cref{cor:steiner} gives a primal algorithm with budget~$2$ that is constant-competitive; the algorithm is simple, although its analysis is not. Algorithm Greedy also adds at most two edges per arrival, both incident to the new terminal, but its tree need not be a path, and whether it is constant-competitive remains open.

\paragraph{Lower bounds.}
No online algorithm for online metric TSP is better than $2$-competitive, not even a randomized one against an adversary who fixes the input in advance (\cref{thm:lower}). The hard input consists of points at pairwise distance $1$, followed by the midpoints of all edges of a random Hamiltonian cycle through them. As a warm-up, a five-point example with a single midpoint shows that no deterministic algorithm is better than $5/4$-competitive (\cref{prop:lower-det}). For spanning trees, Megow, Skutella, Verschae, and Wiese proved a lower bound of $2$ for every algorithm that changes a constant number of edges per arrival~\cite[Proposition~4.1]{MSVW16}. In the array model, we extend the space lower bound of Azar, Panigrahi, and Vardi to randomized algorithms: for large $n$, a $c$-competitive randomized algorithm needs more than $n^{1+1/(32c+3)}$ cells (\cref{thm:space-lower}).

\paragraph{Flatness of connected metric spaces.}
The main tool of our analysis is a crude version of the analyst's traveling salesman theorem, at a fixed precision: a curve of finite length is far from a line only at few places and scales (\cref{sec:exceptional}). Its dependence on the precision is mild enough that a version at every precision proves the conjecture of David and Schul mentioned above. We use their $\beta$-numbers. For three points $x,y,w$ of a metric space $Y$, let $\partial_{\min}(x,y,w)$ be the sum of the two shorter side lengths of the triangle $x,y,w$ minus its longest side length. For a closed ball $B=B(z,s)$ of $Y$, with a specified center $z$ and radius $s>0$, let
\[
  \beta_\infty(B)^2=\frac1s\sup\bigl\{\partial_{\min}(x,y,w): x,y,w\in B\bigr\}.
\]
Thus $\beta_\infty(B)=0$ if every three points of $B$ behave like three points on a line, and $\beta_\infty(B)^2\le2$ in general. We write $\Hc^1$ for the one-dimensional Hausdorff measure, normalized so that an interval has measure equal to its length.

\begin{theorem}[The David--Schul estimate without doubling]
\label{thm:ds}
For all $A\ge1$ and $p>2$ there is a constant $C(A,p)$, depending only on $A$ and $p$, with the following property. Let $Y$ be a connected metric space, and for every $i\in\Z$ let $X_i\subseteq Y$ be a set of points with pairwise distances at least $2^{-i}$. Then
\[
  \sum_{i\in\Z}\ \sum_{z\in X_i}\beta_\infty\bigl(B(z,A2^{-i})\bigr)^p\,A2^{-i}\le C(A,p)\,\Hc^1(Y).
\]
\end{theorem}

If the sets $X_i$ are nested $2^{-i}$-nets of $Y$, then the balls $B(z,A2^{-i})$ form a multiresolution family with inflation factor $A$ in the sense of David and Schul~\cite[Definition~2.1]{DS21}. Since a ball of radius $s$ has diameter at most $2s$, \cref{thm:ds} implies the bound of~\cite[Theorem~A]{DS21}, which has $\diam(B)$ in place of the radius, for every connected metric space, with a constant that depends only on $A$ and $p$. David and Schul proved this bound for doubling spaces, with a constant that also depends on the doubling constant, and conjectured that the doubling assumption can be removed~\cite[Remark~1.6]{DS21}. The exponent cannot be lowered to $p=2$~\cite[Remark~1.4]{DS21}. Our proof needs no online algorithm, and nesting and covering properties of the sets $X_i$ play no role; for the analogous theorem in Hilbert space, Schul already observed that nesting is not needed~\cite[Remark~1.4]{Sch07hilbert}. In the same way we remove the doubling assumption from two corollaries of David and Schul: for the numbers that measure how far a ball is from an interval in the sense of Gromov and Hausdorff, which go back to David and Toro~\cite{DT99}, where we also improve the exponent from any $p>2$ to any $q>1$ (\cref{cor:alpha}), and for nets in the Banach space $\ell_\infty$, where the nets need not be nested (\cref{cor:ellinfty}).

\subsection{Overview of the algorithm and of the proof}
\label{sec:techniques}

We now describe the main ideas informally. Precise definitions follow in later sections.

\paragraph{Why logarithmic bounds appear.}
In the analysis of arbitrary insertion~\cite{RSL77}, as in the analysis of the greedy Steiner tree algorithm~\cite{IW91}, the cost paid for a new point is compared with its distance to the nearest earlier point. The points for which this cost is about $r$ form a well-separated set at scale $r$, so an optimal tour must pay $\Omega(r)$ for each of them. Hence the algorithm pays $O(\OPT)$ at each scale. Costs smaller than $\OPT/n$ add up to at most $\OPT$, and no cost exceeds $O(\OPT)$, so only $O(\log n)$ scales matter, and the algorithm pays $O(\OPT\cdot\log n)$ in total. The lower bounds of~\cite{BKP94,Aza94} show that, for greedy insertion, losing a factor for almost every scale is not an artifact of the analysis. To obtain a constant competitive ratio, the decisions at different scales must be coordinated, so that at most scales the tour already has the right shape, and new insertions cost essentially nothing beyond what an optimal tour pays anyway.

\paragraph{The algorithm: a hierarchy laid out from left to right.}
We use distance scales $r_j=(3/2)^j$, $j\in\Z$. The algorithm maintains a hierarchy of \emph{nets}: for every level $j$, a set $\Net_j$ of earlier requests that are more than $r_j$ apart from each other, with $\Net_{j}\supseteq\Net_{j+1}$. This is a standard incremental construction, closely related to the navigating nets of Krauthgamer and Lee~\cite{KL04} and the cover trees of Beygelzimer, Kakade, and Langford~\cite{BKL06}. A new request $x$ is placed at the lowest level $\ell$ at which some point of $\Net_\ell$ is within distance $r_\ell$ of $x$. (The levels with such a point need not form an interval, so $\ell$ is not the level at which a descent from the top first fails; see \cref{sec:alg-desc}.) One of these points becomes the \emph{parent} of $x$ (we take the oldest one), and $x$ joins the nets of all levels below $\ell$. The parent relation forms a tree, and the tour is a left-to-right layout of this tree, defined level by level. For every level $j$, the tour restricted to $\Net_j$ is obtained from the tour restricted to $\Net_{j+1}$ by replacing each point by a short \emph{block}: the point itself, with its children that joined at level $j$ placed immediately to its left and to its right. Children that joined at higher levels (and are therefore farther away from their parent) thus end up farther away from it in the tour, even if they arrive later. This is how the layout copes with fine requests that arrive before coarse ones. For example, if the requests $0$, $100$, $0.01$, $1$ arrive in this order on the line, then the last three all become children of $0$, and they join the nets from the levels $11$, $-12$, and $-1$ downwards, respectively. The tour is $0,0.01,1,100$: the request $1$ arrives after $0.01$, but it is placed farther from $0$, because it joined at a higher level. Any layout of the tree in which every subtree occupies a contiguous part of the tour gives a tour of length at most twice the total length of the tree edges. That total can be $\Theta(\log n)$ times the optimum, even on a line: for the points $0$, $1$, $\frac12$, $\frac14$, $\frac34$, $\frac18,\dots$, added generation by generation, every generation adds at least $\frac12$ to it. Our algorithm visits these points in sorted order (by the argument of \cref{rem:line}), so its tour is optimal. The point of the layout is that consecutive points of the tour can be much closer to each other than to their parents.

The tree alone does not determine the tour: we must decide on which side of its parent $c$ a new point $x$ is placed. A careless decision makes the tour zigzag. Our \emph{side rule} looks at the parent $a$ of $c$. If $x$ is at least as far from $a$ as $c$ is, then $x$ is put on the same side of $c$ as $c$ is of $a$ (``continue in the same direction''); otherwise $x$ is put on the other side (``turn back towards $a$''). This is a comparison that Hahlomaa~\cite{Hah05} used to order the points of a metric space (\cref{sec:side-intuition}). On the real line this is always correct. Suppose $a<c$, so that $c$ is to the right of $a$. Then $x$, which is much closer to $c$ than $a$ is, lies to the right of $c$ exactly when $d(a,x)\ge d(a,c)$. More generally, the rule is correct whenever $a$, $c$, and $x$ lie in a part of the space that looks like a line, as long as the deviation from a line is small compared to $d(c,x)$.

\paragraph{The analysis: comparing with a curve.}
Fix a shortest tour and view it as a closed curve $\gamma$ of length $L=\OPT$ that passes through all requests. This is possible after connecting every two requests by a segment whose length is their distance. The analysis charges every edge of our tour either to a place and scale at which this curve is far from a straight line, or to one of the rare wrong decisions of the side rule. Consider a request $z$ and a level $j$. Call $z$ \emph{regular} at level $j$ if, near $z$ and seen at precision $\eps r_j$ (where $\eps=10^{-8}$), the curve looks like a straight line. This means three things. Every piece of the curve near $z$ is almost a shortest path. All the pieces of the curve near $z$ line up along a common line, in the sense that the curve near $z$ admits a \emph{chart}, a map to $\R$ that distorts distances by at most $\eps r_j$. And the curve near $z$ has no long stretches without requests. Otherwise $z$ is \emph{exceptional} at level $j$. A curve of finite length cannot be exceptional too often. Every bend, every second strand, and every long empty stretch costs the curve length at that scale. We prove that for any choice of sets of exceptional requests that are well separated at their levels, the sum over levels $j$ of $r_j$ times the number of these requests at level $j$ is $O(L)$. This is a crude, constant-threshold version of the analyst's traveling salesman theorem of Jones~\cite{Jon90}. It holds in every metric space and has a short proof that measures the length of the curve at different resolutions.

\paragraph{Charts follow the hierarchy.}
Consider a node $p$ of the tree that joined the nets at level $b$, and that is regular at all levels from $b$ down to some level $j$. Then we can carry a chart of the neighborhood of $p$ down the levels. At level $b$ the chart is oriented so that it agrees with the side that the algorithm chose for $p$; at each lower level it is oriented so that it agrees with the chart one level up. We call $p$ \emph{good} at level $j$ if, in addition, all children of $p$ that joined at level $j-1$ lie on the side of $p$ predicted by this chart. The structural heart of the proof says the following. Suppose that all relevant nodes are good between two levels. Then the ancestors of nearby net points do not cross in the charts, and if three nearby net points appear in this order in a chart and the ancestors of the outer two meet, then the tour visits the middle one between the outer two. Two facts make this work. First, the parent map is monotone with respect to every chart; the proof is simplest for our choice of the oldest candidate as the parent, but separation of the nets would suffice. Second, a good node has at most one child per side at each level; this is where we use that the ratio $3/2$ between consecutive scales is less than $2$.

\paragraph{Wrong decisions are rare.}
The side rule compares $d(a,c)$ with $d(a,x)$. These distances are only known to behave like distances on a line up to an error of order $\eps\, d(a,c)$, so the rule can err when $d(c,x)$ is much smaller than $\eps\,d(a,c)$. We show that every such mistake at level $j$ forces a detour of size about $r_j$ in a polygon inscribed in the curve $\gamma$. A credit argument shows that the total size of these detours is at most a constant times the length of the polygon, which is at most about $L$. Consequently, the sum over all nodes of $r_j$, taken at the highest level $j$ at which the node makes a mistake, is at most $5L$.

\paragraph{Charging the tour to exits.}
Finally, consider an edge $\{x,y\}$ of our tour, of length about $r_s$. Climb the hierarchy from level $s$. If, near the ancestors of $x$, the curve were regular and all nodes were good up to the level where the ancestors of $x$ and $y$ meet, then by the structural fact the tour would have visited some net point between $x$ and $y$, contradicting that $x$ and $y$ are adjacent in the tour. Hence there is a level $j$ such that the ancestors of $x$ and $y$ at level $j-1$ are still different (the edge \emph{exits}), and some \emph{culprit} lies within distance $O(r_j)$ of the ancestor of $x$ at level $j-1$: an exceptional request, or a node that is not good. We charge the edge, whose length is $O(r_j)$, to this ancestor. Charging the edges of a tour to nodes of a hierarchy that separate their endpoints is also how Azar, Panigrahi, and Vardi~\cite[Lemma~10]{APV26tsp} and Aamand, Abrahamsen, Bartlmae, Khan, Kleist, and T\'oth~\cite[Claim~6.3]{AABKKT26} bound the cost of their tours. They charge every edge to the least common ancestor of its endpoints, which costs a constant times the optimum at every level of the hierarchy, and hence a logarithmic factor in total. We charge an edge only at a level near a culprit. Different edges are charged to different ancestors, so the charged points at each level are well separated, and they all lie near culprits. A packing argument for curves, based on the Hausdorff measure of the curve at different scales, shows that a curve of length $L$ cannot come close to many well-separated points near few culprits, at many scales. The total weight of the culprits is $O(L)$ by the two budgets above. Hence the tour has length $O(L)$.

\paragraph{Polynomial space.}
For \cref{thm:array} we run the algorithm of \cref{thm:main} on the side, as a \emph{guide}, and we follow its order only approximately. The array is organized as a tree of intervals that mirrors the hierarchy of the guide, $g$ levels at a time for a large constant $g$. The interval of a node $p$ at level $j$ is divided into $O(r_g)$ equal slots, one for each possible position of a descendant $u$ of $p$ at level $j-g$. The descendant is placed into the slot determined by its distance to $p$, on the side of $p$ given by the guide. If two descendants of $p$ prefer slots in the wrong order, then the path of the guide through the descendants of $p$ makes a detour comparable to the width of a slot. We charge all descendants of such a node, and these detours, added up over the levels, are paid for by the length of the guide itself. One step of the array tree reduces the scale by the factor $r_g=(3/2)^g$, while it divides an interval into only $O(r_g)$ slots. So an array tree that distinguishes scales over a factor of $N$ needs only $N^{1+O(1/g)}$ cells. A few overflow slots in every interval resolve collisions. Allocating fixed slots and sending the overflow to an ancestor resembles the composite trees of Azar, Panigrahi, and Vardi for online sorting~\cite[Section~4]{APV26sorting}; the difference is that a metric space has no coordinates, and the slots are determined by distances and by the sides given by the guide. As in their work, the scale of the optimum and the number of requests at each scale are guessed online, in epochs and batches~\cite[Section~7]{APV26sorting}.

\paragraph{The David--Schul estimate.}
The estimate for exceptional sites holds at a fixed precision $\eps$. In \cref{sec:precision} we show that at precision $2^{-m}\eps$, the weighted number of sites whose neighborhood has no chart is $O((m+1)2^mL)$. To prove \cref{thm:ds}, take finitely many of the balls, a triple of points witnessing the $\beta$-number of each, and a tour through all these points; in a connected space there is such a tour of length at most $8\Hc^1(Y)$. If $\beta_\infty(B)^2>2^{-m}$, then the neighborhood of the center of $B$ on the tour curve has no chart at precision $2^{-m}\eps$ times the radius, so the balls with $\beta_\infty(B)^2\approx2^{-m}$ have total radius $O((m+1)2^m\Hc^1(Y))$. Their contribution to the sum in \cref{thm:ds} is $O(2^{-mp/2}(m+1)2^m\,\Hc^1(Y))$, and these contributions have a finite sum exactly when $p>2$. Grouping the balls by the size of their $\beta$-numbers and summing over the groups is also the structure of the proof of David and Schul~\cite{DS21} for doubling spaces. The new ingredient is the estimate at each precision, which holds without doubling. David and Schul use the doubling property to split the balls of each scale into a bounded number of families of well-separated balls, and to count the balls at the largest scales~\cite[Lemmas~3.1 and~3.4]{DS21}. In our proof, the role of doubling is played by a packing lemma along the curve (\cref{lem:enlargement}). A ball can contain arbitrarily many separated points of the curve, but each of them starts a short piece of the curve, and these pieces make the Hausdorff measure of the curve at the resolution of the points much larger than at the resolution of the ball. Summed over all scales, these differences telescope to at most a constant times the length of the curve.

\paragraph{Relation to prior techniques.}
Several ingredients come from previous work. The hierarchy of nets is the incremental construction of cover trees~\cite{BKL06}, as in the online nets of Bhore, Filtser, and T\'oth~\cite{BFT24}. Laying out a hierarchy from left to right is how universal tours are built~\cite{PB89,JLNRS05}. The side rule is a comparison of distances that Hahlomaa~\cite{Hah05} and Fässler and Violo~\cite{FV25} used to order the points of metric spaces. The estimates for exceptional sites are a coarse version of the analyst's traveling salesman theorem~\cite{Jon90,DS21}. Charging the edges of a tour to nodes of a hierarchy that separate their endpoints is the approach of Azar, Panigrahi, and Vardi~\cite{APV26tsp} and of Aamand, Abrahamsen, Bartlmae, Khan, Kleist, and T\'oth~\cite{AABKKT26}. In the array model, fixed slots with overflow follow the composite trees of Azar, Panigrahi, and Vardi~\cite{APV26sorting}. What is new is an online layout that is compatible with these geometric tools. Children are ordered by their birth levels, so that fine requests may arrive before coarse ones. The side rule is applied online at every node, without knowing whether the space looks like a line there, and its mistakes are paid for by a credit argument on a polygon inscribed in the optimal tour (\cref{sec:mistakes}). The orientations of charts are transported through the hierarchy (\cref{sec:orientation}), and edges are charged only near culprits, with a packing lemma along the curve in place of a doubling assumption (\cref{sec:exceptional,sec:main}). The same packing lemma, applied at every precision, proves the conjecture of David and Schul (\cref{sec:ds}).

\subsection{Formal verification}

We have formalized all results of this paper in the Lean~4 proof assistant~\cite{MU21} with the Mathlib library~\cite{Mathlib20}: all theorems, propositions, lemmas, and corollaries, the mathematical claims made in remarks, and the numerical values of the constants. For the Main Theorem, the formalization shows that, for every metric space and every request sequence, the algorithm performs legal insertions and maintains a tour whose length is at most $C$ times the length of every tour of the same requests, after every arrival, including repeated requests. For \cref{thm:array} it shows the corresponding statement for the array algorithm, with exactly one write into a previously empty cell per arrival. For both algorithms it also verifies that an implementation with exact rational arithmetic produces the same output with a polynomial number of bit operations, and for the algorithm of \cref{thm:main} that an implementation in the unit-cost model needs $O(t)$ operations for the $t$-th request. For the lower bounds, it models a randomized algorithm as a probability distribution over deterministic algorithms. This paper follows the formal proofs closely, including the values of all constants. The formalization is available at \url{https://github.com/dj3500/online-tsp-lean}. \Cref{sec:lean} summarizes it, and the README of the repository lists the corresponding Lean declarations for every result of this paper.

\subsection{Organization}

\Cref{sec:prelim} collects notation and the tools from previous work that we use: hierarchical nets, the representation of a tour as a curve, Hausdorff measures at a given scale, and the notion of flatness behind the analyst's traveling salesman theorem. \Cref{sec:algorithm} presents the algorithm for arbitrary insertions and its basic properties, and \cref{sec:analysis} proves \cref{thm:main}; its first part, \cref{sec:overview}, explains the plan of the proof with examples. \Cref{sec:array} proves \cref{thm:array}. \Cref{sec:ds} extends the estimates of \cref{sec:analysis} to every precision and proves \cref{thm:ds} and further results on flatness in metric spaces. \Cref{sec:lower} proves the lower bounds. \Cref{sec:conclusion} concludes with open problems, and \cref{sec:lean} describes the formal verification.

\section{Preliminaries and tools from previous work}
\label{sec:prelim}

This section fixes notation and explains the notions from previous work that we use, together with some elementary facts about them. We include short proofs of the elementary facts in the form in which we need them.

\subsection{Notation and the triangle defect}

Throughout, $(M,d)$ is a metric space. For $x\in M$ and $R\ge 0$, $B(x,R)=\{y: d(x,y)\le R\}$ is the closed ball, and $\diam(Y)=\sup_{y,y'\in Y} d(y,y')$ is the diameter of a set $Y$. A set $Y$ is \emph{$r$-separated} if $d(y,y')>r$ for all distinct $y,y'\in Y$. For a cyclic sequence $Q=(q_1,\dots,q_k)$ of points we write $\len(Q)=\sum_{i=1}^k d(q_i,q_{i+1})$ with $q_{k+1}=q_1$; sequences with at most one point have length $0$.

The following quantity appears everywhere in this paper: it is the cost of an insertion, and it measures how far three points are from lying on a geodesic.

\begin{definition}[Triangle defect]
\label{def:defect}
For points $x,y,z$ of a metric space, the \emph{defect} of the ordered triple $(x,y,z)$ is
\[
  \partial(x,y,z)=d(x,y)+d(y,z)-d(x,z).
\]
\end{definition}

The defect is the extra length of the detour from $x$ to $z$ via $y$. It is called the \emph{defect in the triangle inequality}, or triangle excess, in the literature on rectifiable curves in metric spaces~\cite{Hah05,Sch07metric,DS21}.

\begin{lemma}[Elementary properties of the defect]
\label{lem:defect}
For all points $a,p,w,x,y,z,x',y',z'$:
\begin{enumerate}[label=(\alph*)]
\item\label{it:defect-sym} $\partial(x,y,z)\ge0$ and $\partial(x,y,z)=\partial(z,y,x)$.
\item\label{it:defect-insert} Inserting $y$ between two cyclically consecutive points $x,z$ of a cyclic sequence increases its length by exactly $\partial(x,y,z)$. (If the sequence has a single point $x$, then $z=x$; if it is empty, then $x=z=y$.)
\item\label{it:defect-twice} $\partial(x,y,z)\le 2d(x,y)$ and $\partial(x,y,z)\le 2d(y,z)$.
\item\label{it:defect-move} $|\partial(x,y,z)-\partial(x',y',z')|\le 2\bigl(d(x,x')+d(y,y')+d(z,z')\bigr)$.
\item\label{it:defect-update} $\partial(a,p,y)\le\partial(a,p,w)+\partial(p,y,w)$.
\item\label{it:defect-compare} If $d(a,p)\le d(a,x)$ then $d(p,x)\le\partial(a,x,p)$. If $d(a,x)\le d(a,p)$ then $d(p,x)\le\partial(a,p,x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the triangle inequality and the symmetry of $d$. (b) is immediate from the definition of $\len$. For (c), $d(x,y)\le d(x,z)+d(z,y)$ gives $\partial(x,y,z)\le 2d(y,z)$, and symmetrically. For (d), each of the three distances changes by at most the sum of the displacements of its two endpoints, and each point is an endpoint of two of the distances. For (e), the difference of the two sides is $d(a,w)-d(a,y)-d(y,w)\le 0$. For (f), $\partial(a,x,p)-d(p,x)=d(a,x)-d(a,p)$ and $\partial(a,p,x)-d(p,x)=d(a,p)-d(a,x)$.
\end{proof}

\subsection{Scales}

We use the scales
\[
  r_j=(3/2)^j\qquad(j\in\Z),
\]
and we call $j$ a \emph{level}. For every $D>0$ there is a unique level $j$ with $r_{j-1}<D\le r_j$. For the rest of the paper we also fix the precision
\[
  \eps=10^{-8}.
\]
It measures how close to a straight line the optimal tour has to be, relative to the scale under consideration, for our arguments to apply. We need the following geometric sums.

\begin{lemma}[Geometric sums]
\label{lem:geometric}
\begin{enumerate}[label=(\alph*)]
\item For integers $j\le k$, $\sum_{i=j+1}^{k} r_i=3(r_k-r_j)$.
\item If $J$ is a finite set of integers that are all at most $k$, then $\sum_{j\in J}r_j\le 3r_k$.
\item If $D>0$ and $J$ is a finite set of integers with $r_j<D$ for all $j\in J$, then $\sum_{j\in J} r_j\le 3D$.
\item If $J$ is a finite set of integers and $a_j\ge0$ for $j\in J$, then $\sum_{j\in J,\;j-1\in J} r_j\, a_{j-1}\le\frac32\sum_{j\in J} r_j\, a_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is a geometric series with ratio $3/2$. (b) follows from $\sum_{i\le k} r_i=r_k\sum_{m\ge0}(2/3)^m=3r_k$. (c) follows from (b) applied with the largest $k$ such that $r_k<D$. (d) follows by substituting $i=j-1$ and $r_{i+1}=\frac32 r_i$.
\end{proof}

\subsection{Hierarchical nets}
\label{sec:nets}

A set $Y\subseteq M$ is an \emph{$r$-net} of a set $A$ if $Y$ is $r$-separated and every point of $A$ is within distance $r$ of $Y$. Every maximal $r$-separated subset of a finite set $A$ is an $r$-net of $A$; in particular, nets always exist. We record this simple fact.

\begin{lemma}
\label{lem:maximal-net}
For every finite set $A$ and every $r\ge 0$ there is an $r$-separated set $Y\subseteq A$ such that every point of $A$ is within distance $r$ of some point of $Y$.
\end{lemma}

Nets at geometrically decreasing scales, nested into each other and linked into a tree, are a basic tool in the design of algorithms for metric spaces, for example in the navigating nets of Krauthgamer and Lee~\cite{KL04}, the net trees of Har-Peled and Mendel~\cite{HPM06}, and the cover trees of Beygelzimer, Kakade, and Langford~\cite{BKL06}. A cover tree for the scales $2^i$ maintains sets $C_i$ (one per level $i$) such that
\begin{itemize}
\item $C_i\subseteq C_{i-1}$ (nesting),
\item distinct points of $C_i$ are more than $2^i$ apart (separation), and
\item every point of $C_{i-1}$ has a \emph{parent} in $C_i$ at distance at most $2^i$ (covering).
\end{itemize}
Cover trees can be built incrementally: a new point can be placed at the lowest level at which it is covered by a point of the next level, and one of the covering points becomes its parent. Bhore, Filtser, and T\'oth~\cite[Section~3.1, Lemma~2]{BFT24} use such an online construction of nested nets, in which a point stays in a net forever once it has joined it, with the covering radius twice the separation. The algorithm of this paper maintains exactly such a structure, with ratio $3/2$ between consecutive scales and with a specific choice of the parent (\cref{sec:algorithm}). Laying out a hierarchical decomposition from left to right is also the standard way to build universal tours. The space-filling curves used by Platzman and Bartholdi~\cite{PB89} visit a recursive subdivision of the plane in a consistent order, and Jia, Lin, Noubir, Rajaraman, and Sundaram~\cite{JLNRS05} traverse a hierarchical decomposition tree of a metric space in order. Any such layout of our tree loses at most a logarithmic factor (\cref{sec:techniques}). What is new is an online layout that loses only a constant factor. Children are ordered by their birth levels, and their sides are decided by a distance comparison, as in offline constructions of curves through sets that are close to lines (\cref{sec:previous}); but the decisions are made in the order of arrival, without knowing whether the neighborhood of a node looks like a line. The ratio $3/2<2$ between consecutive scales ensures that good nodes have at most one child per side at each level (\cref{sec:algorithm,sec:orientation}).

\subsection{A tour as a curve}
\label{sec:curve}

In the analysis we compare the tour of the algorithm with an arbitrary tour, typically a shortest one, which we would like to treat as a continuous curve. A metric space need not contain any curves (it may be finite, for example), so we add them. Let $S$ be a finite subset of $M$. The \emph{metric graph} $X$ of $S$ is obtained by connecting every two distinct points $u,v\in S$ by a \emph{segment} of length $d(u,v)$, that is, a copy of the real interval $[0,d(u,v)]$ whose endpoints are identified with $u$ and $v$. The distance $d(y,y')$ between two points $y,y'\in X$ is the length of a shortest path from $y$ to $y'$ along the segments. A point of a segment that is not an endpoint can be entered and left only through the two endpoints of the segment. This simple observation gives a convenient formula for distances in $X$ (part~(c) below).

\begin{lemma}[Tour curve]
\label{lem:tour-curve}
Let $S$ be a finite subset of $M$, let $X$ be its metric graph, and let $(v_1,\dots,v_k)$ be a tour of $S$ of length $L$. Then:
\begin{enumerate}[label=(\alph*)]
\item The distance in $X$ between two points of $S$ is equal to their distance in $M$.
\item There is a continuous map $\gamma\colon[0,L]\to X$ with $\gamma(0)=\gamma(L)=v_1$ and $d(\gamma(s),\gamma(t))\le|s-t|$ for all $s,t$, whose image contains $S$.
\item For every $t\in[0,L]$ there are cyclically consecutive points $a,b$ of the tour and a number $u\in[0,d(a,b)]$ such that for all $z\in S$,
\[
  d(z,\gamma(t)) = \min\bigl\{d(z,a)+u,\; d(z,b)+d(a,b)-u\bigr\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A shortest path between two points $x,y\in S$ runs along whole segments, through points $x=w_0,w_1,\dots,w_m=y$ of $S$. Its length is $\sum_{i=1}^m d(w_{i-1},w_i)\ge d(x,y)$ by the triangle inequality, and the segment connecting $x$ and $y$ has length exactly $d(x,y)$.

(b) Let $\gamma$ traverse the segments connecting $v_1$ and $v_2$, $v_2$ and $v_3$, and so on, up to $v_k$ and $v_1$, in this order and at unit speed. (For $k=1$ the curve is constant.) For $s\le t$, the restriction of $\gamma$ to $[s,t]$ is a path of length $t-s$ from $\gamma(s)$ to $\gamma(t)$, so $d(\gamma(s),\gamma(t))\le t-s$.

(c) The point $y=\gamma(t)$ lies on the segment connecting two consecutive points $a,b$ of the tour, at distance $u$ from $a$ and at distance $d(a,b)-u$ from $b$ along the segment. If $y$ is an endpoint, the formula follows from~(a) and the triangle inequality. Otherwise, every path from $z$ to $y$ visits $a$ or $b$, and after its last such visit it runs inside the segment. Hence its length is at least $d(z,a)+u$ or at least $d(z,b)+d(a,b)-u$, by~(a). Both values are attained, by a shortest path to $a$ or to $b$ followed by a piece of the segment.
\end{proof}

\paragraph{Conventions.}
Whenever we analyze a set $S$ of requests together with a tour of $S$ of length $L$, we use the objects of \cref{lem:tour-curve}, and we regard $S$ as a subset of its metric graph $X$. By part~(a), distances between points of $S$ do not change. Since our algorithm only uses distances between requests, its behavior is not affected either. We call the points of $S$ \emph{sites}, $\gamma$ the \emph{tour curve}, $\Gamma=\gamma([0,L])$ its image, and $o=\gamma(0)=\gamma(L)$ its \emph{base point}. All distances are now measured in $X$, and balls are balls in $X$. Every site lies on $\Gamma$. The restriction of $\gamma$ to an interval is an \emph{arc}.

We use the intermediate value theorem in the following three forms.

\begin{lemma}[Passages]
\label{lem:passages}
Let $\gamma\colon[0,L]\to X$ be the tour curve.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Passing through a ball.)} Let $p\in X$, $R>0$, and $0\le l\le m\le u\le L$ with $d(p,\gamma(m))<R\le\min\{d(p,\gamma(l)),d(p,\gamma(u))\}$. Then there are $a\in[l,m]$ and $b\in[m,u]$ with $d(p,\gamma(a))=d(p,\gamma(b))=R$ and $d(p,\gamma(t))\le R$ for all $t\in[a,b]$. We call the arc $\gamma|_{[a,b]}$ a \emph{passage} through $B(p,R)$.
\item \emph{(Leaving a ball.)} Let $y\in\Gamma$ and $r>0$, and suppose that some point of $\Gamma$ is at distance at least $r$ from $y$. Then there is a continuous path $\psi\colon[0,1]\to\Gamma$, which follows $\gamma$ forwards or backwards, with $\psi(0)=y$, $d(y,\psi(1))=r$, and $\psi([0,1])\subseteq B(y,r)$.
\item \emph{(Points at a given distance.)} If $z\in\Gamma$ and $0\le\rho\le d(z,o)$, then some $w\in\Gamma$ satisfies $d(z,w)=\rho$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $a$ be the largest $t\in[l,m]$ with $d(p,\gamma(t))=R$ and $b$ the smallest $t\in[m,u]$ with $d(p,\gamma(t))=R$. Both exist by continuity. If $d(p,\gamma(t))>R$ for some $t\in(a,b)$, then by the intermediate value theorem the distance to $p$ equals $R$ somewhere strictly between $t$ and $m$, contradicting the choice of $a$ or of $b$.
(b) Let $y=\gamma(a)$ and let $\gamma(b)$ be a point at distance at least $r$ from $y$. Walk along $\gamma$ from $a$ towards $b$, and stop at the first moment at which the distance to $y$ equals $r$.
(c) Walk along $\gamma$ from a time at which it visits $z$ to the time $0$, at which it is at $o$.
\end{proof}

\subsection{Measuring a curve at a given resolution}
\label{sec:content}

We use two ways to measure the length of a curve at a given resolution~$s$. The first is Hausdorff's classical construction~\cite{Hau18}. The \emph{$1$-dimensional Hausdorff measure at scale $s$} of a set $K\subseteq X$ is
\[
  \Hc_s(K)=\inf\Bigl\{\sum_{i=1}^{k}\diam(C_i)\;:\;K\subseteq C_1\cup\dots\cup C_k,\ \diam(C_i)\le s\text{ for all }i\Bigr\}.
\]
(We only use finite covers, which suffices for compact sets. In geometric measure theory this quantity is usually denoted $\mathcal H^1_s$; the name Hausdorff content is often reserved for $s=\infty$.) The second is the length of the curve measured by inscribed polygons whose pieces have diameter at most $s$. For the tour curve $\gamma$ we define
\[
  \Lc_s=\inf\Bigl\{\sum_{i=1}^{k} d(\gamma(t_{i-1}),\gamma(t_i))\;:\;0=t_0<t_1<\dots<t_k=L,\ \diam\gamma([t_{i-1},t_i])\le s\text{ for all }i\Bigr\}.
\]
Recall that the length of a curve is classically defined as the supremum of the lengths of inscribed polygons. Restricting the pieces of the polygon to have diameter at most $s$ and taking the infimum instead gives a quantity that ``sees'' the curve only at resolution $s$. Comparing the lengths of inscribed polygons at different resolutions, whose differences telescope, is also how David and Schul pay for bent arcs~\cite[Section~4]{DS21}. For example, a small detour of the curve, of size much smaller than $s$, does not contribute to $\Lc_s$.

The two quantities see different things, and we need both. $\Hc_s(\Gamma)$ depends only on the image $\Gamma$ of the curve, so it does not notice when the curve turns back. A curve that runs along a segment of length $1$ and back has image the segment, so $\Hc_s(\Gamma)=1$ for every $s$, although the curve has length $2$; on the other hand, $\Lc_s$ is close to $2$ for small $s$ and drops to $0$ at $s=1$. We use $\Lc_s$ to pay for bends (\cref{lem:bends}). Conversely, $\Lc_s$ only groups pieces of the curve that are consecutive in time. If the curve passes close to a point twice, at times far apart, then a single small set covers both passes in $\Hc_s$, but no piece of a partition in $\Lc_s$ contains both. We use $\Hc_s$ to pay for such second strands and for many separated points crowded near one place (\cref{lem:strands,lem:enlargement}).

\begin{lemma}
\label{lem:prices-basic}
For the tour curve $\gamma$ of length $L$, the functions $s\mapsto\Hc_s(\Gamma)$ and $s\mapsto\Lc_s$ are nonincreasing on $(0,\infty)$ and take values in $[0,L]$.
\end{lemma}

\begin{proof}
Every admissible cover or partition at scale $s$ is also admissible at every larger scale, which gives monotonicity. Both quantities are nonnegative. For the upper bound, divide $[0,L]$ into $k\ge L/s$ intervals of equal length. Their images have diameter at most $L/k\le s$, since $\gamma$ is $1$-Lipschitz, and these images cover $\Gamma$ with total diameter at most $L$. The chords of the same partition also have total length at most $L$.
\end{proof}

\begin{lemma}[Covering a path]
\label{lem:arc-cover}
Let $\psi\colon[a,b]\to X$ be continuous. If the sets $C_1,\dots,C_k$ cover $\psi([a,b])$, then $\sum_i\diam(C_i)\ge d(\psi(a),\psi(b))$.
\end{lemma}

\begin{proof}
The $1$-Lipschitz function $\phi(y)=d(\psi(a),y)$ maps $\psi([a,b])$ onto a set that contains the interval $[0,d(\psi(a),\psi(b))]$, by the intermediate value theorem. Each $\phi(C_i)$ lies in an interval of length at most $\diam(C_i)$, and these intervals cover $[0,d(\psi(a),\psi(b))]$. Compare Lebesgue measures.
\end{proof}

The following lemma explains why these quantities are useful. If, at many levels $j$, the curve forces $\Hc$ or $\Lc$ to drop by some amount between the scales $c\,r_j$ and $C\,r_j$, then these drops can be added up over all levels at the cost of a factor of about $\log(C/c)$ only.

\begin{lemma}[Telescoping]
\label{lem:telescoping}
Let $F\colon(0,\infty)\to[0,L]$ be nonincreasing, let $0<c\le C$, and let $k\ge0$ be an integer with $C\le c\,r_k$. Then for every finite set $J$ of levels,
\[
  \sum_{j\in J}\bigl(F(c\,r_j)-F(C\,r_j)\bigr)\le kL.
\]
\end{lemma}

\begin{proof}
Let $G(j)=F(c\,r_j)$. Then $G$ is nonincreasing, takes values in $[0,L]$, and $F(C\,r_j)\ge F(c\,r_{j+k})=G(j+k)$ because $C\,r_j\le c\,r_{j+k}$. Write $G(j)-G(j+k)=\sum_{i=0}^{k-1}(G(j+i)-G(j+i+1))$, a sum of nonnegative terms. For each fixed $i$, the sum of $G(j+i)-G(j+i+1)$ over $j\in J$ is at most the telescoping sum of $G(m)-G(m+1)$ over all integers $m$ between $\min J+i$ and $\max J+i$, which is at most $L$.
\end{proof}

\subsection{Flatness, the analyst's traveling salesman theorem, and charts}
\label{sec:flatness}

Jones~\cite{Jon90} characterized the subsets $E$ of the plane that lie on a curve of finite length, in terms of numbers $\beta_E(Q)$ which measure, relative to the size of a square $Q$, how far $E\cap Q$ is from lying on a line. A bounded set $E$ lies on a curve of finite length if and only if $\sum_Q\beta_E(3Q)^2\diam(Q)<\infty$, where $Q$ ranges over dyadic squares and $3Q$ is the square with the same center and three times the side length. Moreover, the length of a shortest such curve is comparable to $\diam(E)$ plus this sum. In particular, a curve of length $L$ is close to a straight line at most locations and scales, and the total ``amount of non-flatness'' is $O(L)$. This \emph{analyst's traveling salesman theorem} was extended to $\R^n$ by Okikiolu~\cite{Oki92} and to Hilbert space by Schul~\cite{Sch07hilbert}. In a general metric space there are no lines. There, flatness is measured by the defect $\partial(x,y,z)$, as in the work of Hahlomaa~\cite{Hah05}, Schul~\cite{Sch07metric}, and David and Schul~\cite{DS21}. In particular, David and Schul measure the flatness of an arc by the defects $\partial(\gamma(u),\gamma(v),\gamma(w))$ of triples of its points taken in the order of the parametrization, $u<v<w$. We use the same notion.

\begin{definition}[Straight arcs]
Let $\delta\ge 0$. An arc $\gamma|_{[a,b]}$ is \emph{$\delta$-straight} if $\partial(\gamma(u),\gamma(v),\gamma(w))\le\delta$ for all $a\le u\le v\le w\le b$.
\end{definition}

In general metric spaces, the square-summable bounds of Jones's theorem can fail even for curves of bounded length; see the discussion in~\cite{DS21}. David and Schul~\cite[Theorem~A]{DS21} proved that sums with any exponent larger than $2$ are bounded for curves in doubling metric spaces, and they conjectured that the doubling assumption is not needed~\cite[Remark~1.6]{DS21}. For the online algorithm we need much less. We fix a tiny threshold and count the places and scales at which a curve fails to be flat \emph{at that threshold}. This crude version holds in every metric space, without a doubling assumption, and it has a short proof based on the quantities $\Hc_s$ and $\Lc_s$ from \cref{sec:content} (\cref{sec:exceptional}). Keeping track of the threshold in this proof (\cref{sec:precision}), and then summing over thresholds as David and Schul do~\cite[Sections~3--5]{DS21}, turns out to be enough to prove their conjecture (\cref{sec:ds}). Since there are no lines in a metric space, we also need a way of saying that a set ``looks like a piece of a line''.

\begin{definition}[Charts]
Let $e\ge0$ and $Y\subseteq X$. A function $f\colon Y\to\R$ is an \emph{$e$-chart} of $Y$ if
\[
  \bigl|\,d(x,y)-|f(x)-f(y)|\,\bigr|\le e\qquad\text{for all }x,y\in Y.
\]
\end{definition}

Thus an $e$-chart is an embedding of $Y$ into the real line with additive distortion at most $e$. Maps with small additive distortion appear in the flatness numbers of David and Toro~\cite{DT99}, which David and Schul use for curves in metric spaces~\cite[Section~1.2.1]{DS21}; their flatness numbers also require the image of a ball to be close to an interval. If $f$ is an $e$-chart, then so are $-f$ and $f+c$ for every constant $c$, and so is the restriction of $f$ to any subset of $Y$. A chart has an \emph{orientation}: for two points $u,v$ with $f(u)\ne f(v)$, either $f(u)<f(v)$ or $f(v)<f(u)$, and replacing $f$ by $-f$ reverses it. Keeping track of orientations will be a central theme.

\section{The algorithm with arbitrary insertions}
\label{sec:algorithm}

In this section we describe the algorithm for requests that are pairwise distinct. A request that coincides with an earlier one is simply placed next to its earlier copy; we discuss this in \cref{sec:implementation}.

\subsection{Description}
\label{sec:alg-desc}

The algorithm stores the requests received so far, which we call \emph{nodes}. Every node $p$ carries the following data, which is fixed when $p$ arrives and never changes afterwards.
\begin{itemize}
\item Its \emph{arrival index} $\alpha(p)\in\{0,1,2,\dots\}$; the first request has index $0$. We say that $p$ is \emph{older} than $q$ if $\alpha(p)<\alpha(q)$.
\item Its \emph{birth level} $b(p)\in\Z\cup\{+\infty\}$.
\item If $p$ is not the first request: its \emph{parent} $\pi(p)$, an older node, and its \emph{side} $\sigma(p)\in\{\Left,\Right\}$ (left or right).
\end{itemize}
The first request is the \emph{root}, $\rho$, and has $b(\rho)=+\infty$. For every level $j\in\Z$, the \emph{net of level $j$} is the set
\[
  \Net_j=\{p : b(p)\ge j\}
\]
of nodes \emph{present at level $j$}. Thus $\Net_j\supseteq\Net_{j+1}$, and the root is present at every level.

\paragraph{Inserting a new request.}
Let $x$ be a new request, distinct from all nodes.
\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=*]
\item \emph{(Level and parent.)} Let $\ell$ be the smallest integer $j$ such that some node $p\in\Net_j$ satisfies $d(p,x)\le r_j$. Among the nodes $p\in\Net_\ell$ with $d(p,x)\le r_\ell$, let $\pi(x)$ be the oldest one. Set $b(x)=\ell-1$.
\item \emph{(Side.)} Let $c=\pi(x)$. If $c=\rho$, set $\sigma(x)=\Right$. Otherwise let $a=\pi(c)$ be the parent of $c$, and set
\[
  \sigma(x)=\begin{cases}\sigma(c)&\text{if } d(a,c)\le d(a,x),\\ \text{the side opposite to }\sigma(c)&\text{if } d(a,c)> d(a,x).\end{cases}
\]
\item \emph{(Tour.)} Insert $x$ into the tour, whose order is defined below.
\end{enumerate}
The integer $\ell$ in Step~1 exists. For large $j$ the root qualifies, and since there are finitely many nodes, all at positive distance from $x$, no $j$ below some bound qualifies. Note that $x$ itself is \emph{not} within distance $r_{\ell-1}$ of any node of $\Net_{\ell-1}$; it joins the nets of all levels $j\le\ell-1$. Whether a level qualifies in Step~1 is not monotone in the level, so $\ell$ cannot be found by descending from coarse levels until the first level that does not qualify. For example, for the requests $0$, $1$, and $\frac32$ on the real line, the second request gets $b(1)=-1$. For the third request, the level $1$ qualifies, via the node $0$; the level $0$ does not, since $\Net_0=\{0\}$ and $d(0,\frac32)>r_0$; and the level $-1$ qualifies again, via the node $1$. So $\ell=-1$ and $b(\frac32)=-2$. The example also shows that $\Net_j$ need not be an $r_j$-net of all nodes in the sense of \cref{sec:nets}: the node $\frac32$ is farther than $r_0$ from $\Net_0$. The net $\Net_j$ is $r_j$-separated (\cref{lem:invariants}), and every node is within distance $3r_j$ of it (\cref{lem:ancestors}). Step~1 inserts $x$ into a cover tree (\cref{sec:nets}), with a deterministic choice of the parent. Any of the candidates would do for our analysis (see \cref{sec:side-intuition} and the remark after \cref{cor:parent-monotone}). We take the oldest one, because this priority rule gives the simplest proof that taking parents is monotone in charts (\cref{cor:parent-monotone}).

\paragraph{The tour order, level by level.}
The parent relation makes the nodes a rooted tree, and we lay out this tree from left to right. Since the nets are nested, we do this level by level, from coarse to fine. Let $k$ be a level and $q\in\Net_{k+1}$. The \emph{block} of $q$ at level $k$ is the sequence
\[
  \underbrace{x_1,\dots,x_m}_{\text{side }\Left},\;q,\;\underbrace{y_1,\dots,y_n}_{\text{side }\Right}
\]
of nodes of $\Net_k$, where $x_1,\dots,x_m$ are the children of $q$ with birth level $k$ and side $\Left$, and $y_1,\dots,y_n$ are the children of $q$ with birth level $k$ and side $\Right$, both in order of arrival (older first).
Every node of $\Net_k$ lies in exactly one block at level $k$. A node of $\Net_{k+1}$ lies in its own block, and a node $x$ with $b(x)=k$ lies in the block of its parent, which is present at level $k+1$ by Step~1. We now define a linear order $\prec_k$ on every net $\Net_k$, from coarse to fine. At every level $k$ above the birth levels of all non-root nodes, $\Net_k=\{\rho\}$ and there is nothing to define. At lower levels, $\prec_k$ is obtained from $\prec_{k+1}$ by replacing every node $q\in\Net_{k+1}$ by its block at level $k$. Since every block contains its own node, $\prec_{k+1}$ is the restriction of $\prec_k$ to $\Net_{k+1}$. Below the lowest birth level all blocks are singletons, so all the orders $\prec_k$ for such levels coincide. This common order of all nodes is the \emph{tour order} $\prec$; for every level $k$, $\prec_k$ is the restriction of $\prec$ to $\Net_k$. The tour visits the nodes in the order $\prec$ and then returns to the first node.

Unwinding this definition gives a description in terms of the tree (\cref{fig:layout}). By induction over the levels, the subtree of every node $c$ (that is, $c$ and its descendants) forms a contiguous interval of the tour. This interval consists of the intervals of the children of $c$ with side $\Left$, in \emph{decreasing} order of birth level, then $c$ itself, and then the intervals of the children of $c$ with side $\Right$, in \emph{increasing} order of birth level. Indeed, the children born at a level $k$ are placed right next to $c$ when $c$ is replaced by its block at level $k$, that is, between $c$ and the children born at higher levels, which were placed next to $c$ before. Children with higher birth levels are farther from their parent (\cref{lem:invariants} below), and they are placed farther away from it in the tour. All children of the root have side $\Right$, so the root comes first in the tour order.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,dot/.style={circle,fill,inner sep=1.6pt}]
  \draw[-{Latex[length=2.5mm]},black!60] (-6.6,0) -- (7.4,0) node[right,black] {\small tour order};
  \foreach \x/\w in {-5.2/0.7,-2.4/0.5,2.0/0.4,3.8/0.5,6.0/0.7}{
    \fill[black!10,draw=black!40,rounded corners=1pt] (\x-\w,-1.0) rectangle (\x+\w,-0.65);
  }
  \node[black!60,font=\small] at (-5.2,-1.3) {subtree};
  \node[black!60,font=\small] at (6.0,-1.3) {subtree};
  \foreach \x/\lab/\h in {-5.2/{$\Left$, level $2$}/1.5,-2.4/{$\Left$, level $0$}/0.6,2.0/{$\Right$, $0$}/0.6,3.8/{$\Right$, $1$}/1.0,6.0/{$\Right$, level $3$}/1.9}{
    \draw[thick] (0,0) .. controls (0,{4*\h/3}) and (\x,{4*\h/3}) .. (\x,0);
    \node[dot] at (\x,0) {};
    \node[below=1pt,font=\small] at (\x,0) {\lab};
  }
  \node[dot] at (0,0) {};
  \node[below=1pt] at (0,0) {$c$};
\end{tikzpicture}
\caption{The tour order around a node $c$ with two children on the left (side $\Left$), born at levels $2$ and $0$, and three children on the right (side $\Right$), born at levels $0$, $1$, and $3$; each child is labeled with its side and birth level. The arcs are tree edges. The subtree of each child (gray) is a contiguous interval of the tour, and children with higher birth levels are placed farther away from their parent.}
\label{fig:layout}
\end{figure}

\paragraph{Keys.}
A third description of the tour order is used in the formal proof and in the implementation (\cref{sec:implementation}). The \emph{letter} of a non-root node $x$ is the triple $\lambda(x)=(\sigma(x),b(x),\alpha(x))$. The \emph{address} of a node is the word of letters along its path from the root: $\mathrm{addr}(\rho)$ is the empty word and $\mathrm{addr}(x)=\mathrm{addr}(\pi(x))\,\lambda(x)$. The \emph{key} of $x$ is $\mathrm{key}(x)=\mathrm{addr}(x)\,\term$, where $\term$ is an additional end letter. Letters are compared via the integer codes
\[
  (\Left,k,i)\mapsto(-1,-k,i),\qquad \term\mapsto(0,0,0),\qquad (\Right,k,i)\mapsto(1,k,i),
\]
which are ordered lexicographically, and keys are ordered lexicographically as words. Then $x\prec y$ if and only if $\mathrm{key}(x)<\mathrm{key}(y)$. Indeed, let $c$ be the lowest common ancestor of $x$ and $y$. If $c$ differs from $x$ and $y$, the two keys agree up to $\mathrm{addr}(c)$ and then continue with the letters of the two children of $c$ on the paths to $x$ and $y$. The codes order these letters exactly as the description above orders the subtrees of these children: left children before right children, left children in decreasing and right children in increasing order of birth level, and children with the same side and birth level by age. If $c=x$, say, the key of $x$ continues after $\mathrm{addr}(x)$ with the end letter $\term$, and the key of $y$ continues with the letter of the child of $x$ on the path to $y$. Since the code $(0,0,0)$ of $\term$ lies between the codes of left and right letters, $\mathrm{key}(y)<\mathrm{key}(x)$ exactly when this child is a left child, that is, exactly when $y\prec x$.

\begin{lemma}[Legal insertions]
\label{lem:legal}
When a new request is inserted, the new tour is obtained from the old tour by inserting the new request into one gap between two cyclically consecutive nodes. The relative order of the old nodes does not change.
\end{lemma}

\begin{proof}
The key of a node depends only on its letter and on the address of its parent, so it is fixed when the node arrives and never changes. Since the tour order is the order of the keys, inserting a new node adds one key to the sorted list of keys and does not change the relative order of the others.
\end{proof}

\subsection{Basic properties}

\begin{lemma}[Invariants]
\label{lem:invariants}
At all times the following hold.
\begin{enumerate}[label=(\alph*)]
\item \emph{(Separation.)} For every level $j$, the net $\Net_j$ is $r_j$-separated.
\item \emph{(Parent.)} Every non-root node $p$ with $b=b(p)$ has an older parent $\pi(p)\in\Net_{b+1}$ (so $b(\pi(p))>b(p)$), and $r_b<d(\pi(p),p)\le r_{b+1}$.
\item \emph{(Priority.)} If $p$ is a non-root node with $b=b(p)$, then every node $u\in\Net_{b+1}$ that is older than $\pi(p)$ satisfies $d(u,p)>r_{b+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Consider the moment at which a node $x$ is inserted with $\ell$ as in Step~1. The parent $c=\pi(x)$ lies in $\Net_\ell$ and satisfies $d(c,x)\le r_\ell$. Since $c\in\Net_{\ell-1}$ and $\ell-1$ does not qualify in Step~1, $d(c,x)>r_{\ell-1}$. This proves~(b), since $b(x)+1=\ell$. If some $p\in\Net_j$ with $j\le\ell-1$ had $d(p,x)\le r_j$, then $j$ would qualify in Step~1, contradicting the minimality of $\ell$. Hence adding $x$ to the nets of levels $j\le \ell-1$ preserves~(a). Finally, an older node $u\in\Net_\ell$ with $d(u,x)\le r_\ell$ would have been chosen as the parent instead of $c$, which proves~(c). The data of a node never changes, so the three properties persist.
\end{proof}

\paragraph{Ancestors.}
For a level $k$ and a node $p$, the \emph{level-$k$ ancestor} $\anc_k(p)$ is the first node on the tree path $p,\pi(p),\pi(\pi(p)),\dots$ from $p$ to the root that is present at level $k$. Birth levels strictly increase along this path, so $\anc_k(p)=p$ if $p\in\Net_k$. For $p\in\Net_j$ we also write $\up_j(p)=\anc_{j+1}(p)$. This is $p$ itself if $p\in\Net_{j+1}$, and $\pi(p)$ otherwise, in which case $b(p)=j$. For $p\in\Net_j$ and $k\ge j$, the level-$k$ ancestor is obtained by applying $\up_j,\up_{j+1},\dots,\up_{k-1}$ in turn.

\begin{lemma}[Ancestors]
\label{lem:ancestors}
Let $p\in\Net_j$ and $k\ge j$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\anc_k(p)\in\Net_k$ and $d(p,\anc_k(p))\le 3(r_k-r_j)<3r_k$; in particular $d(p,\up_j(p))\le r_{j+1}$.
\item If $u\in\Net_{j+1}$ is older than $\up_j(p)$, then $d(u,p)>r_{j+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $q\in\Net_i$ we have $d(q,\up_i(q))\le r_{i+1}$: either $\up_i(q)=q$, or $b(q)=i$ and \cref{lem:invariants}(b) applies. Summing over $i=j,\dots,k-1$ and using \cref{lem:geometric}(a) gives the bound. (b) If $\up_j(p)=p$, then $u$ and $p$ are distinct nodes of $\Net_{j+1}$, and \cref{lem:invariants}(a) applies. Otherwise $b(p)=j$ and $\up_j(p)=\pi(p)$, and \cref{lem:invariants}(c) applies.
\end{proof}

Every node $p\in\Net_j$ lies in the block of $\up_j(p)$ at level $j$: either $p\in\Net_{j+1}$ and $\up_j(p)=p$, or $b(p)=j$ and $\up_j(p)=\pi(p)$. Since blocks are arranged in the order of their nodes, we obtain the following lemma, which is the structural reason for laying out the tree level by level.

\begin{lemma}[Refinement]
\label{lem:refinement}
Let $j\le k$ be levels and let $p,q\in\Net_j$.
\begin{enumerate}[label=(\alph*)]
\item If $\anc_k(p)\prec\anc_k(q)$, then $p\prec q$.
\item If $p\preceq q$, then $\anc_k(p)\preceq\anc_k(q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
It suffices to treat $k=j+1$, because $\anc_k$ is a composition of the maps $\up_j,\dots,\up_{k-1}$; and (b) is the contrapositive of (a) with $p$ and $q$ exchanged. If $\up_j(p)\prec\up_j(q)$, then by the definition of $\prec_j$ the whole block of $\up_j(p)$ precedes the whole block of $\up_j(q)$. Since $p$ and $q$ lie in these blocks, $p\prec q$.
\end{proof}

\begin{corollary}[Adjacent nodes]
\label{cor:adjacent}
Let $x\prec y$ be nodes that are consecutive in the tour order, and let $j$ be a level with $x,y\in\Net_j$. Then for every $k\ge j$, no node $w\in\Net_k$ satisfies $\anc_k(x)\prec w\prec\anc_k(y)$.
\end{corollary}

\begin{proof}
Suppose $w\in\Net_k$ satisfies $\anc_k(x)\prec w\prec\anc_k(y)$. Note that $\anc_k(w)=w$. If $w\preceq x$, then \cref{lem:refinement}(b) gives $w\preceq\anc_k(x)$, a contradiction; hence $x\prec w$. Symmetrically $w\prec y$, contradicting that $x$ and $y$ are consecutive.
\end{proof}

\subsection{Intuition: the algorithm on a line}
\label{sec:side-intuition}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,dot/.style={circle,fill,inner sep=1.6pt}]
  \draw[black!35,thick] plot[smooth] coordinates {(-0.7,-0.06) (1.5,0.06) (3.0,0.1) (4.5,0.08) (6.4,-0.02)};
  \draw[dashed,black!60] (0,0) ++(-24:4.0) arc[start angle=-24,end angle=24,radius=4.0];
  \node[black!60,font=\small,anchor=west] at (3.7,1.75) {points at distance $d(a,c)$ from $a$};
  \node[dot,label=below:{$a$}] at (0,0) {};
  \node[dot,label={[label distance=1pt]60:{$c$}}] at (4.0,0.09) {};
  \node[dot,label=below:{$x'$}] at (2.9,0.1) {};
  \node[dot,label=below:{$x$}] at (5.2,0.06) {};
  \draw[-{Latex[length=2mm]}] (0.1,0.75) -- node[above]{\small $c$ is to the right of $a$} (3.9,0.75);
\end{tikzpicture}
\caption{The side rule. The node $c$ was placed to the right of its parent $a$. A new child $x$ of $c$ that is at least as far from $a$ as $c$ is (outside the dashed circle around $a$) is placed to the right of $c$. A child $x'$ that is closer to $a$ than $c$ is (inside the circle) is placed to the left of $c$, that is, between $a$ and $c$. If $a$, $c$, and their children lie close to a line, this reproduces the order along the line.}
\label{fig:side}
\end{figure}

Why is the side rule natural? Suppose that all requests lie on the real line, let $c$ be a non-root node with parent $a$, and say that $a<c$. A child $x$ of $c$ is much closer to $c$ than $a$ is: if $x$ was born at level $b(x)$, then $d(c,x)\le r_{b(x)+1}\le r_{b(c)}<d(a,c)$ by \cref{lem:invariants}(b). Hence $x$ lies between $c-d(a,c)$ and $c+d(a,c)$, and $x>c$ holds exactly when $d(a,x)\ge d(a,c)$. The side rule therefore puts $x$ to the right of $c$ exactly when $x$ is to the right of $c$ on the line, provided that $c$ itself was placed correctly relative to $a$ (\cref{fig:side}).

The side rule is an instance of Hahlomaa's construction of orders on metric spaces~\cite[Section~2]{Hah05}. Given two points $c$ and $a$, Hahlomaa places a point $x$ on the side of $c$ opposite to $a$ if $d(a,x)>\max\{d(c,x),d(c,a)\}$, and on the side of $a$ otherwise. For a child $x$ of $c$ we have $d(c,x)<d(a,c)$, as above, so this is our comparison of $d(a,x)$ with $d(a,c)$, up to ties. Hahlomaa uses the construction with two fixed points to order sets that are known to admit an order. Fässler and Violo~\cite[Theorem~4.27 and its proof]{FV25} use the same test, with exactly our weak inequality, to map a metric space in which the numbers $\partial_{\min}$ of all triples of points are small into $\R$ with small additive distortion. The same comparison appears in Hahlomaa's proof that a set with a finite sum of squared $\beta$-numbers is a Lipschitz image of a subset of an interval~\cite[proof of Theorem~5.3]{Hah05}. There the points of a hierarchy of nets of the whole set are inserted into a tree one at a time, from coarse to fine. A new point $x$ is attached to a nearest earlier point $y$. In the main case of the construction, if some neighbor $z$ of $y$ in the tree satisfies $d(x,z)\le d(y,z)$, then $x$ is inserted into the edge between $y$ and $z$. That construction is offline: the order of insertion follows the nets of the whole set, and places where the set is far from a line are detected in advance, by a curvature test on the whole set. We apply the comparison online, in the order of arrival, at every node, without knowing whether the neighborhood of the node looks like a line, and we bound the cost of the resulting mistakes (\cref{sec:mistakes}).

\paragraph{Blocks do not cross.}
Suppose again that all requests lie on the real line, let $u<v$ be two nodes of $\Net_{j+1}$, and write $R=r_{j+1}$. Then all nodes of the block of $u$ at level $j$ lie to the left of all nodes of the block of $v$. Our analysis derives this from the choice of the oldest parent in Step~1 (\cref{fig:oldest}). Suppose first that $u$ is older than $v$. By \cref{lem:ancestors}(a), every node $p\in\Net_j$ with $\up_j(p)=u$ satisfies $|p-u|\le R$, so $p\le u+R$. Every node $q\in\Net_j$ with $\up_j(q)=v$ satisfies $|q-v|\le R$ and, by \cref{lem:ancestors}(b), $|q-u|>R$. Since $v-u>R$ by separation, this forces $q>u+R\ge p$. If $v$ is older, the argument is symmetric. With our ratio $3/2$ between consecutive scales, separation alone would also suffice. If some $q$ as above lay to the left of some $p$ as above, then $u<v-R\le q<p$; since $u,q,p\in\Net_j$ are more than $r_j$ apart, this gives $p-u>2r_j>R$, a contradiction. So the priority rule is a convenience rather than a necessity.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[black!50,-{Latex[length=2mm]}] (-0.9,0) -- (10.6,0);
  \draw[blue!60!black,line width=1.6pt] (-0.5,0.05) -- (5.5,0.05);
  \draw[orange!80!black,line width=1.6pt] (5.54,0.05) -- (10,0.05);
  \draw[orange!80!black,dashed,thick] (4,0.28) -- (5.5,0.28);
  \draw[blue!60!black,{Latex[length=1.8mm]}-{Latex[length=1.8mm]}] (-0.5,0.7) -- node[above]{block of $u$} (5.5,0.7);
  \draw[orange!80!black,{Latex[length=1.8mm]}-{Latex[length=1.8mm]}] (5.54,0.7) -- node[above]{block of $v$} (10,0.7);
  \foreach \x in {-0.5,4,5.5,10} \draw (\x,-0.08) -- (\x,0.12);
  \node[below] at (-0.5,-0.08) {$u-R$};
  \node[below] at (4,-0.08) {$v-R$};
  \node[below] at (5.5,-0.08) {$u+R$};
  \node[below] at (10,-0.08) {$v+R$};
  \fill[blue!60!black] (2.5,0.05) circle (2pt);
  \node[below=3pt] at (2.5,0) {$u$ (older)};
  \fill[orange!80!black] (7,0.05) circle (2pt);
  \node[below=3pt] at (7,0) {$v$};
\end{tikzpicture}
\caption{Blocks do not cross. Two nodes $u<v$ of $\Net_{j+1}$ on a line, where $u$ is older, and $R=r_{j+1}$. The block of $u$ at level $j$ lies within distance $R$ of $u$. The block of $v$ lies within distance $R$ of $v$, but by the priority rule more than $R$ away from $u$. The overlap of the two balls (dashed) is therefore unavailable to $v$, and the two blocks do not cross.}
\label{fig:oldest}
\end{figure}

\begin{remark}[Lines]
\label{rem:line}
Suppose that all requests lie on the real line. By the two arguments above, a non-root node that was placed on the correct side of its parent places each of its children on the correct side, and blocks of different nodes never cross. Moreover, no node $c$ has two children born at the same level $k$ on the same side of it on the line. Such children would be more than $r_k$ apart by separation, but by \cref{lem:invariants}(b) both would be at distance between $r_k$ and $r_{k+1}=\frac32r_k$ from $c$, hence less than $r_k/2$ apart. So the only decisions of the algorithm that ignore the geometry are the sides of the children of the root, which are all $\Right$. Suppose that Step~2 is modified for these children: with $x_2$ the second request, set $\sigma(x)=\Right$ if and only if $d(x_2,x)<\max\{d(\rho,x_2),d(\rho,x)\}$. On a line, this condition says that $x$ and $x_2$ lie on the same side of $\rho$. So if $\rho<x_2$, these sides are now correct as well, and if $x_2<\rho$, all sides are correct for the reversed line. By downward induction over the levels, every order $\prec_k$ is then sorted along the line, increasingly if $\rho<x_2$ and decreasingly if $x_2<\rho$, so the tour visits the requests in sorted order and is optimal. Without the modification, the same holds whenever the first request is the leftmost or the rightmost one, since then all children of the root lie on the same side of it. We do not use this modification, since our analysis treats the root as bad at all levels anyway.
\end{remark}

In a general metric space there is no line, but the same reasoning applies wherever the space looks like a line \emph{at the relevant precision}. If $a$, $c$, $x$ lie in a set that has an $e$-chart, and $d(c,x)$ is large compared to $e$, then the side rule agrees with the order of the chart (\cref{lem:side-rule} below), and inside a chart blocks do not cross (\cref{cor:parent-monotone}). Trouble can only arise when $d(c,x)$ is tiny compared to the precision at which the neighborhood of $c$ is known to be straight, which in our analysis is of order $\eps\,d(a,c)$. \Cref{sec:mistakes} shows that such mistakes are rare in an amortized sense.

\section{Analysis of the algorithm}
\label{sec:analysis}

In this section we prove \cref{thm:main}. \Cref{sec:overview} explains the plan of the proof. \Cref{sec:charts} collects elementary facts about charts and nearly straight arcs, and \cref{sec:exceptional} shows that places where the tour curve is not straight are rare; both are also used in \cref{sec:ds}. \Cref{sec:orientation,sec:mistakes} show that the tour of the algorithm follows the charts and that the side rule rarely errs, and \cref{sec:main} completes the proof for distinct requests. \Cref{sec:implementation} treats repeated requests and the running time.

\subsection{The plan of the analysis}
\label{sec:overview}

Fix a sequence of pairwise distinct requests and a time $t$. Let $S$ be the set of the $t$ requests received so far, and consider the tree, the nets, and the tour order of the algorithm at time $t$. Let $P$ be an \emph{arbitrary} tour of $S$, of length $L$. We will show that the tour of the algorithm has length at most $C\cdot L$. Taking $P$ to be a shortest tour proves the Main Theorem for distinct requests. We use the tour curve $\gamma$ of $P$ and the conventions of \cref{sec:curve}: every request is a site on the image $\Gamma$ of $\gamma$, and $o$ is the base point.

As the example in \cref{sec:techniques} shows, the total length of the edges of the tree can exceed the length of our tour by a logarithmic factor, so we cannot pay for the tree edges. Instead, we charge every edge of our tour to a nearby \emph{culprit} at a suitable level: a place where the curve is not straight, or a node at which the algorithm made a wrong decision. The proof has four parts, shown in \cref{fig:plan}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, inner sep=3pt, text width=3.8cm, minimum height=0.95cm, execute at begin node={\hyphenpenalty=10000}},
  ext/.style={box, dashed},
  arr/.style={-{Stealth[length=2mm]}, thick, black!65},
  earr/.style={-{Stealth[length=2mm]}, thick, black!45, dashed},
  ]
  \node[box] (exc)   at (0,0)      {Exceptional sites are rare (\cref{thm:exceptional})};
  \node[box] (pack)  at (4.7,0)    {Packing near anchors (\cref{lem:enlargement})};
  \node[box] (order) at (9.4,0)    {Order preservation (\cref{prop:order})};
  \node[box] (mist)  at (0,-1.8)   {Mistakes are rare (\cref{thm:mistakes})};
  \node[box] (bad)   at (4.7,-1.8) {Bad nodes are rare (\cref{lem:bad-nodes})};
  \node[box] (exit)  at (9.4,-1.8) {Every tour edge has an exit (\cref{lem:exit})};
  \node[box] (main)  at (8.6,-3.6) {The tour is short (\cref{thm:distinct})};
  \node[ext] (prec)  at (0,-3.6)   {Chart failures at every precision (\cref{thm:precision})};
  \node[ext] (ds)    at (0,-5.4)   {The David--Schul estimate (\cref{thm:ds})};
  \node[ext] (arr)   at (4.7,-5.4) {Polynomial space (\cref{thm:array})};
  \draw[arr] (exc) -- (bad);
  \draw[arr] (mist) -- (bad);
  \draw[arr] (pack) -- (bad);
  \draw[arr] (order) -- (exit);
  \draw[arr] (bad.south east) -- (main.north west);
  \draw[arr] (exit) -- (main);
  \draw[arr] (pack.south east) -- ($(main.north west)!0.3!(main.north east)$);
  \draw[earr] (exc.west) to[out=-150,in=150] (prec.west);
  \draw[earr] (prec) -- (ds);
  \draw[earr] (main.south) to[out=-90,in=0] node[pos=0.35,right,font=\footnotesize,black!60]{guide} (arr.east);
\end{tikzpicture}
\caption{The main steps of the analysis (solid boxes) and of the extensions (dashed boxes). An arrow points from a result to a result whose proof uses it. \Cref{thm:exceptional} is also used directly in the proof of \cref{thm:distinct}. The proof of \cref{thm:precision} follows that of \cref{thm:exceptional}. The proof of \cref{thm:array} uses the algorithm of \cref{thm:main} as a guide, but none of the geometric estimates.}
\label{fig:plan}
\end{figure}

\paragraph{1. Exceptional sites (\cref{sec:exceptional}).}
A site $z$ is \emph{regular} at level $j$ if, seen from $z$ at precision $\eps r_j$, the curve looks like a straight line (\cref{def:regular}). We prove that exceptional (that is, non-regular) sites are rare: for any sets $Z_j$ of sites that are exceptional at level $j$ and $4096r_j$-separated, $\sum_j r_j|Z_j|\le\Cexc L$ (\cref{thm:exceptional}). The proof shows that every exceptional site forces the curve to ``spend length'' at its scale, which is detected by a drop of $\Hc_s(\Gamma)$ or $\Lc_s$ (\cref{sec:content}). We also prove a packing lemma (\cref{lem:enlargement}): if, at every level $j$, a set of well-separated points of $\Gamma$ lies near a set of ``anchors'', then the weighted number of points is at most a constant times $L$ plus the weighted number of anchors. This lemma is used twice later. In \cref{sec:precision} we extend the estimate to charts at every precision (\cref{thm:precision}); this is needed only for \cref{thm:ds} and the results of \cref{sec:ds-flatness}.

\paragraph{2. Charts along the hierarchy (\cref{sec:orientation}).}
A node $p$ that is regular at all levels from $b(p)$ down to $j$ carries charts $\varphi_{p,k}$ for $k=b(p),\dots,j$. They are oriented consistently with each other and with the side $\sigma(p)$ chosen by the algorithm. The node is \emph{good} at level $j$ if its children of birth level $j-1$ lie on the sides predicted by $\varphi_{p,j}$, and \emph{mistaken} at level $j$ otherwise. The main result of this part (\cref{prop:order}) states that the tour order agrees with the chart order whenever all relevant nodes are good.

\paragraph{3. Mistakes (\cref{sec:mistakes}).}
If we select, for each node, one level at which it is mistaken, then the sum of $r_j$ over the selected levels is at most $5L$ (\cref{thm:mistakes}). Mistakes occur only far below the birth level of the node (\cref{lem:mistake-scale}). Each mistake forces a detour of an inscribed polygon, which is paid for by a credit scheme.

\paragraph{4. Exits (\cref{sec:main}).}
Every edge of the tour (except the closing one) is charged to an ``exit'' near a culprit: an exceptional site or a node that is not good (\cref{lem:exit}). Bad nodes have total weight $O(L)$ by parts~1 and~3 and the packing lemma (\cref{lem:bad-nodes}). A final application of the packing lemma bounds the total length of the tour (\cref{thm:distinct}).

\paragraph{An example: how an edge is charged.}
\Cref{fig:exit} illustrates part~4. Let $x\prec y$ be consecutive in our tour, with $100r_s\le d(x,y)<150r_s$ for a level $s$, and let $z=\anc_s(x)$ and $v=\anc_s(y)$ be their ancestors at level $s$. Suppose that the curve is straight near $z$ at level $s$. Then there is a net point $w\in\Net_s$ between $z$ and $v$ in a chart (\cref{lem:middle}): the curve has no long empty stretches, so it cannot jump from $z$ to $v$ without passing near some request, and that request has an ancestor $w$ at level $s$. Now follow the ancestors of $z$, $w$, and $v$ upwards. As long as all of them are good and the curve stays regular near $z$, the three ancestor paths do not cross in the charts. If the paths of $z$ and $v$ met while everything was still good, the path of $w$ would meet them as well, and \cref{prop:order} would show that the tour visits $w$ between $z$ and $v$. This is impossible: since $x$ and $y$ are consecutive, no node of $\Net_s$ lies between their ancestors $z$ and $v$ in the tour (\cref{cor:adjacent}). So the climb stops at some level $j$ at which a culprit appears, and at the level $j-1$ just below it, the ancestors of $x$ and $y$ are still different. Note the shift: at level $j$ itself the ancestors may already coincide, for example if the culprit is their common ancestor.

At level $j-1$, the descendants of each node of $\Net_{j-1}$ form a contiguous stretch of the tour (\cref{lem:refinement}), so the tour is a concatenation of these stretches, and the edge $\{x,y\}$ leaves the stretch of $u=\anc_{j-1}(x)$ through its right end. Every stretch has only one right end. Hence different edges that are charged at level $j$ are charged to different nodes $u$. These nodes are $r_{j-1}$-separated and lie within distance $O(r_j)$ of culprits, and the packing lemma bounds their weighted number by $O(L)$ plus the weighted number of culprits.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=0.85cm,font=\small]
  \fill[green!7] (-0.3,-0.2) rectangle (4.3,2.2);
  \foreach \y/\l in {0/s,1/s+1,2/j-1,3/j} {\draw[black!25] (-0.3,\y) -- (4.3,\y); \node[left] at (-0.3,\y) {$\l$};}
  \node[black!45] at (-0.65,1.55) {$\vdots$};
  \coordinate (z0) at (0.5,0); \coordinate (w0) at (2.0,0); \coordinate (v0) at (3.5,0);
  \coordinate (z1) at (0.7,1); \coordinate (w1) at (2.0,1); \coordinate (v1) at (3.3,1);
  \coordinate (z2) at (0.9,2); \coordinate (w2) at (2.05,2); \coordinate (v2) at (3.1,2);
  \draw[thick] (z0)--(z1)--(z2); \draw[thick] (w0)--(w1)--(w2); \draw[thick] (v0)--(v1)--(v2);
  \draw[thick,black!40] (z2) -- (1.3,3); \draw[thick,black!40] (w2) -- (1.3,3);
  \foreach \q in {z0,w0,v0,z1,w1,v1,z2,w2,v2} \fill (\q) circle (1.8pt);
  \fill[red!75!black] (1.3,3) circle (2.6pt) node[above=2pt,black] {culprit};
  \node[below=1pt] at (z0) {$z$}; \node[below=1pt] at (w0) {$w$}; \node[below=1pt] at (v0) {$v$};
  \node[fill=white,inner sep=1pt] at (0.05,-0.75) {$x$}; \node[fill=white,inner sep=1pt] at (3.95,-0.75) {$y$};
  \draw[densely dotted] (0.12,-0.65) -- (z0); \draw[densely dotted] (3.88,-0.65) -- (v0);
  \node[font=\footnotesize,black!60,align=center] at (2,-1.35) {chart coordinate};
  \node at (2,-2.05) {(a)};
\end{tikzpicture}
\hspace{1.2cm}
\begin{tikzpicture}[x=0.5cm,y=1cm,font=\small]
  \draw (0,0) -- (11,0);
  \draw[very thick,red!75!black] (6,0) -- (7,0);
  \foreach \i in {0,...,11} \fill (\i,0) circle (1.7pt);
  \draw[decorate,decoration={brace,amplitude=4pt}] (-0.2,0.25) -- (2.2,0.25) node[midway,above=4pt] {$u_1$};
  \draw[decorate,decoration={brace,amplitude=4pt}] (2.8,0.25) -- (6.2,0.25) node[midway,above=4pt] {$u=\anc_{j-1}(x)$};
  \draw[decorate,decoration={brace,amplitude=4pt}] (6.8,0.25) -- (11.2,0.25) node[midway,above=4pt] {$u_3$};
  \node[below=2pt] at (6,0) {$x$}; \node[below=2pt] at (7,0) {$y$};
  \node[font=\footnotesize,black!60] at (5.5,-0.95) {tour order};
  \node at (5.5,-1.65) {(b)};
\end{tikzpicture}
\caption{How an edge $\{x,y\}$ of the tour is charged. (a)~The ancestors of $z=\anc_s(x)$, $w$, and $v=\anc_s(y)$, drawn by their positions in a chart. In the shaded region all relevant nodes are good, so the three ancestor paths do not cross. If the paths of $z$ and $v$ met there, \cref{prop:order} would put $w$ between $z$ and $v$ in the tour, which is impossible since $x$ and $y$ are consecutive. So the ancestors of $x$ and $y$ do not meet in the shaded region, and the climb stops at the first level $j$ with a culprit. (b)~At level $j-1$ the tour is a sequence of contiguous stretches, one for each node of $\Net_{j-1}$, formed by its descendants. The edge $\{x,y\}$ leaves the stretch of $u=\anc_{j-1}(x)$ through its right end, and we charge it to $u$. Each stretch has only one right end.}
\label{fig:exit}
\end{figure}

\paragraph{Tools and constants.}
Two elementary sections support this plan. \Cref{sec:algorithm} contains the properties of the algorithm, and \cref{sec:charts} contains geometric facts about charts and nearly straight arcs. We have not tried to optimize constants. To make the proof easy to check against the formalization, we use the same constants as the formal proof, summarized in \cref{tab:constants}. Only a few of them have to be chosen with care. The ratio $3/2$ between consecutive scales must be less than $2$, so that a good node has at most one child of each birth level on each side (\cref{lem:good-children}). The precision $\eps$ must be small enough for the last step of \cref{thm:mistakes}. The separation $4096r_j=4\cdot1024r_j$ of exceptional sites makes the balls of radius about $1024r_j$ that witness their exceptionality disjoint. The chart domain $\Dom_j(z)$ of radius $256r_j$ contains every point that the analysis compares with $z$ at level $j$, for example the parent of $z$ at its birth level (since $r_{b+1}\le256r_b$). The remaining numbers, such as $24$, $94$, $156$, and $5000$ in \cref{sec:main}, are just large enough to accommodate the distances between a node and its ancestors, which are less than $3r_j$ at level $j$ (\cref{lem:ancestors}). For example, an edge $\{x,y\}$ that is charged at level $s$ has length between $100r_s$ and $150r_s$. The ancestors $z$ and $v$ of $x$ and $y$ at level $s$ are within $3r_s$ of them, so $94r_s\le d(z,v)\le156r_s$, and every ancestor at a level $k\ge s$ of a point within $156r_s$ of $z$ is within $156r_s+3r_k\le159r_k$ of $z$, well inside the chart domain $\Dom_k(z)$ of radius $256r_k$.

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Constant & Role \\
\midrule
$r_j=(3/2)^j$ & scale of level $j$ \\
$\eps=10^{-8}$ & relative precision of straightness and of charts \\
$1024\,r_j$ and $256\,r_j$ & radius of the straightness ball; radius of the chart domain \\
$4096\,r_j$ & separation of exceptional sites at level $j$ \\
$\Cexc=3+18903/\eps$ & weight of exceptional sites (\cref{thm:exceptional}) \\
$5$ & weight of selected mistakes (\cref{thm:mistakes}) \\
$\Csrc=\frac52\Cexc+18+24(30+8193\,\Cexc)$ & weight of culprits (\cref{lem:bad-nodes,thm:distinct}) \\
$C=1200\,(30+10001\,\Csrc)+\frac12$ & competitive ratio; $C<4.47\cdot10^{24}$ \\
\bottomrule
\end{tabular}
\caption{The constants of the proof.}
\label{tab:constants}
\end{table}

\subsection{Charts and nearly straight arcs}
\label{sec:charts}

This section collects elementary facts about charts and about nearly straight arcs. Throughout, $Y$ is a subset of a metric space, $e\ge0$, and $f$ is an $e$-chart of $Y$. Most proofs are short computations with the inequalities
\begin{equation}
\label{eq:chart}
  |f(x)-f(y)|-e\;\le\; d(x,y)\;\le\; |f(x)-f(y)|+e\qquad(x,y\in Y),
\end{equation}
which is just the definition of a chart. In particular, $f(x)\ne f(y)$ whenever $d(x,y)>e$. Recall that $-f$ is also an $e$-chart; we often use this symmetry to reduce to one of two cases.

\paragraph{Sides, orientations, and agreement.}
We first show that the sides of points in a chart can be recognized from distances alone.

\begin{lemma}[Sides]
\label{lem:same-side}
Let $a,b,c\in Y$ with $d(a,b)>4e$ and $d(a,c)>4e$. Then $b$ and $c$ lie on the same side of $a$ in the chart, that is, $f(a)<f(b)\iff f(a)<f(c)$, if and only if $d(b,c)\le\max\{d(a,b),d(a,c)\}$.
\end{lemma}

\begin{proof}
Since $d(a,b)>e$ and $d(a,c)>e$, both $f(b)$ and $f(c)$ differ from $f(a)$. Suppose first that $b$ and $c$ are on the same side, say $f(a)<f(b)\le f(c)$; the other cases are symmetric. Then by~\eqref{eq:chart},
$d(b,c)\le f(c)-f(b)+e\le (d(a,c)+e)-(d(a,b)-e)+e<d(a,c)$, since $d(a,b)>3e$. Suppose now that they are on opposite sides, say $f(b)<f(a)<f(c)$. Then
$d(b,c)\ge f(c)-f(b)-e\ge d(a,c)+d(a,b)-3e>\max\{d(a,b),d(a,c)\}$, since both distances exceed $3e$.
\end{proof}

This is the criterion that Hahlomaa uses to order points of a metric space~\cite[equation~(5)]{Hah05}. It does not refer to the chart. Two charts of overlapping sets therefore see the same sides, and after fixing their relative orientation by one pair of distant points, they agree on the order of all distant points. For separated sets close to two lines in Euclidean space, a statement of this kind is due to Badger and Schul~\cite[Lemma~8.3]{BS17}.

\begin{lemma}[Two charts]
\label{lem:two-charts}
Let $f$ be an $e$-chart of $Y$ and $g$ an $e$-chart of $Y'$. Let $a,b\in Y\cap Y'$ with $d(a,b)>10e$ and $f(a)<f(b)\iff g(a)<g(b)$. Then
\begin{enumerate}[label=(\alph*)]
\item $\bigl|(f(x)-f(a))-(g(x)-g(a))\bigr|\le 10e$ for all $x\in Y\cap Y'$, and
\item $f(x)<f(y)\iff g(x)<g(y)$ for all $x,y\in Y\cap Y'$ with $d(x,y)>30e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $d(a,x)\le 4e$, both $|f(x)-f(a)|$ and $|g(x)-g(a)|$ are at most $5e$. Otherwise, \cref{lem:same-side} in both charts shows that $x$ lies on the same side of $a$ as $b$ in $f$ if and only if it does so in $g$. With the assumption on $a,b$, it follows that $f(x)-f(a)$ and $g(x)-g(a)$ have the same sign. Both are within $e$ of $\pm d(a,x)$, so they differ by at most $2e$.
(b) If $f(x)<f(y)$, then $f(y)-f(x)\ge d(x,y)-e>29e$, and by~(a), $g(y)-g(x)\ge f(y)-f(x)-20e>0$. The converse is symmetric.
\end{proof}

We will often compare charts in the sense of part~(b), and we introduce terminology for it.

\begin{definition}[Agreement and orientation]
\label{def:agree}
Two functions $f,g$ \emph{agree above $\theta$ on a set $Y$} if $f(x)<f(y)\iff g(x)<g(y)$ for all $x,y\in Y$ with $d(x,y)>\theta$. For a function $f$, two points $u,v$, and a statement $P$, let $\langle f\rangle_{u,v}^{P}$ be $f$ if the statement ``$f(u)<f(v)$'' is equivalent to $P$, and $-f$ otherwise. We say that $\langle f\rangle_{u,v}^{P}$ is $f$ \emph{oriented by $P$ on $(u,v)$}.
\end{definition}

Agreement is symmetric. It is transitive on a fixed set with a fixed threshold, it is inherited by subsets and by larger thresholds, and $f,g$ agree if and only if $-f,-g$ agree. If $f(u)\ne f(v)$, then $\langle f\rangle_{u,v}^{P}(u)<\langle f\rangle_{u,v}^{P}(v)$ holds if and only if $P$ holds. In words, $\langle f\rangle_{u,v}^{P}$ is the one of the two functions $f$ and $-f$ that puts $u$ to the left of $v$ exactly when $P$ holds. Most often $P$ is the statement $g(u)<g(v)$ for another function $g$, and then $\langle f\rangle_{u,v}^{P}$ is the one of $f$ and $-f$ that orders $u$ and $v$ in the same way as $g$. The following is a restatement of \cref{lem:two-charts}(b).

\begin{corollary}[Matching two charts]
\label{cor:match}
Let $f$ be an $e$-chart of $Y$, let $g$ be an $e$-chart of $Y'$, and let $a,b\in Y\cap Y'$ with $d(a,b)>10e$. Then $f$ and $\langle g\rangle_{a,b}^{f(a)<f(b)}$ agree above $30e$ on $Y\cap Y'$.
\end{corollary}

\paragraph{Three facts about the algorithm in a chart.}
The next lemma justifies the side rule of the algorithm: in a chart, comparing distances from $a$ correctly decides on which side of $p$ a nearby point $x$ lies.

\begin{lemma}[The side rule in a chart]
\label{lem:side-rule}
Let $a,p,x\in Y$ with $d(p,x)>3e$ and $d(p,x)\le d(a,p)$. Then
\[
  d(a,p)\le d(a,x)\quad\iff\quad\bigl(f(a)<f(p)\iff f(p)<f(x)\bigr).
\]
\end{lemma}

\begin{proof}
Since $d(a,p)\ge d(p,x)>3e$, $f(a)\ne f(p)$; replacing $f$ by $-f$ if necessary, we may assume $f(a)<f(p)$. We show that $d(a,p)\le d(a,x)$ holds exactly when $f(p)<f(x)$. If $f(p)<f(x)$, then
$d(a,x)\ge f(x)-f(a)-e\ge (d(p,x)-e)+(d(a,p)-e)-e>d(a,p)$.
If $f(a)\le f(x)\le f(p)$, then
$d(a,x)\le f(x)-f(a)+e\le (d(a,p)+e)-(d(p,x)-e)+e<d(a,p)$.
If $f(x)<f(a)$, then
$d(a,x)\le f(a)-f(x)+e\le (d(p,x)+e)-(d(a,p)-e)+e\le 3e<d(p,x)\le d(a,p)$.
\end{proof}

The next lemma will show that taking parents is a monotone operation in a chart (\cref{cor:parent-monotone}). Its hypothesis ``$d(u,y)>R$ or $d(v,x)>R$'' will be supplied by the priority rule of the algorithm, which chooses the oldest parent.

\begin{lemma}[Monotone parents]
\label{lem:parent-mono}
Let $u,v,x,y\in Y$ and $R,r>3e$. Suppose that $f(u)<f(v)$, $d(u,v)>R$, $d(x,y)>r$, $d(u,x)\le R$, $d(v,y)\le R$, and that $d(u,y)>R$ or $d(v,x)>R$. Then $f(x)<f(y)$.
\end{lemma}

\begin{proof}
Assume first that $d(u,y)>R$. We claim that $f(u)<f(y)$. Otherwise $f(y)\le f(u)<f(v)$ and
$d(v,y)\ge f(v)-f(y)-e\ge (d(u,v)-e)+(d(u,y)-e)-e>2R-3e>R$, a contradiction. Now if $f(x)\ge f(y)$, then
$d(u,x)\ge f(x)-f(u)-e\ge (d(x,y)-e)+(d(u,y)-e)-e>r+R-3e>R$, again a contradiction. So $f(x)<f(y)$. If instead $d(v,x)>R$, apply the first case to the chart $-f$ and the points $v,u,y,x$ in the roles of $u,v,x,y$.
\end{proof}

\begin{lemma}[One child per side]
\label{lem:one-child}
Let $p,x,y\in Y$ and $0<r\le R$ with $R-r+3e<r$. Suppose that $r<d(p,x)\le R$, $r<d(p,y)\le R$, and $d(x,y)>r$. Then $x$ and $y$ lie on opposite sides of $p$ in the chart.
\end{lemma}

\begin{proof}
All chart values are distinct. Suppose $x$ and $y$ lie on the same side, say $f(p)<f(x)<f(y)$; the other cases are symmetric. Then
$d(p,y)\ge f(y)-f(p)-e\ge (d(x,y)-e)+(d(p,x)-e)-e>2r-3e>R$, a contradiction.
\end{proof}

\paragraph{Nearly straight arcs.}
In the rest of this section, $\gamma$ is a continuous curve. We write $\gamma_s$ for $\gamma(s)$ and $d_{st}$ for $d(\gamma_s,\gamma_t)$. The first lemma turns a straight arc into a chart, using the distance to its first point. Using such distances as charts goes back to Hahlomaa~\cite[Section~2]{Hah05}, and David and Schul build charts of balls in a similar way~\cite[Lemma~6.4]{DS21}.

\begin{lemma}[Charts from straight arcs]
\label{lem:arc-chart}
Let $\gamma|_{[a,b]}$ be $\delta$-straight, and let $f(y)=d(\gamma_a,y)$. Then $f$ is a $\delta$-chart of $\gamma([a,b])$. If every point of a set $Y$ is within distance $\rho$ of $\gamma([a,b])$, then $f$ is a $(\delta+4\rho)$-chart of $Y$.
\end{lemma}

\begin{proof}
For $a\le u\le v\le b$ we have $|f(\gamma_u)-f(\gamma_v)|\le d_{uv}$ by the triangle inequality, and $d_{uv}\le d_{av}-d_{au}+\delta$ by straightness of $(\gamma_a,\gamma_u,\gamma_v)$. This proves the first claim. For the second, replace $x,y\in Y$ by points of the arc within distance $\rho$. Since $f$ is $1$-Lipschitz, both $d(x,y)$ and $|f(x)-f(y)|$ change by at most $2\rho$.
\end{proof}

\begin{lemma}[Straight arcs in a chart]
\label{lem:arc-in-chart}
Let $\gamma|_{[a,b]}$ be a $\delta$-straight arc whose image is contained in $Y$, and suppose $f(\gamma_a)\le f(\gamma_b)$. Write $f_s=f(\gamma_s)$.
\begin{enumerate}[label=(\alph*)]
\item \emph{(No backtracking.)} For $a\le u\le v\le b$, $f_u-f_v\le\delta+2e$.
\item \emph{(Visits.)} If $x\in Y$ satisfies $f(x)-f_a>\delta+3e$ and $f_b-f(x)\ge e$, then $d(\gamma_u,x)\le 2e$ for some $u\in[a,b]$.
\item \emph{(Order of visits.)} Let $u,v\in[a,b]$ and $x,y\in Y$ with $d(\gamma_u,x)\le 4e$, $d(\gamma_v,y)\le 4e$, and $f(y)-f(x)>\delta+12e$. Then $u<v$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Straightness of the triples $(\gamma_a,\gamma_u,\gamma_b)$ and $(\gamma_u,\gamma_v,\gamma_b)$ gives $d_{au}+d_{uv}+d_{vb}-d_{ab}\le 2\delta$. By~\eqref{eq:chart} the left-hand side is at least
$(f_u-f_a-e)+(f_u-f_v-e)+(f_b-f_v-e)-(f_b-f_a+e)=2(f_u-f_v)-4e$.

(b) The function $t\mapsto d_{at}$ is continuous on $[a,b]$, vanishes at $a$, and at $b$ is at least $f_b-f_a-e\ge f(x)-f_a$. So there is $u\in[a,b]$ with $d_{au}=f(x)-f_a>\delta+3e$. If we had $f_u<f_a$, then by~(a) $d_{au}\le f_a-f_u+e\le\delta+3e$, which is impossible. Hence $f_u\ge f_a$, so $|(f_u-f_a)-d_{au}|\le e$, that is, $|f_u-f(x)|\le e$, and $d(\gamma_u,x)\le 2e$ by~\eqref{eq:chart}.

(c) By~\eqref{eq:chart}, $|f_u-f(x)|\le 5e$ and $|f_v-f(y)|\le 5e$, so $f_v-f_u>\delta+2e$. If $v\le u$, this contradicts~(a).
\end{proof}

\begin{lemma}[Passages in a centered chart]
\label{lem:centered-passage}
Let $h>0$ and $p\in Y$ with $f(p)=0$. Let $\gamma|_{[a,b]}$ be a passage through $B(p,8h)$ that is $\delta$-straight, has image in $Y$, satisfies $f(\gamma_a)\le f(\gamma_b)$, and contains a point $\gamma_m$ with $d(p,\gamma_m)\le 2h$. Suppose that $\delta+5e<6h$. Then:
\begin{enumerate}[label=(\alph*)]
\item $f(\gamma_a)\le -8h+e$ and $f(\gamma_b)\ge 8h-e$;
\item for every $x\in Y$ with $d(p,x)\le 2h$ there is $u\in[a,b]$ with $d(\gamma_u,x)\le 2e$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $d(p,\gamma_a)=d(p,\gamma_b)=8h$, both $|f(\gamma_a)|$ and $|f(\gamma_b)|$ lie in $[8h-e,8h+e]$. If $f(\gamma_a)\ge0$, then also $f(\gamma_b)\ge0$, and hence $d_{ab}\le|f(\gamma_b)-f(\gamma_a)|+e\le 3e$. But $d_{am},d_{mb}\ge 6h$ and straightness give $d_{ab}\ge 12h-\delta>3e$. Hence $f(\gamma_a)<0$, so $f(\gamma_a)\le -8h+e$. The claim about $b$ is symmetric.
(b) Since $|f(x)|\le 2h+e$, we have $f(x)-f(\gamma_a)\ge 6h-2e>\delta+3e$ and $f(\gamma_b)-f(x)\ge 6h-2e\ge e$. Apply \cref{lem:arc-in-chart}(b).
\end{proof}

\subsection{Where the tour curve is not straight}
\label{sec:exceptional}

In this section, $S$ is a finite set of sites and $P$ is a tour of $S$ of length $L>0$, with tour curve $\gamma\colon[0,L]\to X$, image $\Gamma$, and base point $o$ (\cref{sec:curve}). Recall that $\eps=10^{-8}$.

\subsubsection{Regular and exceptional sites}
\label{sec:regular}

We first define when the curve looks straight near a site.

\begin{definition}[Regular sites]
\label{def:regular}
Let $z$ be a site and $j$ a level, and write $R=r_j$. The site $z$ is \emph{regular at level $j$} if the following four conditions hold.
\begin{enumerate}[label=\textup{(R\arabic*)}]
\item\label{R1} \emph{(Far from the base point.)} $d(z,o)>1024R$.
\item\label{R2} \emph{(No bends.)} Every arc $\gamma|_{[a,b]}$ whose image lies in $B(z,1024R)$ is $(\eps R/100)$-straight.
\item\label{R3} \emph{(One strand.)} The set $\Dom_j(z)=\Gamma\cap B(z,256R)$ has an $\eps R$-chart.
\item\label{R4} \emph{(No empty stretches.)} Every point of $\Dom_j(z)$ is within distance $\eps R$ of some site.
\end{enumerate}
Otherwise $z$ is \emph{exceptional} at level $j$. We call $\Dom_j(z)$ the \emph{domain} of $z$ at level $j$.
\end{definition}

If $z$ is regular at level $j$, the chart of~\ref{R3} can be shifted so that its value at $z$ (which lies in $\Dom_j(z)$) is $0$. We then speak of a \emph{centered} chart. Conditions~\ref{R2}--\ref{R4} say that near $z$, at scale $r_j$ and precision $\eps r_j$, the curve looks like a single straight line along which the sites are dense; see \cref{fig:regular}. Condition~\ref{R3} is not implied by~\ref{R2}, since several strands of the curve may pass near $z$, each of them straight but not aligned with each other. Condition~\ref{R4} matters because the algorithm only sees the sites, not the curve. Condition~\ref{R1} is a technicality: passages through balls around $z$ should not run into the point where the parametrization of the curve starts and ends.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.8cm,y=0.8cm,site/.style={circle,fill,inner sep=1.1pt}]
  \begin{scope}[shift={(0,0)}]
    \draw[black!40] (0,0) circle (1.25);
    \draw[thick] (-1.7,-0.12) .. controls (-0.6,-0.04) and (0.6,0.04) .. (1.7,0.1);
    \foreach \x in {-1.05,-0.7,-0.35,0.35,0.7,1.05} \node[site,black!70] at (\x,{0.03*\x}) {};
    \node[site,label=below:{\small $z$}] at (0,0) {};
    \node at (0,-1.85) {\small (a) regular};
  \end{scope}
  \begin{scope}[shift={(4,0)}]
    \draw[black!40] (0,0) circle (1.25);
    \draw[thick] (-1.5,0.95) -- (0,0) -- (1.5,0.95);
    \foreach \x in {-1,-0.5,0.5,1} \node[site,black!70] at (\x,{0.63*abs(\x)}) {};
    \node[site,label=below:{\small $z$}] at (0,0) {};
    \node at (0,-1.85) {\small (b) a bend};
  \end{scope}
  \begin{scope}[shift={(8,0)}]
    \draw[black!40] (0,0) circle (1.25);
    \draw[thick] (-1.7,0) -- (1.7,0);
    \draw[thick] (-1.7,0.55) -- (1.7,0.55);
    \foreach \x in {-1,-0.5,0.5,1} {\node[site,black!70] at (\x,0) {}; \node[site,black!70] at (\x,0.55) {};}
    \node[site,label=below:{\small $z$}] at (0,0) {};
    \node at (0,-1.85) {\small (c) two strands};
  \end{scope}
  \begin{scope}[shift={(12,0)}]
    \draw[black!40] (0,0) circle (1.25);
    \draw[thick] (-1.7,0) -- (1.7,0);
    \foreach \x in {-1.05,-0.7,-0.35} \node[site,black!70] at (\x,0) {};
    \node[site,label=below:{\small $z$}] at (0,0) {};
    \draw[decorate,decoration={brace,amplitude=4pt}] (0.15,0.15) -- (1.65,0.15) node[midway,above=4pt]{\small no sites};
    \node at (0,-1.85) {\small (d) an empty stretch};
  \end{scope}
\end{tikzpicture}
\caption{A regular site and the three ways in which a site can fail to be regular. In (b), an arc of the curve near $z$ is not straight; in (c), the curve near $z$ consists of straight strands that do not fit into a single chart; in (d), part of the curve near $z$ is far from all sites.}
\label{fig:regular}
\end{figure}

The main result of this section bounds the number of exceptional sites, weighted by their scale.

\begin{theorem}[Exceptional sites are rare]
\label{thm:exceptional}
Let $J$ be a finite set of levels with $r_j\le L$ for all $j\in J$. For every $j\in J$, let $Z_j$ be a $4096r_j$-separated set of sites that are exceptional at level $j$. Then
\[
  \sum_{j\in J} r_j\,|Z_j|\le\Cexc\,L,\qquad\text{where }\Cexc=3+\frac{18903}{\eps}.
\]
\end{theorem}

We split every $Z_j$ into four parts according to the first condition of \cref{def:regular} that fails, and we bound each part separately (\cref{lem:near-base,lem:bends,lem:strands,lem:empty} below). The bounds are $3L$, $18000L/\eps$, $900L/\eps$, and $3L/\eps$, which add up to $\Cexc L$. This proves \cref{thm:exceptional}. The distinction between a bent arc (\cref{lem:bends}) and several individually straight strands (\cref{lem:strands}) goes back to Okikiolu~\cite{Oki92} and Schul~\cite{Sch07hilbert,Sch07metric}, and we follow its form in David and Schul~\cite[Section~3.4]{DS21}. In Banach spaces, Badger and McCurdy~\cite{BM23} showed that windows in which a curve resembles two or more line segments are rare, with constants that do not depend on the curve, the dimension, or the norm.

\paragraph{Sites near the base point.}
Condition~\ref{R1} can fail for at most one site of each set $Z_j$.

\begin{lemma}
\label{lem:near-base}
Let $D>0$, and let $J$ be a finite set of levels with $r_j\le D$ for all $j\in J$. For every $j\in J$, let $Z_j$ be a $4096r_j$-separated set of sites that violate~\ref{R1} at level $j$. Then $\sum_{j\in J}r_j|Z_j|\le 3D$. In particular, in the setting of \cref{thm:exceptional} the bound is $3L$.
\end{lemma}

\begin{proof}
Two distinct sites of $Z_j$ would both be within $1024r_j$ of $o$, hence within $2048r_j$ of each other, contradicting separation. So $|Z_j|\le1$, and $\sum_{j\in J}r_j\le 3\max_{j\in J}r_j\le 3D$ by \cref{lem:geometric}(b).
\end{proof}

\paragraph{Bends.}
A bend of the curve near $z$ makes the length of the curve at a coarse resolution smaller than at a fine resolution. This is detected by the quantity $\Lc_s$ of \cref{sec:content}. We state the inequality for a general precision $e$ in place of $\eps R$, because we use it again in \cref{sec:precision}.

\begin{lemma}[Bends]
\label{lem:bends}
Let $0<e\le R$ and let $Z$ be a $4096R$-separated set of sites such that every $z\in Z$ satisfies $d(z,o)>1024R$, and some arc whose image lies in $B(z,1024R)$ is not $(e/100)$-straight. Then
\[
  \Lc_{e/10^4}-\Lc_{4096R}\ge\frac{e}{200}\,|Z|.
\]
Consequently, if in the setting of \cref{thm:exceptional} every site of $Z_j$ satisfies~\ref{R1} and violates~\ref{R2}, then $\sum_{j\in J}r_j|Z_j|\le 18000L/\eps$.
\end{lemma}

\begin{proof}
Let $s=e/10^4$ and fix a partition $0=t_0<t_1<\dots<t_n=L$ such that every piece $\gamma([t_{i-1},t_i])$ has diameter at most $s$. Consider $z\in Z$. There are times $u\le m\le w$ such that $\gamma([u,w])\subseteq B(z,1024R)$ and $\partial(\gamma_u,\gamma_m,\gamma_w)>e/100$. Since $\gamma(L)=o$ is at distance more than $1024R$ from $z$, we have $w<L$. Let $i\le i'\le i''$ be the indices with $u\in[t_i,t_{i+1})$, $m\in[t_{i'},t_{i'+1})$, and $w\in[t_{i''},t_{i''+1})$, and let $I_z=[t_i,t_{i''+1}]$. We claim three things.
\begin{enumerate}[label=(\roman*)]
\item $\gamma(I_z)\subseteq B(z,1024R+s)$. Points of $I_z$ before $u$ are in the same piece as $u$, and points after $w$ are in the same piece as $w$.
\item Replacing the pieces inside $I_z$ by the single chord from $\gamma(t_i)$ to $\gamma(t_{i''+1})$ shortens the chord sum by at least $e/200$. Indeed, by the triangle inequality the chords inside $I_z$ have total length at least $d(\gamma_{t_i},\gamma_{t_{i'}})+d(\gamma_{t_{i'}},\gamma_{t_{i''}})+d(\gamma_{t_{i''}},\gamma_{t_{i''+1}})$, while $d(\gamma_{t_i},\gamma_{t_{i''+1}})\le d(\gamma_{t_i},\gamma_{t_{i''}})+d(\gamma_{t_{i''}},\gamma_{t_{i''+1}})$. So the saving is at least $\partial(\gamma_{t_i},\gamma_{t_{i'}},\gamma_{t_{i''}})$, which by \cref{lem:defect}\ref{it:defect-move} is at least $\partial(\gamma_u,\gamma_m,\gamma_w)-6s>e/100-6e/10^4\ge e/200$.
\item The intervals $I_z$ for distinct $z\in Z$ share no piece. A common piece would contain a point within $1024R+s$ of two sites that are more than $4096R$ apart.
\end{enumerate}
Merge, for every $z\in Z$, the pieces inside $I_z$ into one piece. By~(i), the new pieces have diameter at most $2(1024R+s)\le 4096R$, since $s\le R$, so the new partition is admissible at scale $4096R$. By~(ii) and~(iii), its chord sum is at least $\frac{e}{200}|Z|$ smaller than that of the original partition. Taking the infimum over the original partitions proves the inequality.

For the consequence, apply the inequality with $R=r_j$, $e=\eps r_j$, and $Z=Z_j$ for every $j\in J$, and sum. Since $4096\le(\eps/10^4)\,r_{90}$ (indeed $(3/2)^{90}>7\cdot10^{15}$), \cref{lem:telescoping} with $F(s)=\Lc_s$, $c=\eps/10^4$, $C=4096$, and $k=90$ gives $\sum_{j\in J}\frac{\eps r_j}{200}|Z_j|\le 90L$.
\end{proof}

\paragraph{Several strands.}
Several strands of the curve near a site make $\Hc_s(\Gamma)$ larger at a fine resolution $s$ than at a coarse one. We first isolate the covering argument, which is also used in the proof of \cref{lem:enlargement}.

\begin{lemma}[Replacing paths by balls]
\label{lem:replacement}
Let $0<s\le b$ and $r\ge0$ with $2r\le b$. Let $\psi_1,\dots,\psi_m$ be continuous paths in $\Gamma$ such that points of different paths are more than $s$ apart. Let $A$ be a finite set such that each path $\psi_i$ lies within distance $r-s$ of some point of $A$. Then
\[
  \sum_{i=1}^m d\bigl(\psi_i(\mathrm{start}),\psi_i(\mathrm{end})\bigr)\le\Hc_s(\Gamma)-\Hc_b(\Gamma)+2r\,|A|.
\]
\end{lemma}

\begin{proof}
Let $\mathcal C$ be a finite cover of $\Gamma$ by sets of diameter at most $s$, and let $\mathcal U_i\subseteq\mathcal C$ consist of the sets that meet $\psi_i$. The families $\mathcal U_i$ are pairwise disjoint, since a set of diameter at most $s$ cannot meet two paths that are more than $s$ apart. By \cref{lem:arc-cover}, the diameters of the sets in $\mathcal U_i$ add up to at least the distance between the endpoints of $\psi_i$. Each set in $\mathcal U_i$ meets $\psi_i$ at a point within $r-s$ of some $a\in A$, so it is contained in $B(a,r)$. Replace all sets in $\bigcup_i\mathcal U_i$ by the balls $B(a,r)$, $a\in A$. These balls have diameter at most $2r\le b$, the remaining sets of $\mathcal C$ have diameter at most $s\le b$, and together they cover $\Gamma$. Therefore $\Hc_b(\Gamma)$ is at most the total diameter of $\mathcal C$, minus the sum of the distances in question, plus $2r|A|$. Taking the infimum over $\mathcal C$ proves the claim.
\end{proof}

To find a second strand, we follow the proof of~\cite[Lemma~5.2]{DS21}: we take a passage through the site, find a point of the curve far from it, and take a short arc near that point.

\begin{lemma}[Strands]
\label{lem:strands}
Let $0<e\le R$ and let $Z$ be a $4096R$-separated set of sites such that every $z\in Z$ satisfies $d(z,o)>1024R$, every arc whose image lies in $B(z,1024R)$ is $(e/100)$-straight, and $\Gamma\cap B(z,256R)$ has no $e$-chart. Then
\[
  \Hc_{e/10^4}(\Gamma)-\Hc_{4096R}(\Gamma)\ge\frac{e}{10}\,|Z|.
\]
Consequently, if in the setting of \cref{thm:exceptional} every site of $Z_j$ satisfies~\ref{R1} and~\ref{R2} and violates~\ref{R3}, then $\sum_{j\in J}r_j|Z_j|\le 900L/\eps$.
\end{lemma}

\begin{proof}
Let $s=e/10^4$ and consider $z\in Z$, say $z=\gamma_m$. Since $d(z,\gamma_0)=d(z,\gamma_L)>1024R$, \cref{lem:passages}(a) gives a passage $\gamma|_{[a,b]}$ through $B(z,512R)$ with $a\le m\le b$. By assumption it is $(e/100)$-straight, so
\[
  d(\gamma_a,\gamma_b)\ge d(\gamma_a,\gamma_m)+d(\gamma_m,\gamma_b)-e/100=1024R-e/100.
\]
If every point of $\Gamma\cap B(z,256R)$ were within distance $e/5$ of the passage, then by \cref{lem:arc-chart} the function $d(\gamma_a,\cdot)$ would be an $(e/100+4e/5)$-chart, hence an $e$-chart, of $\Gamma\cap B(z,256R)$, which is excluded. So some $q\in\Gamma\cap B(z,256R)$ is at distance more than $e/5$ from the passage. In particular $d(q,z)>e/8$, so \cref{lem:passages}(b) gives a path in $\Gamma\cap B(q,e/8)$ from $q$ to a point at distance $e/8$ from $q$.

We thus have two paths for every $z\in Z$: the passage, whose endpoints are at distance at least $1024R-e/100$, and the short path, whose endpoints are at distance $e/8$. The two paths of $z$ are more than $e/5-e/8>s$ apart, and both lie in $B(z,512R)$. Paths of distinct sites are therefore more than $4096R-1024R>s$ apart. Apply \cref{lem:replacement} with $A=Z$, $r=512R+s$, and $b=4096R$:
\[
  \Bigl(1024R-\frac{e}{100}+\frac{e}{8}\Bigr)|Z|\le\Hc_s(\Gamma)-\Hc_{4096R}(\Gamma)+2(512R+s)|Z|.
\]
Here $2(512R+s)\le4096R$ since $s\le R$. Since $\frac{e}{8}-\frac{e}{100}-2s\ge\frac{e}{10}$, the inequality follows. The consequence follows as in the proof of \cref{lem:bends}, now with $e=\eps r_j$, $F(s)=\Hc_s(\Gamma)$, $c=\eps/10^4$, $C=4096$, and $k=90$.
\end{proof}

\paragraph{Empty stretches.}
The last condition is where we use the structure of the metric graph, through the distance formula of \cref{lem:tour-curve}(c).

\begin{lemma}[Empty stretches]
\label{lem:empty}
Let $R>0$, and let $z$ be a site such that some point $y\in\Gamma\cap B(z,256R)$ is at distance more than $\eps R$ from all sites. Then some edge of the tour $P$ has length more than $2\eps R$ and has an endpoint within distance $256R$ of $z$. Consequently, if in the setting of \cref{thm:exceptional} every site of $Z_j$ violates~\ref{R4}, then $\sum_{j\in J}r_j|Z_j|\le 3L/\eps$.
\end{lemma}

\begin{proof}
By \cref{lem:tour-curve}(c), there are consecutive points $a,b$ of $P$ and $u\in[0,d(a,b)]$ with $d(w,y)=\min\{d(w,a)+u,\ d(w,b)+d(a,b)-u\}$ for every site $w$. For $w=a$ and $w=b$ this gives $d(a,y)=u$ and $d(b,y)=d(a,b)-u$. Both exceed $\eps R$, so $d(a,b)>2\eps R$. For $w=z$, $d(z,y)\le 256R$ implies $d(z,a)\le256R$ or $d(z,b)\le 256R$.

For the consequence, fix $j\in J$ and map each $z\in Z_j$ to a pair (edge $e$, endpoint $v$ of $e$) with $|e|>2\eps r_j$ and $d(z,v)\le 256r_j$. This map is injective, since two sites with the same image would be within $512r_j$ of each other. Hence $|Z_j|$ is at most twice the number of edges of length more than $2\eps r_j$, and by \cref{lem:geometric}(c),
\[
  \sum_{j\in J}r_j|Z_j|\le 2\sum_{e}\ \sum_{j:\,r_j<|e|/(2\eps)}r_j\le 2\sum_e\frac{3|e|}{2\eps}\le\frac{3L}{\eps},
\]
where $e$ ranges over the distinct edges of $P$.
\end{proof}

\paragraph{Exceptional nets.}
For later use, we choose at every level a well-separated set of exceptional sites that is close to all exceptional sites of that level.

\begin{corollary}[Exceptional nets]
\label{cor:exc-nets}
For every level $j$ there is a set $\Exc_j$ of sites that are exceptional at level $j$, such that
\begin{enumerate}[label=(\alph*)]
\item every site that is exceptional at level $j$ is within distance $4096r_j$ of some point of $\Exc_j$, and
\item $\sum_{j\in J}r_j|\Exc_j|\le\Cexc L$ for every finite set $J$ of levels with $r_j\le L$ for all $j\in J$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $\Exc_j$ be a $4096r_j$-separated subset of the exceptional sites of level $j$ as in \cref{lem:maximal-net}, and apply \cref{thm:exceptional}.
\end{proof}

\subsubsection{Packing near anchors}
\label{sec:packing}

The following lemma is used twice in \cref{sec:main}. Informally, it says: if at every level $j$ we are given a set of $r_j$-separated points of the curve, each close to some ``anchor'', then the total weight of these points is bounded by a constant times $L$ plus a constant times the total weight of the anchors. If every ball whose radius is a constant multiple of $r_j$ contained only a bounded number of $r_j$-separated points, as in a Euclidean space of fixed dimension, this would be immediate. In general, a ball can contain arbitrarily many separated points, and we must use that the points lie on a curve of length $L$. A curve cannot pass close to many separated points near few anchors at many scales, because every such cluster of points makes $\Hc_s(\Gamma)$ drop between two values of $s$.

\begin{lemma}[Packing near anchors]
\label{lem:enlargement}
Let $K\ge1$ and let $k\ge0$ be an integer with $2K+1\le r_k/16$. Let $J$ be a finite set of levels. For every $j\in J$, let $T_j\subseteq\Gamma$ be a $\frac23r_j$-separated set and $A_j$ a finite set of points such that every point of $T_j$ is within distance $Kr_j$ of $A_j$. Then
\[
  \sum_{j\in J}r_j\,|T_j|\le 8\Bigl(kL+(2K+1)\sum_{j\in J}r_j\,|A_j|\Bigr).
\]
\end{lemma}

\begin{proof}
Fix $j\in J$ and write $R=r_j$. We claim that
\begin{equation}
\label{eq:enlarge-one}
  \frac R8\,|T_j|\le\Hc_{R/16}(\Gamma)-\Hc_{(2K+1)R}(\Gamma)+(2K+1)R\,|A_j|.
\end{equation}
If $|T_j|\le1$, this holds because $\Hc$ is nonincreasing and $A_j$ is nonempty whenever $T_j$ is. Otherwise, every $z\in T_j$ has another point of $T_j$, which lies on $\Gamma$, at distance more than $\frac23R\ge R/8$. \Cref{lem:passages}(b) gives a path in $\Gamma\cap B(z,R/8)$ from $z$ to a point at distance $R/8$ from $z$. Paths of distinct points of $T_j$ are more than $\frac23R-\frac R4>\frac R{16}$ apart. Every path lies within distance $KR+\frac R8\le(K+\frac12)R-\frac R{16}$ of $A_j$. \Cref{lem:replacement} with $s=R/16$, $r=(K+\frac12)R$, and $b=(2K+1)R$ gives~\eqref{eq:enlarge-one}. Summing~\eqref{eq:enlarge-one} over $j\in J$ and applying \cref{lem:telescoping} with $F(s)=\Hc_s(\Gamma)$, $c=1/16$, and $C=2K+1\le r_k/16$ gives $\frac18\sum_j r_j|T_j|\le kL+(2K+1)\sum_jr_j|A_j|$.
\end{proof}

\subsection{Charts along the hierarchy}
\label{sec:orientation}

From now on until the end of \cref{sec:main} we work in the following setting. The requests are pairwise distinct. $S$ is the set of requests received up to some fixed time, and the tree, the nets $\Net_j$, and the tour order $\prec$ are those of the algorithm at that time. $P$ is an arbitrary tour of $S$ of length $L>0$, with tour curve $\gamma$, image $\Gamma$, and base point $o$. Nodes and sites are the same thing. Regularity refers to \cref{def:regular}, and $\Dom_k(z)=\Gamma\cap B(z,256r_k)$ is the domain of a site $z$ at level $k$.

\paragraph{Base charts, witnesses, and consecutive levels.}
For every site $z$ and every level $k$ at which $z$ is regular, we fix once and for all a centered $\eps r_k$-chart $f_{z,k}$ of $\Dom_k(z)$, which exists by~\ref{R3}. For every site $z$ and every level $k$ with $r_k\le d(z,o)$, we fix a \emph{witness} $w_k(z)\in\Gamma$ with $d(z,w_k(z))=r_k$, which exists by \cref{lem:passages}(c). If $z$ is regular at level $k$ or at level $k+1$, then $d(z,o)>1024r_k$, so $w_k(z)$ exists, and it lies in $\Dom_k(z)\cap\Dom_{k+1}(z)$.

Witnesses let us transport the orientation of a chart from one level to the next.

\begin{lemma}[Consecutive levels]
\label{lem:consecutive}
Let $z$ be a site that is regular at levels $k$ and $k+1$, and let $w=w_k(z)$.
\begin{enumerate}[label=(\alph*)]
\item If $g$ is an $\eps r_{k+1}$-chart of $\Dom_{k+1}(z)$, then $g$ and $\langle f_{z,k}\rangle_{z,w}^{g(z)<g(w)}$ agree above $30\eps r_{k+1}$ on $\Dom_{k+1}(z)\cap\Dom_k(z)$.
\item If $g$ is an $\eps r_k$-chart of $\Dom_k(z)$, then $g$ and $\langle f_{z,k+1}\rangle_{z,w}^{g(z)<g(w)}$ agree above $30\eps r_{k+1}$ on $\Dom_k(z)\cap\Dom_{k+1}(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
All charts involved are $\eps r_{k+1}$-charts of their domains, since $\eps r_k\le\eps r_{k+1}$. The points $z,w$ lie in both domains, and $d(z,w)=r_k>10\eps r_{k+1}$. Apply \cref{cor:match}.
\end{proof}

\paragraph{Node charts; good and mistaken nodes.}
Every non-root node $p$ was placed on a side $\sigma(p)$ of its parent. We now orient charts around $p$ consistently with this choice, first at the birth level of $p$ and then, level by level, below it.

\begin{definition}[Node charts]
\label{def:node-charts}
Let $p$ be a non-root node with birth level $b=b(p)$. Define functions $\varphi_{p,k}$ for the levels $k\le b$ by downward recursion:
\[
  \varphi_{p,b}=\bigl\langle f_{p,b}\bigr\rangle_{\pi(p),\,p}^{\sigma(p)=\Right},
  \qquad
  \varphi_{p,k-1}=\bigl\langle f_{p,k-1}\bigr\rangle_{p,\,w_{k-1}(p)}^{\varphi_{p,k}(p)<\varphi_{p,k}(w_{k-1}(p))}\quad(k\le b).
\]
\end{definition}

In words: at the birth level, the chart is oriented so that the parent lies to its left if $p$ was placed to the right of the parent, and to its right otherwise. At every lower level, the chart is oriented so that it agrees with the chart one level up on the pair formed by $p$ and its witness. The definition only makes sense when the base charts and witnesses involved exist, and we use $\varphi_{p,k}$ only in that case, namely for oriented nodes in the following sense.

\begin{definition}[Oriented, good, mistaken, and bad nodes]
\label{def:good}
A node $p$ is \emph{oriented at level $j$} if $p\ne\rho$, $j\le b(p)$, and $p$ is regular at every level $k$ with $j\le k\le b(p)$. An oriented node $p$ is \emph{good at level $j$} if every child $x$ of $p$ with $b(x)=j-1$ satisfies
\[
  \varphi_{p,j}(p)<\varphi_{p,j}(x)\iff\sigma(x)=\Right;
\]
otherwise $p$ is \emph{mistaken at level $j$}. A node $p\in\Net_j$ that is not good at level $j$ is \emph{bad at level $j$}.
\end{definition}

Thus a node $p\in\Net_j$ is bad at level $j$ if it is the root, or if it is exceptional at some level between $j$ and $b(p)$, or if it is mistaken at level $j$. The children of $p$ with birth level $j-1$ are exactly the nodes $x\ne p$ with $x\in\Net_{j-1}$ and $\up_{j-1}(x)=p$.

\begin{lemma}[Node charts]
\label{lem:node-charts}
Let $p$ be oriented at level $j$, and let $b=b(p)$.
\begin{enumerate}[label=(\alph*)]
\item $\varphi_{p,j}$ is a centered $\eps r_j$-chart of $\Dom_j(p)$.
\item $\varphi_{p,b}(\pi(p))<\varphi_{p,b}(p)\iff\sigma(p)=\Right$.
\item If $j+1\le b$, then $\varphi_{p,j+1}$ and $\varphi_{p,j}$ agree above $30\eps r_{j+1}$ on $\Dom_{j+1}(p)\cap\Dom_j(p)$.
\item Let $n\ge0$ with $j+n\le b$, and let $u,v$ be points that lie in $\Dom_k(p)$ for all $k$ with $j\le k\le j+n$, with $d(u,v)>30\eps r_{j+n}$. Then $\varphi_{p,j}(u)<\varphi_{p,j}(v)\iff\varphi_{p,j+n}(u)<\varphi_{p,j+n}(v)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Orienting a centered chart gives a centered chart. (b) The parent satisfies $r_b<d(\pi(p),p)\le r_{b+1}\le 256r_b$, so it lies in $\Dom_b(p)$ and its chart value differs from that of $p$. The claim is the defining property of the orientation. (c) is \cref{lem:consecutive}(a) with $g=\varphi_{p,j+1}$. (d) follows from~(c) by induction on $n$, since $30\eps r_{k+1}\le 30\eps r_{j+n}$ for $k<j+n$.
\end{proof}

\paragraph{Two consequences for the tour order.}
A good node arranges its block in the order of its chart, and taking parents is monotone in charts.

\begin{lemma}[Good nodes order their blocks]
\label{lem:good-children}
Let $y$ be good at level $J$, and let $u,v\in\Net_{J-1}$ with $\up_{J-1}(u)=\up_{J-1}(v)=y$. If $\varphi_{y,J}(u)<\varphi_{y,J}(v)$, then $u\prec v$.
\end{lemma}

\begin{proof}
Each of $u,v$ is either $y$ or a child of $y$ with birth level $J-1$, and both lie in $\Dom_J(y)$. Write $\varphi=\varphi_{y,J}$. If $u=y$, then $v$ is a child with $\varphi(y)<\varphi(v)$. Since $y$ is good, $\sigma(v)=\Right$, so $y\prec v$ by the definition of the block of $y$. If $v=y$, then symmetrically $\sigma(u)=\Left$ and $u\prec y$. If both are children, then $r_{J-1}<d(y,u),d(y,v)\le r_J$ and $d(u,v)>r_{J-1}$ by separation. \Cref{lem:one-child} with $r=r_{J-1}$, $R=r_J$, and $e=\eps r_J$ applies, because $r_J-r_{J-1}+3\eps r_J=\frac12r_{J-1}+3\eps r_J<r_{J-1}$. So $u$ and $v$ lie on opposite sides of $y$, that is, $\varphi(u)<\varphi(y)<\varphi(v)$. Since $y$ is good, $\sigma(u)=\Left$ and $\sigma(v)=\Right$, so $u\prec y\prec v$.
\end{proof}

\begin{corollary}[Parents are monotone in charts]
\label{cor:parent-monotone}
Let $g$ be an $e$-chart of a set $Y$ with $3e<r_j$. Let $p,q\in\Net_j$ be such that $p,q,\up_j(p),\up_j(q)\in Y$ and $g(p)\le g(q)$. Then $g(\up_j(p))\le g(\up_j(q))$.
\end{corollary}

\begin{proof}
Suppose that $g(\up_j(q))<g(\up_j(p))$, and write $u=\up_j(q)$ and $v=\up_j(p)$. Then $u\ne v$, so $d(u,v)>r_{j+1}$ by separation of $\Net_{j+1}$; also $p\ne q$, so $d(p,q)>r_j$. By \cref{lem:ancestors}(a), $d(u,q)\le r_{j+1}$ and $d(v,p)\le r_{j+1}$. If $u$ is older than $v$, then $d(u,p)>r_{j+1}$ by \cref{lem:ancestors}(b), since $v=\up_j(p)$. If $v$ is older than $u$, then $d(v,q)>r_{j+1}$ in the same way. In both cases \cref{lem:parent-mono}, applied to $u,v,q,p$ with $R=r_{j+1}$ and $r=r_j$, gives $g(q)<g(p)$, a contradiction.
\end{proof}

This corollary is the only place where the choice of the \emph{oldest} parent is used. On a line, it is the argument of \cref{sec:side-intuition} (\cref{fig:oldest}). As noted there, separation alone would also suffice if $6e<r_j$. Indeed, then $3e<r_j$ and $r_{j+1}+3e<2r_j$, and the first case of the proof of \cref{lem:parent-mono}, applied to $u,v,q,p$ with $R=r_{j+1}$ and $r=r_j$, goes through under the weaker assumption $d(u,p)>r_j$ instead of $d(u,p)>R$. This holds by separation of $\Net_j$, since $u\ne p$: otherwise $p\in\Net_{j+1}$, and then $v=\up_j(p)=p=u$.

\paragraph{The tour follows the charts in good regions.}
We now prove the structural result of this section: if everything is good up to a level at which the ancestors of two nearby net points meet, then the tour visits every nearby net point that lies between them in a chart also between them. We need two lemmas that transport the agreement of charts from a node to its children.

\begin{lemma}[A shared pair]
\label{lem:shared-pair}
Let $x$ be good at level $j$, and suppose that $y=\up_j(x)$ is good at level $j+1$. Then there are points $u,v\in\Gamma$ within distance $r_{j+1}$ of $x$, with $d(u,v)\ge r_j$, such that $\varphi_{x,j}(u)<\varphi_{x,j}(v)\iff\varphi_{y,j+1}(u)<\varphi_{y,j+1}(v)$.
\end{lemma}

\begin{proof}
If $y=x$, then $x$ is oriented at level $j+1$, so $j+1\le b(x)$. Take $u=x$ and $v=w_j(x)$, and apply \cref{lem:node-charts}(c), noting that $d(u,v)=r_j>30\eps r_{j+1}$. If $y\ne x$, then $b(x)=j$ and $y=\pi(x)$. Take $u=y$ and $v=x$, so that $d(u,v)>r_j$. By \cref{lem:node-charts}(b), $\varphi_{x,j}(y)<\varphi_{x,j}(x)$ holds if and only if $\sigma(x)=\Right$. Since $y$ is good at level $j+1$ and $x$ is a child of $y$ with birth level $j$, the same holds for $\varphi_{y,j+1}$.
\end{proof}

\begin{lemma}[Alignment passes to children]
\label{lem:align-child}
Let $z$ be a site and $x$ a node with $d(z,x)\le 159r_j$. Suppose that $x$ is good at level $j$ and that $y=\up_j(x)$ is good at level $j+1$. Let $g$ be an $\eps r_j$-chart of $\Dom_j(z)$, and let $h$ be a function such that $g$ and $h$ agree above $30\eps r_{j+1}$ on $\Dom_j(z)\cap\Dom_{j+1}(z)$, and $\varphi_{y,j+1}$ and $h$ agree above $30\eps r_{j+1}$ on $\Dom_{j+1}(y)\cap\Dom_{j+1}(z)$. Then $\varphi_{x,j}$ and $g$ agree above $30\eps r_j$ on $\Dom_j(x)\cap\Dom_j(z)$.
\end{lemma}

\begin{proof}
Let $u,v$ be as in \cref{lem:shared-pair}. Using $d(x,u),d(x,v)\le r_{j+1}=\frac32r_j$ and $d(y,x)\le r_{j+1}$, both points lie in $\Dom_j(x)$, $\Dom_j(z)$, $\Dom_{j+1}(y)$, and $\Dom_{j+1}(z)$. Since $d(u,v)\ge r_j>30\eps r_{j+1}$, the four functions $\varphi_{x,j}$, $\varphi_{y,j+1}$, $h$, and $g$ all order $u$ and $v$ in the same way. Since $d(u,v)>10\eps r_j$, \cref{lem:two-charts}(b) shows that $\varphi_{x,j}$ and $g$ agree above $30\eps r_j$ on $\Dom_j(x)\cap\Dom_j(z)$.
\end{proof}

The node charts of different nodes are oriented by different decisions of the algorithm, each from the birth level of its node downwards. To compare several nodes with each other, we also need a common frame of reference that does not depend on these decisions: charts around a fixed site, at increasing levels, each oriented consistently with the one below it.

\begin{definition}[Comparison charts]
\label{def:comparison}
Let $z$ be a site that is regular at levels $j,j+1,\dots,j+n$, and let $g_0$ be a centered $\eps r_j$-chart of $\Dom_j(z)$. Define $g_1,\dots,g_n$ by
\[
  g_{k+1}=\bigl\langle f_{z,j+k+1}\bigr\rangle_{z,\,w_{j+k}(z)}^{g_k(z)<g_k(w_{j+k}(z))}\qquad(0\le k<n).
\]
\end{definition}

By \cref{lem:consecutive}(b), $g_k$ is a centered $\eps r_{j+k}$-chart of $\Dom_{j+k}(z)$, and $g_k$ and $g_{k+1}$ agree above $30\eps r_{j+k+1}$ on $\Dom_{j+k}(z)\cap\Dom_{j+k+1}(z)$.

The next proposition is the structural heart of the proof. It says that three nearby net points $z$, $w$, $v$ that appear in this order in a chart also appear in this order, or in the reverse order, in the tour, provided that their ancestors are good up to a level at which $z$ and $v$ have a common ancestor. The proof follows the three ancestor paths upwards, using the comparison chart $g_k$ at level $j+k$ (\cref{fig:order}). Since taking ancestors is monotone in charts (\cref{cor:parent-monotone}), the three paths do not cross, and since the paths of $z$ and $v$ meet, all three paths meet. From the top down, we then align the node charts of the ancestors with the comparison charts, using \cref{lem:align-child}. Finally, for two of the three points, let $y$ be the lowest common ancestor. Just below $y$ the two ancestors are different nodes of the block of $y$, and since $y$ is good, its chart, which agrees with the comparison chart, orders them in the tour (\cref{lem:good-children}). Refinement (\cref{lem:refinement}) then transfers this order to the two points.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1.15cm,y=0.95cm,font=\small]
  \foreach \y/\l/\g in {0/j/g_0,1/j+1/g_1,2/j+m/g_m,3/j+n/g_n} {\draw[black!25] (-0.3,\y) -- (4.6,\y); \node[left] at (-0.3,\y) {$\l$}; \node[right,black!60] at (4.6,\y) {$\g$};}
  \node[black!45] at (-0.8,1.55) {$\vdots$};
  \coordinate (z0) at (0.4,0); \coordinate (w0) at (1.9,0); \coordinate (v0) at (3.7,0);
  \coordinate (z1) at (0.7,1); \coordinate (w1) at (1.7,1); \coordinate (v1) at (3.5,1);
  \coordinate (y) at (1.2,2); \coordinate (v2) at (3.3,2); \coordinate (u) at (2.2,3);
  \draw[thick] (z0)--(z1); \draw[thick] (w0)--(w1); \draw[thick,blue!60!black] (z1)--(y); \draw[thick,blue!60!black] (w1)--(y); \draw[thick] (v0)--(v1)--(v2)--(u); \draw[thick] (y)--(u);
  \foreach \q in {z0,w0,v0,z1,w1,v1,v2} \fill (\q) circle (1.8pt);
  \fill[blue!60!black] (y) circle (2.4pt) node[left=3pt,black] {$y$};
  \fill (u) circle (2.4pt) node[above=2pt] {$u$};
  \node[below=1pt] at (z0) {$z$}; \node[below=1pt] at (w0) {$w$}; \node[below=1pt] at (v0) {$v$};
\end{tikzpicture}
\caption{The proof of \cref{prop:order}. The ancestors of $z$, $w$, and $v$ are drawn at their positions in the comparison charts $g_k$, at the levels $j+k$. The ancestor paths do not cross, and they all meet at $u$. The node $y$, where the paths of $z$ and $w$ meet, is good, so its chart, which agrees with $g_m$, orders the two nodes just below $y$ on these paths (blue) in the tour.}
\label{fig:order}
\end{figure}

\begin{proposition}[Order preservation]
\label{prop:order}
Let $j$ be a level and $n\ge1$. Let $z,w,v\in\Net_j$ with $d(z,w)\le156r_j$ and $d(z,v)\le 156r_j$, and let $g_0$ be a centered $\eps r_j$-chart of $\Dom_j(z)$ with $g_0(z)<g_0(w)<g_0(v)$. Suppose that
\begin{enumerate}[label=(\roman*)]
\item $z$ is regular at the levels $j,j+1,\dots,j+n$;
\item for every $p\in\{z,w,v\}$ and every $1\le k\le n$, the node $\anc_{j+k}(p)$ is good at level $j+k$; and
\item $\anc_{j+n}(z)=\anc_{j+n}(v)$.
\end{enumerate}
Then $z\prec w\prec v$ or $v\prec w\prec z$.
\end{proposition}

\begin{proof}
Let $g_0,\dots,g_n$ be the comparison charts of \cref{def:comparison}. Let $Q=\{z,w,v\}$, and write $A_k(p)=\anc_{j+k}(p)$ for $p\in Q$ and $0\le k\le n$.

\emph{Step 1 (locality).} By \cref{lem:ancestors}(a), $d(z,A_k(p))\le 156r_j+3r_{j+k}\le 159r_{j+k}$. In particular $A_{k'}(p)\in\Dom_{j+k}(z)$ whenever $k'\le k$.

\emph{Step 2 (monotonicity).} If $p,q\in Q$ and $g_0(p)\le g_0(q)$, then $g_k(A_k(p))\le g_k(A_k(q))$ for all $0\le k\le n$. We use induction on $k$. Suppose the claim holds for some $k<n$. If $A_k(p)=A_k(q)$ there is nothing to prove. Otherwise $A_k(p)$ and $A_k(q)$ are distinct nodes of $\Net_{j+k}$, so they are more than $r_{j+k}>30\eps r_{j+k+1}$ apart. Their values under the chart $g_k$ are therefore distinct, so $g_k(A_k(p))<g_k(A_k(q))$. By agreement of $g_k$ and $g_{k+1}$, $g_{k+1}(A_k(p))<g_{k+1}(A_k(q))$. Now apply \cref{cor:parent-monotone} to the chart $g_{k+1}$, whose error $\eps r_{j+k+1}$ satisfies $3\eps r_{j+k+1}<r_{j+k}$. The four points involved lie in $\Dom_{j+k+1}(z)$ by Step~1. This gives $g_{k+1}(A_{k+1}(p))\le g_{k+1}(A_{k+1}(q))$.

\emph{Step 3 (all three paths meet).} By Step~2 and~(iii), $g_n(A_n(z))\le g_n(A_n(w))\le g_n(A_n(v))=g_n(A_n(z))$. If $A_n(w)\ne A_n(z)$, these two nodes of $\Net_{j+n}$ would have distinct chart values. Hence $A_n(z)=A_n(w)=A_n(v)$; call this node $u$.

\emph{Step 4 (fixing a global sign).} $u$ is good, hence regular, at level $j+n$. Let $a=w_{j+n-1}(u)$. The points $u$ and $a$ lie in $\Dom_{j+n}(u)\cap\Dom_{j+n}(z)$ and are $r_{j+n-1}>10\eps r_{j+n}$ apart. Choose $\tau\in\{+1,-1\}$ such that $\tau g_n$ orders $u$ and $a$ in the same way as $\varphi_{u,j+n}$, and let $c_k=\tau g_k$ for $0\le k\le n$. By \cref{lem:two-charts}(b), $\varphi_{u,j+n}$ and $c_n$ agree above $30\eps r_{j+n}$ on $\Dom_{j+n}(u)\cap\Dom_{j+n}(z)$. Consecutive charts $c_k$ and $c_{k+1}$ agree in the same way as $g_k$ and $g_{k+1}$.

\emph{Step 5 (alignment).} For every $p\in Q$ and $1\le k\le n$, the chart $\varphi_{A_k(p),j+k}$ agrees with $c_k$ above $30\eps r_{j+k}$ on $\Dom_{j+k}(A_k(p))\cap\Dom_{j+k}(z)$. We use downward induction on $k$. For $k=n$ this is Step~4, since $A_n(p)=u$. For $1\le k<n$, apply \cref{lem:align-child} with $x=A_k(p)$, $y=A_{k+1}(p)=\up_{j+k}(x)$, $g=c_k$, and $h=c_{k+1}$. The hypotheses hold by~(ii), Step~1, the agreement of $c_k$ and $c_{k+1}$, and the induction hypothesis.

\emph{Step 6 (pairs).} Let $p,q\in Q$ with $g_0(p)<g_0(q)$. We show that $p\prec q$ if $\tau=+1$ and $q\prec p$ if $\tau=-1$. Applying this to the pairs $(z,w)$ and $(w,v)$ proves the proposition. Let $m$ be the smallest index with $A_m(p)=A_m(q)$. Then $1\le m\le n$, since $p\ne q$ and $A_n(p)=u=A_n(q)$. Let $k=m-1$ and $y=A_m(p)=A_m(q)$, so that $y=\up_{j+k}(A_k(p))=\up_{j+k}(A_k(q))$. As in Step~2, $g_k(A_k(p))<g_k(A_k(q))$, and hence $g_{k+1}(A_k(p))<g_{k+1}(A_k(q))$. So $c_{m}(A_k(p))<c_{m}(A_k(q))$ if $\tau=+1$, and the reverse inequality holds if $\tau=-1$. Both points lie in $\Dom_{j+m}(y)\cap\Dom_{j+m}(z)$ and are more than $r_{j+k}>30\eps r_{j+m}$ apart. By Step~5 the chart $\varphi_{y,j+m}$ orders them in the same way as $c_m$. Since $y$ is good at level $j+m$, \cref{lem:good-children} gives $A_k(p)\prec A_k(q)$ if $\tau=+1$, and $A_k(q)\prec A_k(p)$ if $\tau=-1$. Finally, \cref{lem:refinement}(a) transfers this order to $p$ and $q$.
\end{proof}

\subsection{Mistakes of the side rule}
\label{sec:mistakes}

We continue in the setting of \cref{sec:orientation}. In this section we show that mistakes are rare: if we select, for each node, one level at which it is mistaken, then the sum of $r_j$ over the selected levels is at most $5L$ (\cref{thm:mistakes}). Summing $r_j$ over all pairs of a node and a level at which it is mistaken therefore gives at most $15L$, by \cref{lem:geometric}(b) applied to the largest such level of each node.

\paragraph{Mistakes happen far below the birth level.}
At its birth level, a node sees its parent and its new children in one chart, and there the side rule is correct by \cref{lem:side-rule}. Mistakes can therefore only happen much further down.

\begin{lemma}[Mistakes are small]
\label{lem:mistake-scale}
If $p$ is mistaken at level $j$ and $b=b(p)$, then $r_j<r_b/10$.
\end{lemma}

\begin{proof}
Let $a=\pi(p)$, and let $x$ be a child of $p$ with $b(x)=j-1$ such that $\varphi_{p,j}(p)<\varphi_{p,j}(x)\iff\sigma(x)=\Right$ fails. Suppose that $r_j\ge r_b/10$. Let $\varphi=\varphi_{p,b}$, an $\eps r_b$-chart of $\Dom_b(p)$. The points $a,p,x$ lie in $\Dom_b(p)$, because $d(p,a)\le r_{b+1}$ and $d(p,x)\le r_j\le r_b$. Moreover, $d(p,x)>r_{j-1}\ge r_b/15>3\eps r_b$ and $d(p,x)\le r_b<d(a,p)$. Hence \cref{lem:side-rule} applies:
\[
  d(a,p)\le d(a,x)\iff\bigl(\varphi(a)<\varphi(p)\iff\varphi(p)<\varphi(x)\bigr).
\]
By the side rule, $d(a,p)\le d(a,x)$ holds exactly when $\sigma(x)=\sigma(p)$. By \cref{lem:node-charts}(b), $\varphi(a)<\varphi(p)$ holds exactly when $\sigma(p)=\Right$. Combining the three equivalences (or checking the four combinations of $\sigma(p)$ and $\sigma(x)$), we get $\sigma(x)=\Right\iff\varphi(p)<\varphi(x)$. Finally, $x\in\Dom_k(p)$ for all $j\le k\le b$ and $d(p,x)>r_b/15>30\eps r_b$, so \cref{lem:node-charts}(d) shows that $\varphi_{p,j}$ orders $p$ and $x$ in the same way as $\varphi$. Hence $\varphi_{p,j}(p)<\varphi_{p,j}(x)\iff\sigma(x)=\Right$, a contradiction.
\end{proof}

\paragraph{The witness of a mistake.}
A mistake means that the curve visits the parent, the node, and the misplaced child in an order that is inconsistent with their distances. By the triangle inequality, the polygon through these three points then makes a detour. We now extract such a configuration from the curve. The curve may visit these points in either direction, so we compare times with respect to a direction $\vartheta\in\{+1,-1\}$: we write $s<_\vartheta s'$ if $\vartheta s<\vartheta s'$. Thus $<_{+1}$ is the usual order of times, and $<_{-1}$ is the order in which the curve visits its points when it is traversed backwards.

For a node $p$ that is oriented at level $j$, the \emph{inward chart} is $\psi_{p,k}=\varphi_{p,k}$ if $\sigma(p)=\Right$ and $\psi_{p,k}=-\varphi_{p,k}$ if $\sigma(p)=\Left$, for $j\le k\le b(p)$. By \cref{lem:node-charts}(b), $\psi_{p,b(p)}(\pi(p))<0$: the parent lies on the negative side. By \cref{lem:node-charts}(c), consecutive inward charts agree in the same way as consecutive node charts.

The proof of the witness lemma follows a passage through the neighborhood of the node down the levels, one level at a time, with the following lemma.

\begin{lemma}[Descending one level]
\label{lem:descend}
Let $h>0$, $p\in Y$, and let $f$ be an $\eps h$-chart of $Y$ with $f(p)=0$. Let $\gamma|_{[a,b]}$ be an $(\eps h/100)$-straight passage through $B(p,8h)$ with image in $Y$, with $f(\gamma_a)\le f(\gamma_b)$, and with a point $\gamma_m$ satisfying $d(p,\gamma_m)\le 2h$. Let $h'=\frac23 h$. Let $Y'$ be a set that contains every point $\gamma_t$ ($t\in[a,b]$) with $d(p,\gamma_t)\le 8h'$, and let $g$ be a function that agrees with $f$ above $30\eps h$ on $Y\cap Y'$. Then there are $a\le a'\le m'\le b'\le b$ such that $\gamma|_{[a',b']}$ is a passage through $B(p,8h')$, $d(p,\gamma_{m'})\le 2h'$, and $g(\gamma_{a'})<g(\gamma_{b'})$.
\end{lemma}

\begin{proof}
By \cref{lem:centered-passage}(b) with $x=p$, there is $m'\in[a,b]$ with $d(p,\gamma_{m'})\le 2\eps h<2h'$. Since $\gamma_a$ and $\gamma_b$ are at distance $8h>8h'$ from $p$, \cref{lem:passages}(a) gives a passage $\gamma|_{[a',b']}$ through $B(p,8h')$ with $a\le a'\le m'\le b'\le b$. By straightness,
\[
  d_{a'b'}\ge d_{a'm'}+d_{m'b'}-\eps h/100\ge 2(8h'-2\eps h)-\eps h/100>30\eps h.
\]
If $f(\gamma_{a'})\ge f(\gamma_{b'})$, then $f(\gamma_{a'})-f(\gamma_{b'})\ge d_{a'b'}-\eps h>\eps h/100+2\eps h$, contradicting \cref{lem:arc-in-chart}(a). Hence $f(\gamma_{a'})<f(\gamma_{b'})$, and since $\gamma_{a'},\gamma_{b'}\in Y\cap Y'$ are more than $30\eps h$ apart, also $g(\gamma_{a'})<g(\gamma_{b'})$.
\end{proof}

\begin{lemma}[Witness of a mistake]
\label{lem:mistake-witness}
Let $p$ be mistaken at level $j$, let $b=b(p)$ and $a=\pi(p)$, and let $x$ be a child of $p$ with $b(x)=j-1$ that violates the condition of \cref{def:good}. Then there are a direction $\vartheta\in\{+1,-1\}$ and times $t$, $m$, and $q$ in $[0,L]$ with $t<_\vartheta m$ such that
\begin{enumerate}[label=(\roman*)]
\item $\gamma(t)=a$, $d(\gamma(m),p)\le4\eps r_j$, and $d(\gamma(q),x)\le 4\eps r_j$;
\item either $q<_\vartheta m$ and $d(p,x)\le\partial(a,x,p)$, or $m<_\vartheta q$ and $d(p,x)\le\partial(a,p,x)$;
\item the arc of $\gamma$ between the times $t$ and $m$ lies in $B(p,8r_b)$ and is $(\eps r_b/100)$-straight;
\item the arc of $\gamma$ between the times $m$ and $q$ lies in $B(p,8r_j)$ and is $(\eps r_j/100)$-straight.
\end{enumerate}
\end{lemma}

\Cref{fig:witness} shows the first case of~(ii). The curve is straight near the parent $a$ and the node $p$ at the precision of level $b$, and near $p$ and $x$ at the precision of level $j$. Nevertheless the order in which it visits $a$, $p$, and $x$ is inconsistent with the distances: it visits $x$ between $a$ and $p$, although $x$ is not closer to $a$ than $p$ is. This forces a detour of size at least $d(p,x)$ in the polygon through these three points. Since the curve is straight near $p$ and $x$, the inconsistency is not caused by a bend near $p$; it comes from a shortcut between $a$ and $p$ elsewhere in the space, which is too small to be visible at the precision of level $b$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \draw[thick,red!70!black,-{Stealth[length=2.2mm]}] (0,0) arc[start angle=139.4, end angle=30, radius=4.61];
  \draw[dashed,black!60] (0,0) -- (7,0);
  \node[black!70,font=\footnotesize] at (3.5,-0.3) {shortcut of length $D$};
  \fill (0,0) circle (1.9pt) node[left=2pt] {$a$};
  \fill (6.144,0.776) circle (1.9pt) node[above right=0pt] {$x$};
  \fill (7.0,0) circle (1.9pt) node[below left=1pt] {$p$};
  \node[red!70!black,font=\footnotesize] at (3.5,1.9) {length $D+h/2$ from $a$ to $x$};
  \node[red!70!black,font=\footnotesize] at (6.88,0.66) {$h$};
\end{tikzpicture}
\caption{The witness of a mistake (\cref{lem:mistake-witness}), in the case that the curve (solid) visits $a$, then $x$, then $p$, although $x$ is not closer to $a$ than $p$ is. Here the distances are those along the curve, except that a shortcut from $a$ to $p$ (dashed) makes $d(a,p)=D$, so that $d(a,x)=D+h/2$ and $d(p,x)=h$. The side rule places $x$ beyond $p$, but the polygon through $a$, $x$, and $p$ in the order of the curve makes the detour $\partial(a,x,p)=\frac32h\ge d(p,x)$; the other defect, $\partial(a,p,x)=\frac h2$, would be too small. When $h$ is tiny compared to $D$, the shortcut is invisible at the precision at which the curve is straight near $a$ and $p$.}
\label{fig:witness}
\end{figure}

\begin{proof}
Write $H=r_b$ and $\psi_k=\psi_{p,k}$. By \cref{lem:mistake-scale}, $r_j<H/10$.

\emph{A passage through the parent.} Let $t$ be a time with $\gamma(t)=a$. We have $d(p,a)\le\frac32H<8H$ and $d(p,o)>1024H$, since $p$ is regular at level $b$. By \cref{lem:passages}(a), there is a passage $\gamma|_{[u_0,v_0]}$ through $B(p,8H)$ with $u_0\le t\le v_0$. By~\ref{R2} at level $b$, this passage is $(\eps H/100)$-straight, and it lies in $\Dom_b(p)$. If $\psi_b(\gamma(u_0))\le\psi_b(\gamma(v_0))$, let $\vartheta=+1$. Otherwise let $\vartheta=-1$. In this case, for the rest of the proof we replace $\gamma$ by the reversed curve $s\mapsto\gamma(L-s)$, and we replace the times $t$, $u_0$, $v_0$ by $L-t$, $L-v_0$, $L-u_0$, respectively. Then still $u_0\le t\le v_0$ and $\gamma(t)=a$, and now $\psi_b(\gamma(u_0))<\psi_b(\gamma(v_0))$. The reversed curve is again a closed $1$-Lipschitz curve with image $\Gamma$ and base point $o$, and it has the same passages and the same straight arcs (traversed backwards), because $\partial(x,y,z)=\partial(z,y,x)$. So in both cases $\psi_b(\gamma(u_0))\le\psi_b(\gamma(v_0))$, and we prove (i)--(iv) for the usual order of times. Translating every time $s$ back into $L-s$ then gives the lemma, since this translation turns the usual order into $<_\vartheta$.

\emph{Descending.} Apply \cref{lem:descend} for the levels $k=b,b-1,\dots,j+1$ in turn, with $h=r_k$, $f=\psi_k$, $Y=\Dom_k(p)$, $Y'=\Dom_{k-1}(p)$, and $g=\psi_{k-1}$. Initially the passage contains the point $\gamma(t)=a$ with $d(p,a)\le 2H$. Each application uses that the current passage is $(\eps r_k/100)$-straight, which holds by~\ref{R2} at level $k$. We obtain a passage $\gamma|_{[u,v]}$ with $[u,v]\subseteq[u_0,v_0]$ through $B(p,8r_j)$, along which $\psi_j(\gamma(u))<\psi_j(\gamma(v))$. It is $(\eps r_j/100)$-straight by~\ref{R2} at level $j$.

\emph{Visits.} By \cref{lem:centered-passage}(b), applied with $h=r_j$, $e=\eps r_j$, and $\delta=\eps r_j/100$, the passage $[u,v]$ visits $p$ and $x$ up to distance $2\eps r_j$, since $d(p,x)\le r_j$. That is, there are $m,q\in[u,v]$ with $d(\gamma(m),p)\le 2\eps r_j$ and $d(\gamma(q),x)\le 2\eps r_j$. This proves~(i), and also~(iii) and~(iv), since both arcs lie in the respective passages.

\emph{The parent comes first.} Let $s\in[u_0,v_0]$ with $d(p,\gamma(s))\le 2r_j$; this applies to $s=m$ and $s=q$. We claim that $s>t$. On the one hand, $\psi_b(a)<0$ and $|\psi_b(a)|\ge d(a,p)-\eps H>H-\eps H$, so $\psi_b(\gamma(t))<-H+\eps H$. On the other hand, $\psi_b(\gamma(s))\ge -2r_j-\eps H>-H/5-\eps H$. If $s\le t$, then \cref{lem:arc-in-chart}(a) for the passage $[u_0,v_0]$ would give $\psi_b(\gamma(s))-\psi_b(\gamma(t))\le\eps H/100+2\eps H$, whereas the left-hand side exceeds $\frac45H-2\eps H$. Hence $t<m$.

\emph{The mistake.} By the side rule, $\sigma(x)=\sigma(p)$ holds exactly when $d(a,p)\le d(a,x)$. Unwinding the definition of $\psi_j$ shows that the violated condition of \cref{def:good} is equivalent to
\[
  \psi_j(x)>0\iff d(a,x)<d(a,p).
\]
Indeed, if $\sigma(p)=\Right$, then $\psi_j=\varphi_{p,j}$ and the condition reads ``$\psi_j(x)>0\iff\sigma(x)=\sigma(p)$''. If $\sigma(p)=\Left$, then $\psi_j=-\varphi_{p,j}$ and the condition reads ``$\psi_j(x)<0\iff\sigma(x)\ne\sigma(p)$''. Here $\psi_j(x)\ne0$, since $|\psi_j(x)|\ge d(p,x)-\eps r_j>r_{j-1}-\eps r_j>20\eps r_j$. If $\psi_j(x)<0$, then $d(a,p)\le d(a,x)$, so $d(p,x)\le\partial(a,x,p)$ by \cref{lem:defect}\ref{it:defect-compare}. Moreover $\psi_j(p)-\psi_j(x)>20\eps r_j>\eps r_j/100+12\eps r_j$, so \cref{lem:arc-in-chart}(c) gives $q<m$. If $\psi_j(x)>0$, then $d(a,x)<d(a,p)$ and $d(p,x)\le\partial(a,p,x)$, and similarly $m<q$. This proves~(ii).
\end{proof}

\paragraph{The mistake budget.}
We can now state the main result of this section.

\begin{theorem}[Mistakes are rare]
\label{thm:mistakes}
Let $\mathcal M$ be a set of nodes, and for every $p\in \mathcal M$ let $\ell(p)$ be a level at which $p$ is mistaken. Then
\[
  W:=\sum_{p\in \mathcal M}r_{\ell(p)}\le 5L.
\]
\end{theorem}

Here is the idea of the proof. Every mistaken node $p$ gives three marks on the curve: its parent $a$, the node $p$ itself (the \emph{pivot}), and the misplaced child $x$. The two defects $\partial(a,x,p)$ and $\partial(a,p,x)$ add up to $2d(p,x)$, so one of them is at least $d(p,x)$, and the other one may be much smaller. By \cref{lem:mistake-witness}, the polygon through the three marks in the order of their times makes the right one of the two detours: its detour is at least $d(p,x)$. These detours cannot simply be added up, because the triples of different nodes overlap. We therefore build a single polygon through all marks, adding the marks in decreasing order of their levels (their \emph{stages}), and we let the credits record how the polygon grows. Three different notions of order are involved: the times of the marks on the curve, which determine the polygon; the stages, which determine the order in which marks are added; and the arrival order of the requests, which only breaks ties.

Orient the curve so that the parent mark of $p$ comes before its pivot mark. When the marks of stage $b(p)$ have been added, the left neighbor label of the pivot mark is $a$: the marks between the parent mark and the pivot mark lie near the straight arc from $a$ to $p$, so their labels are $a$ or $p$. Much later, when the marks of stage $\ell(p)-1$ have been added, the child mark is present, and by the same reasoning $x$ is a neighbor label of the pivot mark, on the left or on the right. In the meantime other marks may have been inserted between $a$ and $p$, so the left neighbor of the pivot may have changed. This is why \cref{lem:credits} compares the earlier neighbor $a$ with the later neighbor $x$, rather than the current neighbors with each other: it shows that $c(p)\ge\partial(a,x,p)$ if $x$ is the left neighbor and $c(p)\ge\partial(a,p,x)$ if it is the right neighbor, and this is exactly the defect bounded by \cref{lem:mistake-witness}.

The claims about neighbors need that the marks near the arcs of $p$ sit close to their labels. The parent marks do, since they are placed at times at which the curve visits the parent. But the pivot and child marks are placed on the straight passage through the ball of the parent, at times at which the curve passes close to the pivot and the child; the curve may visit these points themselves only on other passages, far away in time. So the pivot and child marks of a node $q$ are only within $4\eps r_{\ell(q)}$ of their labels. If $q$ is mistaken at a much coarser level than $p$, this displacement can be large compared to the scale of $p$, and such a displaced mark near the arcs of $p$ could have a label other than $a$, $p$, or $x$. Nodes $p$ for which some nearby mark is far from its label are called \emph{flagged}, and they are paid for by the total displacement, which is tiny.

The credits work because of the triangle inequality. Suppose that the pivot mark of $p$ has the left neighbor label $\lambda$, and that a new mark with label $\lambda'$ is inserted between them. Then
\[
  \partial(a,\lambda',p)-\partial(a,\lambda,p)=d(a,\lambda')-d(a,\lambda)+d(\lambda',p)-d(\lambda,p)\le\partial(\lambda,\lambda',p),
\]
since $d(a,\lambda')\le d(a,\lambda)+d(\lambda,\lambda')$, and $\partial(\lambda,\lambda',p)$ is exactly the amount by which the polygon grows, which is credited to $p$. Insertions elsewhere do not change the left neighbor of the pivot. So the defect $\partial(a,\lambda,p)$ between the old neighbor $a$ and the current neighbor $\lambda$ never exceeds the credit of $p$. The following definitions and lemmas make this precise, also for neighbors on the right and for several marks with the same label.

\paragraph{Inscribed polygons and credits.}
To account for the detours of \cref{lem:mistake-witness}, we place points on the curve and connect them in the order of the curve.

\begin{definition}[Marks and inscribed polygons]
A \emph{family of marks} consists of a finite index set $I$ and, for every $\mu\in I$, a time $\tau_\mu\in[0,L]$ and a site $y_\mu$, the \emph{label} of the mark $\mu$. Distinct indices are distinct marks, even if their times and their labels coincide. The \emph{displacement} of $\mu$ is $d(\gamma(\tau_\mu),y_\mu)$. Fix a total order $\sqsubseteq$ on $I$ that refines the order of the times ($\tau_\mu<\tau_\nu$ implies $\mu\sqsubset\nu$). The \emph{inscribed polygon} of a subfamily is the cyclic sequence of the labels of its marks, in the order $\sqsubseteq$.
\end{definition}

\begin{lemma}[Inscribed polygons are short]
\label{lem:inscribed}
The length of an inscribed polygon is at most $L$ plus twice the sum of the displacements of its marks.
\end{lemma}

\begin{proof}
Consider the cyclic sequence of the points $\gamma(\tau_\mu)$ in the order $\sqsubseteq$. Since $\gamma$ is $1$-Lipschitz, the distance between consecutive points is at most the elapsed time. The closing distance, from the last point back to the first, is at most the time from the last mark to $L$ plus the time from $0$ to the first mark, because $\gamma(0)=\gamma(L)$. So this sequence has length at most $L$. Replacing every $\gamma(\tau_\mu)$ by $y_\mu$ changes the length of each of the two incident edges by at most the displacement.
\end{proof}

We will build an inscribed polygon by adding its marks one at a time, in an order of our choice, each at its place in the order $\sqsubseteq$. The \emph{polygon at a given moment} is the inscribed polygon of the marks added so far. Every label $Y$ holds a \emph{credit} $c(Y)\ge0$, initially $0$. When a mark $\nu$ is added between the marks $\nu^-$ and $\nu^+$ that are cyclically consecutive at that moment, the length of the polygon grows by $\Delta=\partial(y_{\nu^-},y_\nu,y_{\nu^+})$ (\cref{lem:defect}\ref{it:defect-insert}). We then add $\Delta$ to the credit of each of the distinct labels among $y_{\nu^-},y_\nu,y_{\nu^+}$. Since there are at most three such labels and the lengths of the increments add up to the final length,
\begin{equation}
\label{eq:total-credit}
  \sum_Y c(Y)\le 3\cdot(\text{length of the final polygon}).
\end{equation}
Credits never decrease.

For a mark $\mu$ with label $Y$ in the polygon, its \emph{left neighbor label} $\lambda(\mu)$ is the label of the nearest mark before $\mu$ (cyclically) whose label is different from $Y$, or $Y$ if there is no such mark. The \emph{right neighbor label} $\varrho(\mu)$ is defined symmetrically. Several marks with label $Y$ may sit next to $\mu$; the neighbor labels skip them.

\begin{lemma}[One step]
\label{lem:one-step}
Suppose that a mark $\nu$ with label $V$ is added. Let $\mu\ne\nu$ be a mark with label $Y$ that was already present, with neighbor labels $\lambda,\varrho$ before the step and $\lambda',\varrho'$ after it, and let $g\ge0$ be the amount added to $c(Y)$ in this step. Then:
\begin{enumerate}[label=(\alph*)]
\item $\partial(\lambda',Y,\varrho')\le\partial(\lambda,Y,\varrho)+g$;
\item for every point $a$: $\partial(a,\lambda',Y)\le\partial(a,\lambda,Y)+g$ and $\partial(a,Y,\lambda')\le\partial(a,Y,\lambda)+g$, and the same two inequalities hold with $\lambda,\lambda'$ replaced by $\varrho,\varrho'$;
\item the new mark satisfies $\partial(\lambda(\nu),V,\varrho(\nu))\le c(V)$ after the step, provided that every mark present before the step satisfies the inequality $\partial(\lambda(\mu),y_\mu,\varrho(\mu))\le c(y_\mu)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) and (b). If $V=Y$, or if $\nu$ is added outside the stretch of the polygon between the marks that realize $\lambda$ and $\varrho$, then $\lambda'=\lambda$ and $\varrho'=\varrho$, and there is nothing to prove since $g\ge0$. Otherwise, by the left-right symmetry of all definitions, we may assume that $\nu$ is added on the left side of $\mu$, so that $\lambda'=V$. Then $\nu^+$ has label $Y$, so $Y$ receives the full increment, $g=\Delta$. There are two cases.

\emph{Case 1: $\nu^-$ also has label $Y$.} (This includes the case that all labels were $Y$, when also $\varrho'$ may become $V$.) Then $g=\partial(Y,V,Y)=2d(Y,V)$. Every defect with $V$ and $Y$ in two consecutive positions is at most $2d(V,Y)$ by \cref{lem:defect}\ref{it:defect-twice}, and the old defects are nonnegative, so all inequalities in~(a) and~(b) hold.

\emph{Case 2: $\nu^-$ realizes $\lambda$.} Then $\varrho'=\varrho$ and $g=\partial(\lambda,V,Y)$. Part~(a) follows from \cref{lem:defect}\ref{it:defect-update}: $\partial(\varrho,Y,V)\le\partial(\varrho,Y,\lambda)+\partial(Y,V,\lambda)$. For~(b), $\partial(a,Y,V)\le\partial(a,Y,\lambda)+\partial(Y,V,\lambda)$ by the same inequality, and $\partial(a,V,Y)-\partial(a,\lambda,Y)-\partial(\lambda,V,Y)=d(a,V)-d(a,\lambda)-d(\lambda,V)\le0$. The inequalities for $\varrho$ are trivial, since $\varrho'=\varrho$.

(c) If $\nu^-$ or $\nu^+$ has label $V$, then $\nu$ has the same neighbor labels as that mark had before the step, and the claim follows from the assumption, since credits do not decrease. Otherwise $\lambda(\nu)=y_{\nu^-}$ and $\varrho(\nu)=y_{\nu^+}$, so $\partial(\lambda(\nu),V,\varrho(\nu))=\Delta$, and $V$ receives $\Delta$. (If the polygon was empty, both sides are $0$.)
\end{proof}

\begin{lemma}[Credits pay for neighbors]
\label{lem:credits}
At every moment, every mark $\mu$ in the polygon satisfies $\partial(\lambda(\mu),y_\mu,\varrho(\mu))\le c(y_\mu)$. Moreover, let $\mu$ be a mark with label $Y$ that is present at some moment, with neighbor labels $\lambda_1,\varrho_1$, and consider any later moment, with neighbor labels $\lambda_2,\varrho_2$ of $\mu$ and credit $c(Y)$. Then
\[
  \partial(\lambda_1,\lambda_2,Y)\le c(Y),\quad \partial(\lambda_1,Y,\varrho_2)\le c(Y),\quad
  \partial(\varrho_1,\varrho_2,Y)\le c(Y),\quad \partial(\varrho_1,Y,\lambda_2)\le c(Y).
\]
\end{lemma}

\begin{proof}
The first statement follows by induction over the steps from \cref{lem:one-step}(a) and~(c). For the second, let $c_1$ be the credit of $Y$ at the earlier moment, and sum \cref{lem:one-step}(b) over the steps in between, with $a=\lambda_1$. This gives $\partial(\lambda_1,\lambda_2,Y)\le\partial(\lambda_1,\lambda_1,Y)+c(Y)-c_1\le c(Y)$, and $\partial(\lambda_1,Y,\varrho_2)\le\partial(\lambda_1,Y,\varrho_1)+c(Y)-c_1\le c(Y)$, using the first statement at the earlier moment. The other two inequalities are symmetric.
\end{proof}

The proof also uses that a chart allows only a bounded number of well-separated points in a bounded region.

\begin{lemma}[Packing in a chart]
\label{lem:chart-packing}
Let $h>0$, let $f$ be an $\eps h$-chart of $Y$, let $z\in Y$, and let $T\subseteq Y$ be $h$-separated with $d(z,x)\le 16h$ for all $x\in T$. Then $|T|\le 40$.
\end{lemma}

\begin{proof}
Map $x\in T$ to the integer $\lfloor (f(x)-f(z))/(0.99h)\rfloor$. Since $|f(x)-f(z)|\le 16h+\eps h<17\cdot 0.99h$, this integer lies in $\{-17,\dots,16\}$. If two distinct points $x,y\in T$ had the same integer, then $|f(x)-f(y)|<0.99h$ and $d(x,y)<0.99h+\eps h<h$, contradicting separation. Hence $|T|\le 34\le 40$.
\end{proof}

\paragraph{Proof of the mistake budget.}
\begin{proof}[Proof of \cref{thm:mistakes}]
\emph{Marks.} For every $p\in \mathcal M$ fix a child $x_p$ as in \cref{lem:mistake-witness}, together with the direction $\vartheta_p$ and the times $t_p,m_p,q_p$ given there. We use the family of marks indexed by $I=\mathcal M\times\{\mathrm{par},\mathrm{piv},\mathrm{chi}\}$. The \emph{parent mark} $(p,\mathrm{par})$ has time $t_p$ and label $\pi(p)$, the \emph{pivot mark} $(p,\mathrm{piv})$ has time $m_p$ and label $p$, and the \emph{child mark} $(p,\mathrm{chi})$ has time $q_p$ and label $x_p$. The first two have \emph{stage} $b(p)$, the third has stage $\ell(p)-1$. The label of every mark of stage $k$ is a node present at level $k$. Order the marks by time, breaking ties first by the arrival index of $p$ and then in the order $\mathrm{par},\mathrm{piv},\mathrm{chi}$. Add the marks to the polygon in decreasing order of their stage. For every level $k$, let $\mathrm{Pol}_k$ be the moment at which all marks of stage at least $k$ have been added. The parent marks have displacement $0$, and the other marks have displacement at most $4\eps r_{\ell(p)}$, so the total displacement is $\Xi\le 8\eps W$.

\emph{Intervals and flags.} The \emph{big interval} of $p$ is the closed time interval between $t_p$ and $m_p$, and its \emph{height} is $b(p)$. The \emph{small interval} of $p$ is the closed time interval between $m_p$ and $q_p$, and its height is $\ell(p)$. By \cref{lem:mistake-witness}, the curve stays within $8r_h$ of $p$ during an interval of height $h$. Call $p$ \emph{flagged} if some mark whose time lies in one of the two intervals of $p$ has displacement more than $r_h/20$, where $h$ is the height of that interval.

\emph{Flagged nodes.} For every flagged $p$, choose such a mark $\nu_p$ and the corresponding height $h_p$. Then $r_{\ell(p)}\le r_{h_p}<20\,d_{\nu_p}$, where $d_\nu$ denotes the displacement of $\nu$. Fix a mark $\nu$, a type of interval (big or small), and a level $h$, and consider the flagged nodes $p$ with $\nu_p=\nu$, this type, and $h_p=h$. They are oriented at level $h$ and lie in $\Net_h$, so they are $r_h$-separated, and they are within $8r_h$ of the point $\gamma(\tau_\nu)$. Pick one of them, $p_0$. All of them lie in $\Dom_h(p_0)$, within $16r_h$ of $p_0$, and $\varphi_{p_0,h}$ is an $\eps r_h$-chart of $\Dom_h(p_0)$. So \cref{lem:chart-packing} (with $r_h$ in the role of $h$) shows that there are at most $40$ of them. Hence, by \cref{lem:geometric}(c),
\[
  \sum_{p\text{ flagged}}r_{\ell(p)}\le\sum_\nu\ \sum_{h:\,r_h<20d_\nu}80\,r_h\le\sum_\nu 80\cdot3\cdot20\,d_\nu=4800\,\Xi.
\]

\emph{Unflagged nodes.} Let $p\in \mathcal M$ be unflagged. We claim that at the end, $c(p)>r_{\ell(p)-1}$. By symmetry we may assume that $\vartheta_p=+1$, so that $t_p<m_p$ and $<_{\vartheta_p}$ is the usual order of times; if $\vartheta_p=-1$, exchange the roles of left and right below. Let $a=\pi(p)$, $x=x_p$, $H=r_{b(p)}$, and $\ell=\ell(p)$.

First consider the moment $\mathrm{Pol}_{b(p)}$. Let $\nu$ be any mark present at that moment whose time lies in $[t_p,m_p]$, and let $y$ be its label. Then $y\in\Net_{b(p)}$ and $d_\nu\le H/20$. By \cref{lem:mistake-witness}(iii) and \cref{lem:defect}\ref{it:defect-move},
\[
  d(a,y)+d(y,p)\le d(a,p)+\frac{\eps H}{100}+2\Bigl(\frac{H}{20}+4\eps H\Bigr)<\frac32H+\frac H{10}+H/100<2H.
\]
If $y$ differed from both $a$ and $p$, then both $d(a,y)$ and $d(y,p)$ would exceed $H$, by separation of $\Net_{b(p)}$. Hence $y\in\{a,p\}$. The marks between the parent mark and the pivot mark in the order $\sqsubseteq$ have times in $[t_p,m_p]$, so the left neighbor label of the pivot mark at the moment $\mathrm{Pol}_{b(p)}$ is $a$.

Now consider the later moment $\mathrm{Pol}_{\ell-1}$. The same argument at level $\ell-1$ applies to the marks whose time lies between $m_p$ and $q_p$, using \cref{lem:mistake-witness}(iv). We have $d(p,x)\le r_\ell=\frac32r_{\ell-1}$, and every such mark has displacement at most $r_\ell/20$, so $d(p,y)+d(y,x)\le r_\ell+\eps r_\ell/100+2(8\eps r_\ell+r_\ell/20)<2r_{\ell-1}$. It shows that all these marks have label $p$ or $x$. Hence, if $q_p<m_p$, the left neighbor label of the pivot mark at that moment is $x$; if $m_p<q_p$, its right neighbor label is $x$. By \cref{lem:credits} (with $\lambda_1=a$), in the first case $\partial(a,x,p)\le c(p)$, and in the second case $\partial(a,p,x)\le c(p)$. By \cref{lem:mistake-witness}(ii), in both cases $c(p)\ge d(p,x)>r_{\ell-1}$, where the last inequality is \cref{lem:invariants}(b).

\emph{Conclusion.} Distinct nodes of $\mathcal M$ are distinct labels. By the claim,~\eqref{eq:total-credit}, and \cref{lem:inscribed},
\[
  \sum_{p\text{ unflagged}}r_{\ell(p)}=\frac32\sum_{p\text{ unflagged}}r_{\ell(p)-1}\le\frac32\sum_Y c(Y)\le\frac92\,(L+2\Xi).
\]
Together with the bound for flagged nodes, $W\le\frac92L+4809\,\Xi\le\frac92L+4809\cdot8\eps\,W$. Since $4809\cdot8\eps<0.0004$, it follows that $W\le 5L$.
\end{proof}

\subsection{Charging the tour}
\label{sec:main}

We continue in the setting of \cref{sec:orientation}, and we fix the exceptional nets $\Exc_j$ of \cref{cor:exc-nets}. For a level $j$, let $\Bad_j$ be the set of nodes that are bad at level $j$ (\cref{def:good}). Recall that $\anc_k(p)$ is the first node on the path from $p$ to the root that is present at level $k$. For $k\ge s$ we have $\anc_k(p)=\anc_k(\anc_s(p))$, and every node $q$ satisfies $d(q,\anc_s(q))<3r_s$ by \cref{lem:ancestors}(a) (applied at the level $\min\{s,b(q)\}$).

\paragraph{Bad nodes are rare.}
The budgets of \cref{sec:exceptional,sec:mistakes} bound the total weight of bad nodes.

\begin{lemma}[Bad nodes]
\label{lem:bad-nodes}
Let $\jlo\le \jtop$ be levels such that $b(p)\le \jtop$ for every non-root node $p$, and such that $r_j\le L$ for all $j$ in $J=\{\jlo,\jlo+1,\dots,\jtop\}$. Then
\[
  \sum_{j\in J}r_j\,|\Bad_j|\le\bigl(18+24\,(30+8193\,\Cexc)\bigr)L.
\]
\end{lemma}

\begin{proof}
For a non-root node $p$, let $\kappa_1(p)$ be the largest level $i\in J$ with $i\le b(p)$ at which $p$ is exceptional, and let $\kappa_2(p)$ be the largest level $i\in J$ at which $p$ is mistaken, whenever these exist. Let $j\in J$ and $p\in\Bad_j\setminus\{\rho\}$. If $p$ is not oriented at level $j$, then $p$ is exceptional at some level $i$ with $j\le i\le b(p)$. This level lies in $J$, so $j\le\kappa_1(p)$. Otherwise $p$ is mistaken at level $j$, so $j\le\kappa_2(p)$. Hence
\[
  |\Bad_j|\le 1+\bigl|\{p: j\le\kappa_1(p)\}\bigr|+\bigl|\{p: j\le\kappa_2(p)\}\bigr|.
\]
We multiply by $r_j$ and sum over $j\in J$. The first term contributes $\sum_{j\in J}r_j\le 3L$ by \cref{lem:geometric}(b). For the second term, exchanging the order of summation and using \cref{lem:geometric}(b),
\[
  \sum_{j\in J}r_j\,\bigl|\{p: j\le\kappa_1(p)\}\bigr|=\sum_p\ \sum_{j\in J,\,j\le\kappa_1(p)}r_j\le 3\sum_p r_{\kappa_1(p)}=3\sum_{i\in J}r_i|\mathcal K_i|,
\]
where $\mathcal K_i=\{p:\kappa_1(p)=i\}$. Every $\mathcal K_i$ is contained in $\Net_i$, so it is $r_i$-separated, and in particular $\frac23r_i$-separated, and it consists of sites, which lie on $\Gamma$. All its nodes are exceptional at level $i$, so each lies within $4096r_i$ of $\Exc_i$. By \cref{lem:enlargement} with $K=4096$ and $k=30$ (note $2\cdot4096+1=8193\le r_{30}/16$, as $r_{30}>191000$) and by \cref{cor:exc-nets}(b),
\[
  \sum_{i\in J}r_i|\mathcal K_i|\le 8\Bigl(30L+8193\sum_{i\in J}r_i|\Exc_i|\Bigr)\le 8\,(30+8193\,\Cexc)\,L.
\]
The third term is bounded in the same way by $3\sum_p r_{\kappa_2(p)}\le 15L$, using \cref{thm:mistakes} with $\ell=\kappa_2$. Adding up the three bounds proves the lemma.
\end{proof}

\paragraph{A net point in the middle.}
When the curve is straight near a node $z$ at level $s$, every other node $v$ that is far from $z$ (but not too far) is separated from $z$ by a net point of level $s$. This is where condition~\ref{R4} of regularity is used.

\begin{lemma}[Middle net point]
\label{lem:middle}
Let $s$ be a level, let $z$ be a site that is regular at level $s$, let $f$ be a centered $\eps r_s$-chart of $\Dom_s(z)$, and let $v\in\Dom_s(z)$ with $d(z,v)\ge 94r_s$. Then there is a node $w\in\Net_s$ with $d(z,w)\le 24r_s$ such that $f(w)$ lies strictly between $f(z)=0$ and $f(v)$.
\end{lemma}

\begin{proof}
Write $R=r_s$. Replacing $f$ by $-f$ if necessary, we may assume $f(v)>0$. Let $z=\gamma(m)$. Since $d(z,o)>1024R$, \cref{lem:passages}(a) gives a passage $\gamma|_{[a,b]}$ through $B(z,20R)$ with $a\le m\le b$. It is $(\eps R/100)$-straight by~\ref{R2} and has image in $\Dom_s(z)$. By \cref{lem:centered-passage}(a), applied with $h=\frac52R$ to $f$ or to $-f$, one of the endpoints, say $y$, satisfies $f(y)\ge 20R-\eps R$, and $d(z,y)=20R$. By~\ref{R4}, some site $q$ satisfies $d(y,q)\le\eps R$, and the node $w=\anc_s(q)\in\Net_s$ satisfies $d(q,w)<3R$. Hence $d(z,w)\le 20R+3R+\eps R\le24R$, so $w\in\Dom_s(z)$. By the chart property, $f(w)\ge f(y)-d(y,w)-\eps R\ge 20R-3R-3\eps R>0$, and $f(w)\le d(z,w)+\eps R\le 24R+\eps R<94R-\eps R\le f(v)$.
\end{proof}

\paragraph{Exits.}
The next lemma finds, for every edge $\{x,y\}$ of the tour, a level at which the ancestors of $x$ and $y$ are still different and some exceptional site or bad node is nearby.

\begin{lemma}[Exits]
\label{lem:exit}
Let $\jlo<\jtop$ be levels such that every node is present at level $\jlo$, only the root is present at level $\jtop$, and $r_j\le L$ for all $j\in J=\{\jlo,\dots,\jtop\}$. For $j\in J$, let
\[
  \mathrm{Src}_j=\Exc_j\cup\Bad_j\cup\Exc'_{j},\qquad\text{where }\Exc'_j=\Exc_{j-1}\text{ if }j-1\in J\text{ and }\Exc'_j=\emptyset\text{ otherwise.}
\]
Let $x\prec y$ be nodes that are consecutive in the tour order, and let $s$ be a level with $\jlo\le s<\jtop$ and $100r_s\le d(x,y)<150r_s$. Then there is a level $j\in J$ with $j-1\ge \jlo$ such that
\begin{enumerate}[label=(\alph*)]
\item $\anc_{j-1}(x)\ne\anc_{j-1}(y)$,
\item $d(x,y)\le 150r_j$, and
\item some point of $\mathrm{Src}_j$ is within distance $5000r_j$ of $\anc_{j-1}(x)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $z=\anc_s(x)$ and $v=\anc_s(y)$. By \cref{lem:ancestors}(a), $d(x,z),d(y,v)\le 3r_s$, so $94r_s\le d(z,v)\le 156r_s$. In particular $z\ne v$, and $z\prec v$ by \cref{lem:refinement}(b).

\emph{Case 1: $z$ is exceptional at level $s$.} Take $j=s+1$, which lies in $J$ since $s<\jtop$. Then (a) holds because $\anc_s(x)=z\ne v=\anc_s(y)$. Part (b) holds because $150r_s\le150r_{s+1}$. For~(c), $z$ is within $4096r_s\le 5000r_j$ of some point of $\Exc_s=\Exc'_j$.

\emph{Case 2: $z$ is regular at level $s$.} Let $f$ be a centered $\eps r_s$-chart of $\Dom_s(z)$. Since $d(z,v)\le 156r_s$, $v\in\Dom_s(z)$, and \cref{lem:middle} gives a node $w\in\Net_s$ with $d(z,w)\le 24r_s$ and $f(w)$ strictly between $f(z)$ and $f(v)$. Let $g_0$ be $f$ or $-f$, chosen so that $g_0(z)<g_0(w)<g_0(v)$.

Let $k\ge1$ be the smallest integer such that $z$ is exceptional at level $s+k$, or one of the nodes $\anc_{s+k}(z)$, $\anc_{s+k}(w)$, $\anc_{s+k}(v)$ is bad at level $s+k$. Such a $k$ exists with $s+k\le \jtop$, since $\anc_{\jtop}(z)$ is the root, which is bad at every level. Let $j=s+k\in J$; then $j-1\ge s\ge \jlo$.

(a) Suppose that $\anc_{j-1}(x)=\anc_{j-1}(y)$, that is, $\anc_{s+k-1}(z)=\anc_{s+k-1}(v)$. If $k=1$, this says $z=v$, which is false. If $k\ge 2$, then by the minimality of $k$, \cref{prop:order} applies with level $s$, $n=k-1$, the nodes $z,w,v$, and the chart $g_0$. It gives $z\prec w\prec v$ or $v\prec w\prec z$. The second is impossible because $z\prec v$. The first contradicts \cref{cor:adjacent}, because $w\in\Net_s$ would lie strictly between $\anc_s(x)$ and $\anc_s(y)$. Hence~(a) holds.

(b) holds because $d(x,y)<150r_s\le150r_j$.

(c) We have $d(z,\anc_{j-1}(x))=d(z,\anc_{j-1}(z))\le 3r_{j-1}$. If $z$ is exceptional at level $j$, then some point of $\Exc_j$ is within $4096r_j$ of $z$, hence within $4096r_j+3r_{j-1}\le5000r_j$ of $\anc_{j-1}(x)$. Otherwise, by the choice of $k$, some $p\in\{z,w,v\}$ has $u=\anc_j(p)\in\Bad_j$. Then $d(z,u)\le d(z,p)+3r_j\le156r_s+3r_j\le 159r_j$, so $u$ is within $159r_j+3r_{j-1}\le5000r_j$ of $\anc_{j-1}(x)$.
\end{proof}

\paragraph{Proof of the Main Theorem for distinct requests.}
We now charge every edge of the tour to its exit and apply the packing lemma.

\begin{theorem}
\label{thm:distinct}
In the setting of \cref{sec:orientation}, the tour of the algorithm has length at most $C\cdot L$, where
\[
  C=1200\,(30+10001\,\Csrc)+\frac12\quad\text{and}\quad\Csrc=\frac52\Cexc+18+24\,(30+8193\,\Cexc).
\]
\end{theorem}

\begin{proof}
If $|S|=1$, the tour of the algorithm has length $0$. Otherwise $L>0$. Let $x_0\prec x_1\prec\dots\prec x_{n-1}$ be the nodes in tour order, so that the tour has length $\sum_{i=0}^{n-2}d(x_i,x_{i+1})+d(x_{n-1},x_0)$. Any two sites split the closed curve $\gamma$ into two arcs whose lengths add up to $L$, so they are at distance at most $L/2$. In particular, the closing edge has length $d(x_{n-1},x_0)\le L/2$.

\emph{Levels.} Let $\jtop$ be the level with $r_{\jtop}\le L<r_{\jtop+1}$. Every non-root node $p$ satisfies $r_{b(p)}<d(\pi(p),p)\le L/2<r_{\jtop}$, so $b(p)<\jtop$, and only the root is present at level $\jtop$. For $i\le n-2$, let $s_i$ be the level with $r_{s_i}\le d(x_i,x_{i+1})/100<r_{s_i+1}$. Then $100r_{s_i}\le d(x_i,x_{i+1})<150r_{s_i}$, and $s_i<\jtop$ because $r_{s_i}\le L/200$. Let $\jlo$ be the smallest of all birth levels of non-root nodes and all $s_i$. Then every node is present at level $\jlo$. Let $J=\{\jlo,\dots,\jtop\}$; note that $r_j\le L$ for all $j\in J$.

\emph{Exits.} For every $i\le n-2$, \cref{lem:exit} gives a level $j_i\in J$. Let $u_i=\anc_{j_i-1}(x_i)$. Then $d(x_i,x_{i+1})\le150r_{j_i}$, and some point of $\mathrm{Src}_{j_i}$ is within $5000r_{j_i}$ of $u_i$.

\emph{Distinct exits.} If $i<i'$ and $j_i=j_{i'}=j$, then $u_i\ne u_{i'}$. Indeed, by \cref{lem:refinement}(b) and \cref{lem:exit}(a), $\anc_{j-1}(x_i)\prec\anc_{j-1}(x_{i+1})$. By \cref{lem:refinement}(b) again, $\anc_{j-1}(x_{i+1})\preceq\anc_{j-1}(x_{i'})$, because $x_{i+1}\preceq x_{i'}$. So $u_i\prec u_{i'}$.

\emph{Packing.} For $j\in J$, let $U_j=\{u_i: j_i=j\}$. By the previous paragraph, $|U_j|$ is the number of indices $i$ with $j_i=j$. The set $U_j\subseteq\Net_{j-1}$ is $r_{j-1}$-separated, that is, $\frac23r_j$-separated. It lies on $\Gamma$, and every point of $U_j$ is within $5000r_j$ of $\mathrm{Src}_j$. By \cref{cor:exc-nets}(b), \cref{lem:geometric}(d), and \cref{lem:bad-nodes},
\[
  \sum_{j\in J}r_j|\mathrm{Src}_j|\le\Cexc L+\bigl(18+24(30+8193\,\Cexc)\bigr)L+\frac32\Cexc L=\Csrc L.
\]
By \cref{lem:enlargement} with $K=5000$ and $k=30$ (note $2\cdot5000+1=10001\le r_{30}/16$),
\[
  \sum_{i=0}^{n-2}d(x_i,x_{i+1})\le150\sum_{j\in J}r_j|U_j|\le1200\,(30L+10001\,\Csrc L).
\]
Adding the closing edge proves the theorem.
\end{proof}

\subsection{Repeated requests and running time}
\label{sec:implementation}

\paragraph{Repeated requests.}
A request $x$ may coincide with an earlier request; the algorithm recognizes this because one of the revealed distances is $0$. The full algorithm runs the algorithm of \cref{sec:algorithm} on the \emph{distinct} locations, that is, on the subsequence of first occurrences. It keeps all requests at the same location in one contiguous run of the tour. A repeated request is inserted into the run of its location, for example at its end. The tour is the tour of distinct locations with every location replaced by its run. Every insertion is legal, and the length of the tour equals the length of the tour of the distinct locations, since consecutive copies are at distance $0$.

\begin{proof}[Proof of \cref{thm:main}]
Fix $t$, and let $S$ be the set of distinct locations among $x_1,\dots,x_t$. Apply \cref{thm:distinct} to a shortest tour of $S$. The tour of the algorithm has length at most $C\cdot\OPT(S)$. Moreover $\OPT(S)\le\OPT(x_1,\dots,x_t)$, because deleting points from a tour does not increase its length, by the triangle inequality. Finally, the values in \cref{tab:constants} give $\Cexc<1.9\cdot10^{12}$, $\Csrc<3.72\cdot10^{17}$, and $C<4.47\cdot10^{24}$; in \cref{thm:main} we state the rounder bound $C<5\cdot10^{24}$ of the formal statement (\cref{sec:lean}). That the algorithm runs in polynomial time, in the sense explained after \cref{thm:main}, is shown below.
\end{proof}

\paragraph{Computing the level and the parent.}
Step~1 of the algorithm can be implemented as follows. Every node $p$ \emph{proposes} the level $j_p$ with $r_{j_p-1}<d(p,x)\le r_{j_p}$, provided that $j_p\le b(p)$. Then $\ell$ is the smallest proposed level, and $\pi(x)$ is the oldest node that proposes $\ell$. This is equivalent to Step~1. Indeed, if $p\in\Net_j$ and $d(p,x)\le r_j$, then $j_p\le j\le b(p)$, so $p$ proposes a level at most $j$. Conversely, every proposed level $j_p$ qualifies in Step~1. Hence $\ell$ is the smallest proposal, and the nodes $p\in\Net_\ell$ with $d(p,x)\le r_\ell$ are exactly the nodes proposing $\ell$.

\paragraph{Maintaining the tour.}
By the description of the tour order in terms of the tree (\cref{sec:algorithm}), the tour is the order in which a depth-first traversal visits the nodes of the tree, if at every node $c$ the traversal first visits the subtrees of the children of $c$ with side $\Left$, then $c$ itself, and then the subtrees of the children with side $\Right$. Here the children with side $\Left$ are taken in decreasing order of birth level and the children with side $\Right$ in increasing order of birth level, with older children first among children of the same side and birth level. It therefore suffices to store, for every node, the list of its children in this order, into which the node itself is placed between the children with side $\Left$ and those with side $\Right$, together with the number of requests at the location of the node. A repeated request is recognized by a distance $0$, before the computation of any level, and it only increases this number. A new node is inserted into the list of its parent by a single scan, and one traversal lists the new tour, which also determines the gap that receives the new request. Suppose that every distance query, comparison, and arithmetic operation, every computation of the level $j$ with $r_{j-1}<d\le r_j$ from a distance $d>0$, and every visit or write of a cell of a list takes one unit of time. Then the $t$-th request is processed with at most $58t$ operations, so the first $t$ requests take at most $58t^2$ operations.

\paragraph{Exact arithmetic.}
Suppose that distances are given as fractions of nonnegative integers with at most $B$ bits. Then every positive distance $d$ satisfies $2^{-B}\le d\le 2^B$. Since $r_{2B}=(9/4)^B\ge 2^B$, the level $j_p$ lies between $-2B$ and $2B$, and it can be found by comparing $d(p,x)$ with $(3/2)^j=3^j/2^j$ for $j=-2B,\dots,2B$, using exact integer arithmetic. The side rule needs one more comparison of two fractions.

The tour order is maintained through the keys of \cref{sec:alg-desc}. The key of a new node is the address of its parent followed by one letter and the end letter, and the entries of all letters are bounded by $t$ and by $2B$ in absolute value. The key is inserted into the sorted list of keys with $O(t)$ comparisons of words of length at most $t$. With schoolbook arithmetic this gives at most $5000\,(t^3+t\,B^4)$ bit operations for the $t$-th request, where $B$ only needs to bound the bit lengths of the distances among $x_1,\dots,x_t$; distances between earlier requests enter because the side rule compares $d(a,x)$ with $d(a,c)$, where $c=\pi(x)$ and $a=\pi(c)$. This bound is far from optimal, but it is the one that we verified formally (\cref{sec:lean}). It already shows that the algorithm runs in polynomial time, without any advance bound on the number of requests or on the distances: the search range for the levels is computed from the distances revealed with the current request.

\section{Online metric TSP in a polynomial-size array}
\label{sec:array}

In this section we prove \cref{thm:array}. Our algorithm of \cref{sec:algorithm} cannot be simulated exactly in an array with few cells. For example, on a line it sorts the points if the first request is the leftmost one (by the argument of \cref{rem:line}), and keeping the points sorted in an array needs exponentially many cells in the worst case, as noted by Azar, Panigrahi, and Vardi~\cite{APV26sorting}: an adversary can request every new point between the previous one and one of its neighbors, on the side with fewer free cells, which halves the number of free cells available in every step. (If points could be moved later, then $n^{1+\Theta(1)}$ cells would suffice to keep them sorted with $O(\log n)$ moves per insertion on average~\cite{IKR81,Die82}, which is optimal for deterministic~\cite{DSZ04} and randomized~\cite{BKS13} algorithms; this is the online list labeling problem, see~\cite{BCFKKW22} for an overview. The array model allows no moves.) Instead, we run the algorithm of \cref{sec:algorithm} on the side, as a \emph{guide}, and follow its order only approximately. The guide plays three roles. Around every node, its order tells on which side the nearby points lie, and this determines where in the array a point would like to be. The length of its tour is within a constant factor of the optimum, and the algorithm uses it to decide when to start new batches of requests. Finally, the length of its own tour pays for the places where the array deviates from its order (\cref{lem:disorder}). Throughout, $\delta>0$ is fixed. For a list $P=(y_1,\dots,y_k)$ we write $\plen(P)=\sum_{i<k}d(y_i,y_{i+1})$ for the length of the path that visits its entries in order, with $\plen(P)=0$ if $k\le1$.

\paragraph{Outline.}
The algorithm places the requests in \emph{batches} of consecutive requests, each into a fresh interval of the array. During a batch, the length of the guide stays between $r_J$ and $r_{J+1}$ for a level $J$ of the batch. The interval of a batch is organized as a tree that follows the hierarchy of the guide, $g$ levels at a time: a node $p$ of the guide at the level $j$ of a layer owns intervals of the array, its \emph{copies}, and every copy is divided into slots, one for each position, relative to $p$, of a descendant of $p$ at level $j-g$, plus a few overflow slots. A request is written into the cell that is determined by the slots of its ancestors. \Cref{sec:array-groups} introduces the slots and bounds the cost of descendants that are out of order. \Cref{sec:array-batch} describes how one batch is placed, and \cref{sec:array-cost} bounds the length of the path that it produces. \Cref{sec:array-epochs} describes how batches are formed: in \emph{epochs}, during which the level $J$ stays the same, with batches whose capacities grow by the factor $\lceil n^{1/q}\rceil$, so that every epoch has at most $q$ batches. It then proves \cref{thm:array}.

\subsection{The guide, groups, and preferred slots}
\label{sec:array-groups}

\paragraph{Parameters.}
Let $q=\lceil3/\delta\rceil$, so that $3/q\le\delta$, and let $g=7q$ be the number of levels of the guide that one step of the array tree covers. Let
\[
  F=r_g,\qquad U=\lceil12F\rceil,\qquad Q=\lceil2F\rceil,\qquad S=U+Q.
\]
A step of the array tree reduces the scale by the factor $F$ and divides an interval of the array into $S$ equal \emph{slots}: $U$ \emph{preferred} slots and $Q$ \emph{overflow} slots. To see why we group $g$ levels into one step, suppose that the array tree has to distinguish scales over a factor $N$. Its depth is then about $\log_FN$, and it uses about $S^{\log_FN}=N^{\log_FS}$ cells. Since $(3/2)^7>16$, we have $F\ge16^q$, and therefore
\begin{equation}
\label{eq:branching}
  S\le 14F+2\le16F\le F^{1+1/q}.
\end{equation}

\paragraph{The guide.}
After every arrival, the guide is the tour of the algorithm of \cref{thm:main} on all requests received so far, with its tree, nets, and tour order $\prec$; we write $L_t$ for its length after $t$ arrivals. We use the facts of \cref{sec:algorithm}: the birth level, the parent, and the side of a node never change, and neither does the relative order of existing nodes (\cref{lem:legal,lem:invariants}). For a node $x$ present at level $i$ and a level $j\ge i$, the ancestor $\anc_j(x)$ is the first node on the path from $x$ to the root that is present at level $j$, and $d(x,\anc_j(x))\le3(r_j-r_i)$ (\cref{lem:ancestors}). Two nodes with different ancestors at level $j$ are ordered like their ancestors (\cref{lem:refinement}). A repeated request is represented by the node of its location.

\paragraph{Groups and preferred slots.}
For a node $p\in\Net_j$, its \emph{group} is the set
\[
  \mathcal B_j(p)=\{u\in\Net_{j-g}:\anc_j(u)=p\},
\]
which contains $p$ itself. The group will be placed into an interval of the array that is divided into $S$ slots, and the descendant $u$ \emph{prefers} the slot given by its signed distance to $p$:
\[
  s_p(u)=\begin{cases}-d(p,u)&\text{if }u\prec p,\\ d(p,u)&\text{otherwise},\end{cases}
  \qquad
  \nu_j(p,u)=\Bigl\lfloor\frac{s_p(u)+3r_j}{r_{j-g}/2}\Bigr\rfloor .
\]
Since $|s_p(u)|\le3r_j$ and $r_j=Fr_{j-g}$, we have $0\le\nu_j(p,u)<U$. Thus the preferred slots resolve signed distances in $[-3r_j,3r_j]$ at resolution $r_{j-g}/2$, half the separation of the nodes of $\Net_{j-g}$; this is why $U$, and hence $S$, is a constant multiple of $F$ rather than $F$ itself. The sign is taken from the guide, so only the distance is new information. In contrast to Hahlomaa's construction of an order from signed distances~\cite[Section~2]{Hah05}, here the guide already supplies the sign. Call the group $\mathcal B_j(p)$ \emph{ordered} if its preferred slots strictly increase in the order of the guide, and \emph{disordered} otherwise.

We charge all children of a disordered group. The next lemma bounds their total weight by the length of the guide: if two descendants in a group prefer slots in the wrong order, the path of the guide through the group makes a detour of about $r_{j-g}$, and these detours add up over the levels. Fix the guide at some time, let $L$ be its length, and for every level $i$ let $P_i$ be the length of the path that visits the nodes of $\Net_i$ in the order of the guide. Leaving out points does not lengthen a path, so $L\ge P_i\ge P_{i'}$ for $i\le i'$.

\begin{lemma}[Disordered groups]
\label{lem:disorder}
Let $I$ be a finite set of levels such that the intervals $(j-g,j]$, $j\in I$, are pairwise disjoint. For $j\in I$, let $T_j$ be the union of the disordered groups $\mathcal B_j(p)$, $p\in\Net_j$. Then
\[
  \sum_{j\in I}r_j|T_j|\le K_{\rm dis}\,L,\qquad K_{\rm dis}=15F^2.
\]
\end{lemma}

\begin{proof}
Fix $j\in I$, and write $R=r_j$ and $h=r_{j-g}=R/F$. By \cref{lem:refinement}, every group $\mathcal B=\mathcal B_j(p)$ is a contiguous stretch of $\Net_{j-g}$ in the order of the guide, and it contains $p$. Let $a$ and $b$ be its first and last nodes, and let
\[
  E_{\mathcal B}=\plen(\mathcal B)-d(a,p)-d(p,b),
\]
where $\plen(\mathcal B)$ is the length of the path through $\mathcal B$ in the order of the guide; $E_{\mathcal B}\ge0$ by the triangle inequality.

\emph{The detours of one level.} In the path through $\Net_{j-g}$, replace the stretch of every group $\mathcal B$ by the path $a,p,b$. This shortens the path by exactly $\sum_{\mathcal B}E_{\mathcal B}$, and the result still visits the nodes of $\Net_j$ in the order of the guide, so its length is at least $P_j$. Hence $\sum_{\mathcal B}E_{\mathcal B}\le P_{j-g}-P_j$, where the sum is over the groups at level $j$.

\emph{A disordered group makes a large detour.} Let $\mathcal B$ be disordered, so that there are $u\prec v$ in $\mathcal B$ with $\nu_j(p,u)\ge\nu_j(p,v)$. If $u\preceq p\preceq v$, then $s_p(u)\le0\le s_p(v)$, and since $u\ne v$, separation of $\Net_{j-g}$ gives $s_p(v)-s_p(u)>h$, so $\nu_j(p,u)<\nu_j(p,v)$ because the slots have width $h/2$. Hence $u$ and $v$ lie on the same side of $p$; we assume $p\prec u\prec v$, the other case being symmetric. Then $\nu_j(p,u)\ge\nu_j(p,v)$ gives $d(p,v)<d(p,u)+h/2$, and separation gives $d(u,v)>h$, so $\partial(p,u,v)>h/2$. The path through $\mathcal B$ visits $p$, $u$, $v$ in this order, so its part from $p$ to $b$ has length at least $d(p,u)+d(u,v)+d(v,b)\ge\partial(p,u,v)+d(p,b)$, and its part from $a$ to $p$ has length at least $d(a,p)$. Hence $E_{\mathcal B}>h/2$, that is, $R<2F\,E_{\mathcal B}$. Moreover, the path through $\mathcal B$ has $|\mathcal B|-1$ edges, each longer than $h$ by separation, and all nodes of $\mathcal B$ are within distance $3R$ of $p$ (\cref{lem:ancestors}), so $(|\mathcal B|-1)h\le\plen(\mathcal B)=E_{\mathcal B}+d(a,p)+d(p,b)\le E_{\mathcal B}+6R$. Together,
\[
  R\,|\mathcal B|\le R+F\,E_{\mathcal B}+6FR<(1+6F)\,2F\,E_{\mathcal B}+F\,E_{\mathcal B}\le15F^2E_{\mathcal B}.
\]

\emph{All levels.} Summing over the disordered groups at level $j$, and using $E_{\mathcal B}\ge0$ for the other groups, gives $r_j|T_j|\le15F^2(P_{j-g}-P_j)$. Since the intervals $(j-g,j]$, $j\in I$, are disjoint and $P$ is nonincreasing, the sum of $P_{j-g}-P_j$ over $j\in I$ is at most the total decrease of $P$, which is at most $L$.
\end{proof}

\subsection{Placing one batch}
\label{sec:array-batch}

The requests are placed in \emph{batches} of consecutive requests. A batch has a \emph{level} $J$ and a \emph{capacity} $N$, a positive integer that bounds the number of its requests; both are fixed when the batch starts. During the batch, the guide length stays in the band of $J$: $r_J\le L_t<r_{J+1}$ at every arrival $t$ of the batch, where the guide is updated before the new request is placed. How batches are formed is described in \cref{sec:array-epochs}. Here we describe how one batch is placed into an interval of the array that is reserved for it.

\paragraph{Layers.}
Let $h\ge1$ be the least integer with $N\le F^h$, and let $J_0=J-gh$. The array tree of the batch has the layers $i=0,1,\dots,h$, at the levels $J_i=J_0+gi$ of the guide, so that $J_h=J$. By the choice of $h$,
\begin{equation}
\label{eq:depth}
  F^{h-1}\le N\qquad\text{and}\qquad N\,r_{J_0}\le r_J.
\end{equation}
Only the root is present at level $J$: every non-root node $p$ satisfies $r_{b(p)}<d(p,\pi(p))\le L_t/2<r_J$, since any two sites are at distance at most $L_t/2$ along the tour of the guide, so $b(p)<J$.

\paragraph{Copies.}
The $k$-th request $x$ of the batch ($k=0,1,\dots$) is represented by the node $\anc_{J_0}(x)$, which is within distance $3r_{J_0}$ of $x$, and it gives the \emph{leaf copy} $(\anc_{J_0}(x),k)$ at layer $0$. Two requests at the same location give different leaf copies. A \emph{copy} of a node at layer $i$ will occupy an interval of $S^i$ cells of the array; in particular a leaf copy is a single cell. The parent of a node $u$ at layer $i<h$ is the node $\anc_{J_{i+1}}(u)$ at layer $i+1$, and the children of a node $p$ at layer $i+1$ are the nodes $u$ of the group $\mathcal B_{J_{i+1}}(p)$ that occur at layer $i$.

\paragraph{Slots.}
Every copy of a node $p$ at layer $i+1$ is divided from left to right into $S$ slots $0,\dots,S-1$, each of the size of a copy at layer $i$. Slots $0,\dots,U-1$ are the preferred slots, and slots $U,\dots,S-1$ are the overflow slots. The placement processes the requests of the batch in the order of their arrival. Processing a request creates its leaf copy and places it into a slot of a copy of its parent. If this slot lies in a copy of the parent that was not used before, this new copy is in turn placed into a slot of a copy of its own parent, and so on towards the root. Thus at every layer the copies are created in the order of the requests whose processing created them, and every copy is placed when it is created. A copy of a child $u$ of $p$ is placed as follows (\cref{fig:slots}).
\begin{itemize}
\item A copy of a child $u$ is placed into the preferred slot $\nu_{J_{i+1}}(p,u)$ of the first copy of $p$, unless an earlier copy that was placed in a copy of $p$ has the same preferred slot.
\item Otherwise it is placed into the next overflow slot: the $k$-th copy that is placed into an overflow slot of $p$ ($k=0,1,\dots$) gets slot $U+(k\bmod Q)$ of copy number $\lfloor k/Q\rfloor$ of $p$.
\end{itemize}
The copies of $p$ are numbered in the order in which they are first used. Thus the preferred slots are used only in the first copy of $p$, and only by the first copies of the children. A second copy of a child, or a copy whose preferred slot is taken, uses an overflow slot, and a new copy of $p$ is used only when the overflow slots of all existing copies are full. The copies at layer $i+1$ are exactly the copies used in this way, and at layer $h$ we obtain the copies of the root, numbered $0,1,2,\dots$.

\paragraph{Cells.}
Root copy number $c$ occupies the cells $cS^h,\dots,(c+1)S^h-1$, counted from the start of the interval of the batch. If a copy at layer $i+1$ occupies the cells $aS^{i+1},\dots,(a+1)S^{i+1}-1$, then its slot $\sigma$ occupies the cells $(aS+\sigma)S^i,\dots,(aS+\sigma+1)S^i-1$. So a leaf copy whose slots, from the root copy $c$ downwards, are $\sigma_{h-1},\dots,\sigma_0$ is the cell $cS^h+\sum_{m<h}\sigma_mS^m$, and the request of this leaf copy is written into this cell.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.51cm,y=0.8cm,font=\small]
  \node at (9,0.95) {preferred slots};
  \node at (19.5,0.95) {overflow};
  \node[anchor=east] at (-0.25,0) {first copy};
  \node[anchor=east] at (-0.25,-1.2) {second copy};
  \fill[black!8] (0,-1.60) rectangle (18,-0.80);
  \node[black!65] at (9,-1.2) {unused};
  \foreach \i/\name in {9/u_1,11/w_1}{
    \fill[blue!14] (\i,-0.4) rectangle (\i+1,0.4);
    \node at (\i+0.5,0) {$\name$};
  }
  \foreach \i/\y/\name in {18/0/u_2,19/0/u_3,20/0/u_4,18/-1.2/u_5}{
    \fill[orange!28] (\i,\y-0.4) rectangle (\i+1,\y+0.4);
    \node at (\i+0.5,\y) {$\name$};
  }
  \foreach \i in {1,...,17} \draw[black!40] (\i,-0.4) -- (\i,0.4);
  \foreach \y in {0,-1.2}{
    \draw (0,\y-0.4) rectangle (21,\y+0.4);
    \draw[thick] (18,\y-0.4) -- (18,\y+0.4);
    \foreach \i in {19,20} \draw[black!55] (\i,\y-0.4) -- (\i,\y+0.4);
  }
\end{tikzpicture}
\caption{Two copies of a node $p$, shown for $g=1$, so that $U=18$ and $Q=3$. Subscripts number the copies of each child of $p$. The first copy of $u$ takes its preferred slot, and its later copies take overflow slots; the fifth copy of $u$ starts the second copy of $p$. The first copy of $w$ takes its preferred slot even if it arrives after $u_5$. The two copies of $p$ need not be adjacent in the array.}
\label{fig:slots}
\end{figure}

This describes the placement as a function of the requests of the batch received so far and of the current guide. When a request arrives, the guide grows, and the placement is computed again. The next lemma shows that this is a legal online placement.

\begin{lemma}[The placement is online]
\label{lem:batch-online}
While the band of the guide stays at level $J$, a new request of the batch does not change the cells of the earlier requests of the batch, and it is written into a cell that was empty.
\end{lemma}

\begin{proof}
The birth levels, parents, and relative order of existing nodes of the guide never change (\cref{lem:legal,lem:invariants}), so neither do their ancestors and their preferred slots. The copies are placed in the order of their creation, and the slot of a copy depends only on the copies placed before it. The new request adds one leaf copy, which comes after all existing copies, and possibly new copies of nodes on the path from it to the root, which come after the existing copies of these nodes. So all existing copies keep their slots and cells. Different copies at the same layer get different pairs of a parent copy and a slot, so different leaf copies get different cells.
\end{proof}

\subsection{The cost of one batch}
\label{sec:array-cost}

We now analyze the placement of a batch at any moment during it. Let $L$ be the current length of the guide, so that $r_J\le L<\frac32r_J$. The nodes that occur at the layers of the batch so far are called \emph{active}; they form a tree with the root $(\rho,J)$ at layer $h$. For an active node $v$ at layer $i$ we write $r(v)=r_{J_i}$ and $f_v$ for its number of copies. For $i\ge1$, let $\mathcal C(v)$ be its set of active children, let $e_v$ be the number of overflow slots used in its copies, and let $a_v=|\mathcal C(v)|$ if the group of $v$ is disordered and $a_v=0$ otherwise. Let
\[
  W_{\rm dis}=\sum_v r(v)\,a_v\qquad\text{and}\qquad W_{\rm ovf}=\sum_v r(v)\,e_v,
\]
where $v$ ranges over the active nodes at the layers $1,\dots,h$. Active nodes at the same layer have disjoint groups, and the intervals $(J_i-g,J_i]$ are disjoint, so \cref{lem:disorder} with $I=\{J_1,\dots,J_h\}$ gives $W_{\rm dis}\le K_{\rm dis}L$.

\begin{lemma}[Overflow]
\label{lem:overflow}
$W_{\rm ovf}\le K_{\rm ovf}L$, and the root has $f_{(\rho,J)}\le K_{\rm root}$ copies, where
\[
  K_{\rm ovf}=2(K_{\rm dis}+F)\qquad\text{and}\qquad K_{\rm root}=\Bigl\lceil1+\frac{3K_{\rm ovf}}{2Q}\Bigr\rceil.
\]
\end{lemma}

\begin{proof}
For every active node $v$ at a layer $i\ge1$,
\begin{equation}
\label{eq:copies}
  Q(f_v-1)\le e_v\qquad\text{and}\qquad e_v\le a_v+\sum_{w\in\mathcal C(v)}(f_w-1).
\end{equation}
The first inequality holds because a new copy of $v$ is used only when all overflow slots of the earlier copies are full. For the second, consider the first copies of the children of $v$. If the group of $v$ is ordered, their preferred slots are distinct, so none of them uses an overflow slot. Otherwise at most $a_v=|\mathcal C(v)|$ of them do. All other copies of children are counted in the sum.

Multiply the second inequality by $r(v)$ and sum over $v$. Every active node $w$ other than the root has exactly one parent, whose radius is $F\,r(w)$. If $w$ is at a layer $i\ge1$, then $r(w)(f_w-1)\le r(w)e_w/Q$ by the first inequality. The leaves have radius $r_{J_0}$, and their copies are the leaf copies, at most one per request, so their number is at most $N$. Hence, using $Q\ge2F$ and~\eqref{eq:depth},
\[
  W_{\rm ovf}\le W_{\rm dis}+\frac FQW_{\rm ovf}+F\,N\,r_{J_0}\le K_{\rm dis}L+\frac12W_{\rm ovf}+FL,
\]
which gives the first claim. For the root $v_0=(\rho,J)$, the first inequality in~\eqref{eq:copies} gives $Qr_J(f_{v_0}-1)\le r_Je_{v_0}\le W_{\rm ovf}\le K_{\rm ovf}L<\frac32K_{\rm ovf}r_J$.
\end{proof}

To compare the order of the array with the order of the guide, we rearrange lists piece by piece. For nonempty lists $P,P'$, let $\mathrm{first}(P)$ and $\mathrm{last}(P)$ be the first and the last entry of $P$, and let
\[
  \Delta(P,P')=d(\mathrm{first}(P),\mathrm{first}(P'))+\plen(P')-\plen(P)+d(\mathrm{last}(P),\mathrm{last}(P')).
\]
This is an upper bound on the increase in length when a contiguous occurrence of $P$ in a path is replaced by $P'$, regardless of the neighboring entries.

\begin{lemma}[Rearranging pieces]
\label{lem:pieces}
For nonempty lists the following hold.
\begin{enumerate}[label=(\alph*)]
\item $\Delta(P,P'')\le\Delta(P,P')+\Delta(P',P'')$.
\item If $P_1\cdots P_k$ denotes the concatenation of lists, then $\Delta(P_1\cdots P_k,P'_1\cdots P'_k)\le\sum_{i=1}^k\Delta(P_i,P'_i)$.
\item If $P'$ is obtained from $P$ by permuting $k$ nonempty pieces of $P$, without changing the order inside each piece, and all entries of $P$ are within distance $d_0$ of each other, then $\Delta(P,P')\le(k+1)d_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), the lengths telescope and the endpoint distances satisfy the triangle inequality. For~(b), the increase at the join of the pieces $i$ and $i+1$ is at most $d(\mathrm{last}(P_i),\mathrm{last}(P'_i))+d(\mathrm{first}(P_{i+1}),\mathrm{first}(P'_{i+1}))$; sum over the joins and add the two outer endpoint distances. For~(c), the lengths inside the pieces cancel, and there are $k-1$ new joins and two endpoint distances, each at most $d_0$.
\end{proof}

\begin{proposition}[One batch]
\label{prop:batch}
At every moment during a batch, the following hold.
\begin{enumerate}[label=(\alph*)]
\item All cells of the batch lie among the first $K_{\rm root}S^h$ cells of its interval.
\item Let $P$ be the list of the requests of the batch in the order of their cells, and let $y$ be any request with a location of the guide. Then
\[
  d(y,\mathrm{first}(P))+\plen(P)\le K_{\rm batch}\,L,\qquad\text{where }K_{\rm batch}=8+6(U+2)(K_{\rm dis}+K_{\rm ovf}).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) follows from \cref{lem:overflow} and the description of the cells.

(b) First replace every request $x$ of the batch by its representative $\anc_{J_0}(x)$. To every active node $v$ we associate two lists of representatives. The list $P_v$ contains the representatives below $v$, with multiplicities, in the order of the guide; at a node above the leaves it is the concatenation of the lists $P_w$ of its active children $w$ in the order of the guide, by \cref{lem:refinement}. The list $P'_v$ is obtained by reading the copies of $v$ in the order of their numbers, and within each copy the occupied cells from left to right. Each copy of a child of $v$ contributes one nonempty contiguous piece to $P'_v$. At a leaf the two lists coincide. For $v$ above the leaves, let $P''_v$ be the concatenation of the lists $P'_w$ of its children $w$ in the order of the guide. By \cref{lem:pieces}(b),
\[
  \Delta(P_v,P''_v)\le\sum_{w\in\mathcal C(v)}\Delta(P_w,P'_w).
\]
Passing from $P''_v$ to $P'_v$ permutes the pieces of the individual copies of the children. If $a_v=e_v=0$, then the group of $v$ is ordered and every child has a single copy, in its preferred slot of the first copy of $v$, so no permutation is needed. Otherwise there are at most $U+e_v$ pieces, since only the first copy of $v$ has preferred slots, and $a_v+e_v\ge1$. The representatives below $v$ have the same ancestor at the level of $v$, so they are within distance $6r(v)$ of each other. By \cref{lem:pieces}(c), in both cases
\[
  \Delta(P''_v,P'_v)\le6r(v)(U+e_v+1)\le6(U+2)\,r(v)\,(a_v+e_v)\qquad\text{or}\qquad\Delta(P''_v,P'_v)=0.
\]
By \cref{lem:pieces}(a), $\Delta(P_v,P'_v)\le\sum_{w\in\mathcal C(v)}\Delta(P_w,P'_w)+6(U+2)\,r(v)(a_v+e_v)$. Summing over all active nodes above the leaves, every term $\Delta(P_w,P'_w)$ of a non-root node occurs once on each side, and the terms of the leaves vanish. For the root $v_0$ we obtain
\[
  \plen(P'_{v_0})-\plen(P_{v_0})\le\Delta(P_{v_0},P'_{v_0})\le 6(U+2)(W_{\rm dis}+W_{\rm ovf}).
\]
After contracting equal consecutive entries, $P_{v_0}$ visits sites of the guide in the order of the guide, so $\plen(P_{v_0})\le L$. The list $P'_{v_0}$ is the list of representatives in the order of their cells, since the root copies are read in the order of their numbers. Restoring the requests costs at most $6N r_{J_0}\le6L$, since every representative is within distance $3r_{J_0}$ of its request and has at most two neighbors in the list. Finally $d(y,\mathrm{first}(P))\le L/2$, since both are sites of the guide. With $W_{\rm dis}\le K_{\rm dis}L$ and \cref{lem:overflow}, we get $d(y,\mathrm{first}(P))+\plen(P)\le(\frac12+1+6+6(U+2)(K_{\rm dis}+K_{\rm ovf}))L\le K_{\rm batch}L$.
\end{proof}

\subsection{Epochs and batches}
\label{sec:array-epochs}

We now describe the complete algorithm and prove \cref{thm:array}. The number $n$ of requests is known in advance. Let
\[
  s=\lceil n^{1/q}\rceil,\qquad n_0=(1+8K_{\rm root}S)^q .
\]
If $n<n_0$, the algorithm writes the $t$-th request into cell $t-1$. Otherwise it proceeds as follows.

\begin{itemize}
\item As long as the guide has length $L_t=0$, that is, all requests so far are at the same location, the requests are written into the cells $0,1,2,\dots$. Since $L_t$ never decreases (an insertion cannot shorten a tour), this happens only at the beginning.
\item Once $L_t>0$, let $J_t$ be the level with $r_{J_t}\le L_t<r_{J_t+1}$. An \emph{epoch} is a maximal run of arrivals with the same level $J_t$. Since $L_t$ never decreases, the levels of the epochs increase.
\item Within an epoch, the requests are placed in batches of level $J_t$ with the capacities $s,s^2,\dots,s^q$: the first request of an epoch starts a batch of capacity $s$, and when a batch is full, the next request of the same epoch starts a batch with $s$ times its capacity. Since $s^q\ge n$, an epoch needs at most $q$ batches.
\item A batch of capacity $N$ reserves the next $K_{\rm root}S^{h}$ cells of the array, after all cells reserved so far, where $h$ is its depth, and it is placed into them as in \cref{sec:array-batch}.
\end{itemize}

This two-level scheme follows Azar, Panigrahi, and Vardi~\cite[Section~7]{APV26sorting} and~\cite[Appendix~A]{APV26tsp}, see also~\cite[Section~6.1]{AABKKT26}. There, an outer loop of epochs starts a new region of the array whenever an estimate of the optimum at least doubles, and an inner loop of phases doubles the number of points for which space is reserved. We use the length of the guide as the estimate of the optimum, and we let the capacities grow by the factor $s=\lceil n^{1/q}\rceil$ instead of $2$, so that only $q$ batches of an epoch have to be paid for.

\begin{lemma}[Reserved cells]
\label{lem:reserved}
If $n\ge n_0$, all reserved cells are among the first $\lfloor n^{1+\delta}\rfloor$ cells.
\end{lemma}

\begin{proof}
Consider a batch of capacity $N$ and depth $h$. By~\eqref{eq:branching} and~\eqref{eq:depth}, $S^h\le S(F^{h-1})^{1+1/q}\le SN^{1+1/q}\le s\,SN$, since $N\le s^q$. We claim that the capacities of all batches add up to at most $2sn$. The first batches of the epochs have capacity $s$ each, and every epoch contains a request, so they contribute at most $sn$. Every other batch has $s$ times the capacity of its predecessor in the same epoch, which is full and therefore contains as many requests as its capacity. Different batches have different predecessors, so these batches contribute at most $sn$ as well. Including at most $n$ cells at the beginning, at most
\[
  n+K_{\rm root}\,s\,S\cdot2sn\le n+8K_{\rm root}S\,n^{1+2/q}\le(1+8K_{\rm root}S)\,n^{1+2/q}\le n^{1+3/q}\le n^{1+\delta}
\]
cells are reserved, using $s\le2n^{1/q}$, $n\ge n_0$, and $3/q\le\delta$.
\end{proof}

\begin{proof}[Proof of \cref{thm:array}]
Let $t\le n$, and let $P$ be the list of the requests $x_1,\dots,x_t$ in the order of their cells.

\emph{Legal placement.} Every request is written into an empty cell when it arrives, and it never moves: each batch is placed into its own reserved interval, after all earlier cells, and within a batch this is \cref{lem:batch-online}.

\emph{Space.} If $n<n_0$, the first $n\le\lfloor n^{1+\delta}\rfloor$ cells suffice. Otherwise all cells are among the first $\lfloor n^{1+\delta}\rfloor$ cells by \cref{prop:batch}(a) and \cref{lem:reserved}.

\emph{Cost.} If $n<n_0$, then $P$ is the arrival order, and each of its fewer than $n$ edges is at most $\OPTp(x_1,\dots,x_t)$, so $\plen(P)\le n_0\,\OPTp(x_1,\dots,x_t)$. Otherwise, $P$ consists of the requests at the beginning, which have length $0$, followed by the batches in the order in which they were started. By \cref{prop:batch}(b), applied at the last arrival of each batch with $y$ the request in the cell before the batch, a batch of level $J$ adds at most $K_{\rm batch}L<\frac32K_{\rm batch}r_J$ to $\plen(P)$, including the edge that leads into it. All batches have levels at most $J_t$, and every level is used by at most $q$ batches. By \cref{lem:geometric}(b) and \cref{thm:main},
\begin{align*}
  \plen(P)&\le\tfrac32K_{\rm batch}\,q\sum_{J\le J_t}r_J\le\tfrac92\,q\,K_{\rm batch}\,L_t\\
  &\le\tfrac92\,q\,K_{\rm batch}\,C\cdot\OPT(x_1,\dots,x_t)\le 9\,q\,K_{\rm batch}\,C\cdot\OPTp(x_1,\dots,x_t).
\end{align*}
This proves the theorem with $C_\delta=\max\{n_0,\,9qK_{\rm batch}C\}$.

\emph{Running time.} The algorithm uses only the distances between the requests. It maintains the guide with the implementation of \cref{sec:implementation}, computes $J_t$ from the exact sum of the distances along the guide, and finds ancestors, preferred slots, and free slots by scanning the lists of nodes and copies; a preferred slot is the integer part of a fraction of rational numbers. The constants $U$, $Q$, and $K_{\rm root}$ are computed by integer divisions with rounding up. For fixed $\delta$ this takes a number of bit operations that is polynomial in $n$ and in the bit length of the distances (\cref{sec:lean}).
\end{proof}

The constant $C_\delta$ is enormous. For $q\ge4$, that is, for $\delta<1$ (up to boundary values), the cutoff $n_0$ dominates it. We have $e^{5.6q^2}\le n_0\le e^{15q^2}$ for all $q\ge1$, and $e^{50/\delta^2}\le C_\delta\le e^{144/\delta^2}$ for all $\delta\le1$, so $C_\delta=\exp(\Theta(1/\delta^2))$, whereas the lower bound of Azar, Panigrahi, and Vardi~\cite{APV26tsp} and \cref{thm:space-lower} are only of order $1/\delta$.

\section{The David--Schul estimate without doubling}
\label{sec:ds}

In this section we prove \cref{thm:ds} and two further consequences of our methods for flatness in metric spaces. No online algorithm is involved: we apply the estimates of \cref{sec:exceptional} to tours through finite samples of the space. \Cref{sec:precision} extends the estimate for exceptional sites to charts at every precision, \cref{sec:ds-proof} proves \cref{thm:ds}, and \cref{sec:ds-flatness} treats other notions of flatness.

\subsection{Chart failures at every precision}
\label{sec:precision}

The online algorithm uses charts only at the fixed precision $\eps$. For \cref{thm:ds} we need charts at all precisions at once. We now extend the estimate for exceptional sites of \cref{sec:exceptional} to every precision; only condition~\ref{R3} matters. We continue in the setting of \cref{sec:exceptional}. For an integer $m\ge0$ let
\[
  \eta_m=2^{-m}\eps,
\]
and say that a site $z$ is a \emph{chart failure at level $j$ and precision $m$} if its domain $\Dom_j(z)$ has no $\eta_m r_j$-chart. For $m=0$, this means that $z$ violates~\ref{R3} at level $j$. We keep the constant $\eps=10^{-8}$ of \cref{sec:analysis} only in order to reuse the estimates proved there; since the precisions $\eta_m$ run over all $2^{-m}\eps$, its value affects only the constants.

\begin{theorem}[Chart failures at every precision]
\label{thm:precision}
Let $m,a\ge0$ be integers and let $J$ be a finite set of levels. For every $j\in J$, let $T_j$ be a $\frac23r_{j-a}$-separated set of sites that are chart failures at level $j$ and precision $m$. Then
\[
  \sum_{j\in J}r_j\,|T_j|\le \Pi_a\,(m+1)\,2^m\,L,\qquad\text{where }\Pi_a=8\Bigl(r_a(30+a)+(8192\,r_a+1)\frac{18903}{\eps}\Bigr).
\]
\end{theorem}

Compared with \cref{thm:exceptional}, there is no upper bound on the levels, the separation of the sites is much weaker, and no condition other than~\ref{R3} is involved. The factor $2^m$ arises because at precision $\eta_m$ the curve only has to spend length of order $\eta_m r_j$ near a chart failure. The factor $m+1$ is the number of scales between the two resolutions at which we detect this length. The dependence on the separation is confined to $\Pi_a$. The proof does not use \cref{lem:tour-curve}(c), so the theorem holds for every closed curve $\gamma$ that is $1$-Lipschitz and passes through the sites. We first treat well-separated sets of chart failures.

\begin{lemma}[Sparse chart failures]
\label{lem:sparse-failures}
Let $m\ge0$ and let $J$ be a finite set of levels. For every $j\in J$, let $Z_j$ be a $4096r_j$-separated set of sites that are chart failures at level $j$ and precision $m$. Then
\[
  \sum_{j\in J}r_j\,|Z_j|\le\frac{18903}{\eps}\,(m+1)\,2^m\,L.
\]
\end{lemma}

\begin{proof}
Write $\eta=\eta_m$ and $k=90+2m$. Since $2^m\le(9/4)^m=r_{2m}$ and $4096\le(\eps/10^4)\,r_{90}$, we have $4096\le(\eta/10^4)\,r_k$. We split every $Z_j$ into three parts, as in the proof of \cref{thm:exceptional}: the sites $z$ with $d(z,o)\le1024r_j$; the remaining sites $z$ such that some arc whose image lies in $B(z,1024r_j)$ is not $(\eta r_j/100)$-straight; and all other sites.

\emph{Near the base point.} If $Z_j$ is nonempty, then $\eta r_j<L$. Otherwise every two points of $\Gamma$ are at distance at most $L/2\le\eta r_j$, since they split the closed curve into two arcs whose lengths add up to $L$, and the constant function $0$ would be an $\eta r_j$-chart of every domain. So \cref{lem:near-base} with $D=L/\eta$, applied to the levels at which the first part is nonempty, bounds the contribution of the first parts by $3L/\eta$.

\emph{Bends.} For every $j\in J$, \cref{lem:bends} with $R=r_j$ and $e=\eta r_j\le R$, applied to the second part of $Z_j$, gives $\frac{\eta r_j}{200}|\cdot|\le\Lc_{\eta r_j/10^4}-\Lc_{4096r_j}$. Summing over $j$ with \cref{lem:telescoping}, with $F(s)=\Lc_s$, $c=\eta/10^4$, $C=4096$, and $k=90+2m$, bounds the contribution of the second parts by $200kL/\eta$.

\emph{Strands.} The sites $z$ of the third part satisfy $d(z,o)>1024r_j$, every arc whose image lies in $B(z,1024r_j)$ is $(\eta r_j/100)$-straight, and $\Gamma\cap B(z,256r_j)=\Dom_j(z)$ has no $\eta r_j$-chart. So \cref{lem:strands} with $e=\eta r_j$ applies, and in the same way as for bends, now with $F(s)=\Hc_s(\Gamma)$, the contribution of the third parts is at most $10kL/\eta$.

Adding up, $\sum_jr_j|Z_j|\le(3+210k)L/\eta=(18903+420m)\,2^mL/\eps\le 18903\,(m+1)\,2^mL/\eps$.
\end{proof}

To pass from well-separated sets to $\frac23r_{j-a}$-separated sets, we use the packing lemma with a shift of $a$ levels.

\begin{lemma}[Shifted packing]
\label{lem:shifted-packing}
Let $a\ge0$ be an integer, let $K\ge1$, and let $k\ge0$ be an integer with $2K+1\le r_k/16$. Let $J$ be a finite set of levels. For every $j\in J$, let $T_j$ be a $\frac23r_{j-a}$-separated set of sites, and let $A_j$ be a finite set of points such that every point of $T_j$ is within distance $Kr_{j-a}$ of $A_j$. Then
\[
  \sum_{j\in J}r_j\,|T_j|\le 8\Bigl(r_a\,k\,L+(2K+1)\sum_{j\in J}r_j\,|A_j|\Bigr).
\]
\end{lemma}

\begin{proof}
Apply \cref{lem:enlargement} to the levels $i=j-a$, $j\in J$, with the sets $T_{i+a}$ and $A_{i+a}$, and multiply the result by $r_a$, using $r_ar_{j-a}=r_j$.
\end{proof}

\begin{proof}[Proof of \cref{thm:precision}]
For every $j\in J$, \cref{lem:maximal-net} gives a $4096r_j$-separated set $Z_j\subseteq T_j$ such that every point of $T_j$ is within distance $4096r_j$ of $Z_j$. Apply \cref{lem:shifted-packing} with $A_j=Z_j$, $K=4096\,r_a$, and $k=30+a$. The hypotheses hold because $4096r_j=Kr_{j-a}$, and because $2K+1\le 8193\,r_a\le r_{30}r_a/16=r_{30+a}/16$, as $r_{30}>191000$. We get
\[
  \sum_{j\in J}r_j|T_j|\le 8\Bigl(r_a(30+a)L+(8192\,r_a+1)\sum_{j\in J}r_j|Z_j|\Bigr).
\]
By \cref{lem:sparse-failures}, the last sum is at most $\frac{18903}{\eps}(m+1)2^mL$. Since $(m+1)2^m\ge1$, the theorem follows.
\end{proof}

\subsection{Proof of the estimate}
\label{sec:ds-proof}

We apply \cref{thm:precision} to tours through finite samples of the space. Let $(Y,d)$ be a metric space. In terms of the defect of \cref{def:defect}, the minimum defect of three points is
\[
  \partial_{\min}(x,y,w)=\min\{\partial(x,y,w),\,\partial(y,w,x),\,\partial(w,x,y)\}.
\]
Since $\partial(x,y,w)=\partial(w,y,x)$, this is the minimum of the defect over all orders of the three points, that is, the sum of the two shorter side lengths minus the longest one, as in \cref{sec:result}. Balls $B(z,s)=\{y\in Y:d(y,z)\le s\}$ are closed and come with a specified center and radius, and $\beta_\infty(B(z,s))^2=s^{-1}\sup\{\partial_{\min}(x,y,w):x,y,w\in B(z,s)\}$. For $A\ge1$ and $i\in\Z$ we write $s_i=A2^{-i}$ for the radius of the balls at scale $i$.

We need two simple facts about these numbers. First, $\partial(x,y,w)+\partial(w,x,y)=2d(x,y)$, so $\partial_{\min}(x,y,w)\le d(x,y)\le2s$ for points of $B(z,s)$, and hence $0\le\beta_\infty(B(z,s))^2\le 2$. Second, if $b<\beta_\infty(B(z,s))^2$, then by the definition of the supremum there are $x,y,w\in B(z,s)$ with $\partial_{\min}(x,y,w)>b\,s$. We use this strict inequality so that the supremum need not be attained. Moreover, charts make all minimum defects small.

\begin{lemma}[Charts and the minimum defect]
\label{lem:chart-mindefect}
If $f$ is an $e$-chart of a set that contains $x,y,w$, then $\partial_{\min}(x,y,w)\le3e$.
\end{lemma}

\begin{proof}
Since $\partial_{\min}$ does not depend on the order of its arguments, we may assume that $f(x)\le f(y)\le f(w)$. Then
\[
  \partial_{\min}(x,y,w)\le d(x,y)+d(y,w)-d(x,w)\le |f(x)-f(y)|+|f(y)-f(w)|-|f(x)-f(w)|+3e=3e.\qedhere
\]
\end{proof}

\paragraph{Tours through finite samples.}
For a compact connected space, a tour through any finite subset of length at most $2\Hc^1(Y)$ can be obtained from a closed curve through the whole space~\cite[Section~2.2]{DS21}. The following direct argument gives a weaker bound, but it needs neither compactness nor completeness.

\begin{lemma}[A tour through a finite sample]
\label{lem:sample-tour}
Let $Y$ be a connected metric space with $H=\Hc^1(Y)<\infty$. Then every finite set $S\subseteq Y$ has a tour of length at most $8H$.
\end{lemma}

\begin{proof}
We may assume that $S$ has at least two points. Choose $u>0$ such that $S$ is $u$-separated.

\emph{Balls are heavy.} Let $v,w\in Y$ and $r\le d(v,w)$. The function $d(\cdot,v)$ is continuous and takes the values $0$ and $d(w,v)\ge r$, so by connectedness it maps the ball $B(v,r)$ onto a set that contains $[0,r]$. It is $1$-Lipschitz, and a $1$-Lipschitz map does not increase $\Hc^1$. Hence $\Hc^1(B(v,r))\ge r$.

\emph{Separated sets are small.} Let $V$ be a finite $u$-separated set with at least two points. The balls $B(v,u/2)$, $v\in V$, are disjoint, and each has measure at least $u/2$, since some other point of $V$ is at distance more than $u$ from its center. Hence $|V|\cdot u/2\le H$.

\emph{A maximal extension.} By the previous paragraph, there is a $u$-separated finite set $V\supseteq S$ of maximum cardinality. By maximality, the balls $B(v,u)$, $v\in V$, cover $Y$. Let $V'$ be a nonempty proper subset of $V$. The unions of the balls $B(v,u)$ over $v\in V'$ and over $v\in V\setminus V'$ are closed, nonempty, and cover $Y$, so by connectedness they intersect. Hence some $v\in V'$ and $v'\in V\setminus V'$ satisfy $d(v,v')\le 2u$.

\emph{Building the tour.} Start with a single point of $V$. As long as some points of $V$ are not on the tour, apply the previous observation to the set $V'$ of points on the tour, and insert the resulting point $v'$ right after $v$. By \cref{lem:defect}\ref{it:defect-insert} and the triangle inequality, each insertion increases the length of the tour by at most $2d(v,v')\le4u$. The final tour of $V$ has length at most $4u(|V|-1)\le 8H$. Deleting the points of $V\setminus S$ does not increase the length, by the triangle inequality.
\end{proof}

\paragraph{Balls with large \texorpdfstring{$\beta$}{beta}-numbers.}
The next lemma is the heart of the proof. It bounds the total radius of the balls whose $\beta$-number exceeds a given threshold.

\begin{lemma}[Balls with large $\beta$-numbers]
\label{lem:beta-level}
Let $Y$ be a connected metric space with $H=\Hc^1(Y)<\infty$, let $A\ge1$, and for every $i\in\Z$ let $X_i\subseteq Y$ be a set of points with pairwise distances at least $2^{-i}$. Let $a,m\ge0$ be integers with $A\le r_a$. Let $E$ be a finite set of pairs $(i,z)$ with $z\in X_i$ and $\beta_\infty(B(z,s_i))^2>2^{-m}$. Then
\[
  \sum_{(i,z)\in E}s_i\le 8\,\Pi_a\,(m+1)\,2^m\,H.
\]
\end{lemma}

\begin{proof}
We may assume that $E$ is nonempty. For every $(i,z)\in E$, choose points $x,y,w\in B(z,s_i)$ with $\partial_{\min}(x,y,w)>2^{-m}s_i$. Let $S$ be the finite set of all centers $z$ and all chosen points. By \cref{lem:sample-tour}, $S$ has a tour of length $L\le 8H$, and $L>0$ since $S$ has at least two points. We use the tour curve of this tour, with the conventions of \cref{sec:curve}, and the domains $\Dom_j(z)$ of \cref{sec:exceptional}. Only the distances between the points of $S$ matter here; we do not need to embed $Y$ itself into the metric graph.

For every scale $i$, let $j(i)$ be the level with $r_{j(i)-1}<s_i\le r_{j(i)}$, so that $s_i\le r_{j(i)}<\frac32s_i$. Different scales give different levels: if $i<i'$, then $s_i\ge2s_{i'}$, whereas two radii in the same interval $(r_{j-1},r_j]$ differ by a factor less than $\frac32$. For a level $j$, let $T_j$ be the set of centers $z$ with $(i,z)\in E$ and $j(i)=j$; these pairs all have the same $i$.

\emph{Chart failures.} Let $(i,z)\in E$ and $j=j(i)$. The points $x,y,w$ chosen for $(i,z)$ are sites within distance $s_i\le r_j$ of $z$, so they lie in $\Dom_j(z)$. If $\Dom_j(z)$ had an $\eta_mr_j$-chart, then \cref{lem:chart-mindefect} would give $\partial_{\min}(x,y,w)\le3\eta_mr_j<\frac92\eps\,2^{-m}s_i<2^{-m}s_i$, a contradiction. So every point of $T_j$ is a chart failure at level $j$ and precision $m$.

\emph{Separation.} Distinct points of $T_j$ are centers at the same scale $i$, so their distance is at least $2^{-i}=s_i/A>\frac{2r_j}{3A}\ge\frac23\frac{r_j}{r_a}=\frac23r_{j-a}$.

\emph{Conclusion.} By \cref{thm:precision}, $\sum_jr_j|T_j|\le\Pi_a(m+1)2^mL\le 8\Pi_a(m+1)2^mH$. The map $(i,z)\mapsto(j(i),z)$ is injective on $E$, and $s_i\le r_{j(i)}$, so $\sum_{(i,z)\in E}s_i\le\sum_jr_j|T_j|$.
\end{proof}

\paragraph{Summing over all thresholds.}
\begin{proof}[Proof of \cref{thm:ds}]
Fix an integer $a\ge0$ with $r_a\ge A$. We may assume that $\Hc^1(Y)<\infty$. The sum in \cref{thm:ds} is the supremum of its finite subsums, so it suffices to bound a finite subsum. Fix a finite set of pairs $(i,z)$ with $z\in X_i$, and discard the pairs with $\beta_\infty(B(z,s_i))=0$, which contribute nothing. Since $\beta_\infty(B)^2\le2$, every remaining pair has an integer $m\ge0$ with $2^{-m}<\beta_\infty(B(z,s_i))^2\le2^{1-m}$; group the pairs by this $m$. For a pair in group $m$, $\beta_\infty(B(z,s_i))^p\le 2^{(1-m)p/2}$, and by \cref{lem:beta-level} the radii in group $m$ add up to at most $8\Pi_a(m+1)2^m\Hc^1(Y)$. Since $2^{(1-m)p/2}2^m=2^{p/2}(2^{1-p/2})^m$, and $q=2^{1-p/2}<1$ because $p>2$, the finite subsum is at most
\[
  8\cdot2^{p/2}\,\Pi_a\,\Hc^1(Y)\sum_{m\ge0}(m+1)q^m=\frac{8\cdot2^{p/2}\,\Pi_a}{(1-2^{1-p/2})^2}\,\Hc^1(Y).
\]
This proves \cref{thm:ds} with $C(A,p)=8\cdot2^{p/2}\,\Pi_a/(1-2^{1-p/2})^2$.
\end{proof}

The only place where connectedness is used is \cref{lem:sample-tour}. David and Schul also work along a curve: they parametrize the space by a closed curve~\cite[Section~2.2]{DS21}. They use the doubling property to split the balls of each scale into a bounded number of families of well-separated balls~\cite[Lemma~3.1]{DS21}, on which they build filtrations of arcs, and to count the balls at the largest scales~\cite[Lemma~3.4]{DS21}. We need neither. \Cref{thm:precision} is first proved for well-separated sites (\cref{lem:sparse-failures}). Its extension to merely separated sites (\cref{lem:shifted-packing}) uses the packing lemma (\cref{lem:enlargement}), in which a crowd of separated points near one place is paid for by a drop of the Hausdorff measure of the curve between two scales. The constant $C(A,p)$ grows like $(p-2)^{-2}$ as $p\to2$. The factor $(m+1)2^m$ in \cref{thm:precision} is why the argument needs $p>2$: for $p=2$, the bound for group $m$ would grow with $m$. This is consistent with the fact that the statement fails for $p=2$~\cite[Remark~1.4]{DS21}.

\subsection{Other notions of flatness}
\label{sec:ds-flatness}

David and Schul derive several corollaries from their Theorem~A for doubling spaces~\cite[Corollaries~B--D]{DS21}. Two of them extend to all connected spaces, and our proofs give them in stronger forms. Both proofs follow the proof of \cref{thm:ds}: if a flatness number of a ball is large, then the tour curve through a finite sample is not straight near the center of the ball, at a precision that depends on the flatness number, and such centers are counted with \cref{thm:precision}.

\paragraph{Bilateral flatness.}
For the open ball $B=B^\circ(z,s)=\{y\in Y:d(z,y)<s\}$ of a metric space $Y$, the following number measures its bilateral distance to an interval, that is, how close $B$ is to the interval $(-s,s)$ in the sense of Gromov and Hausdorff. It goes back to David and Toro~\cite{DT99}, and David and Schul call it a Gromov--Hausdorff $\beta$-number~\cite[Section~1.2.1]{DS21}:
\[
  \alpha(B)=\frac1s\inf_I\Bigl(\sup_{x,y\in B}\bigl||I(x)-I(y)|-d(x,y)\bigr|+\sup_{w\in(-s,s)}\operatorname{dist}\bigl(w,I(B)\bigr)\Bigr),
\]
where $I$ ranges over all maps $B\to(-s,s)$. The first term is the distortion of $I$, and the second measures how well $I(B)$ fills the interval $(-s,s)$. Taking $I=0$ shows that $\alpha(B)\le3$. Unlike $\beta_\infty$, this number is large near an endpoint of a segment. It is also large if all distances in $B$ are at most $s$, for example if $s\ge\diam(Y)$: then $\alpha(B)\ge\frac12$, since $I(B)$ has diameter at most $s$ plus the distortion of $I$, and it must come close to all of $(-s,s)$. A chart of a ball bounds $\alpha$ from above, provided that its values fill the interval.

\begin{lemma}[Charts bound $\alpha$]
\label{lem:alpha-chart}
Let $B=B^\circ(z,s)$, and let $g$ be an $E$-chart of $B$ with $g(z)=0$. Let $\mu,\kappa\ge0$, and suppose that every $w$ with $|w|\le s-\mu$ is within distance $\kappa$ of $g(B)$. Then $\alpha(B)\le(4E+\mu+\kappa)/s$.
\end{lemma}

\begin{proof}
Let $\lambda=s/(s+E)$ and $I=\lambda g$. For $y\in B$ we have $|g(y)|\le d(z,y)+E<s+E$, so $I$ maps $B$ into $(-s,s)$. For $x,y\in B$, we get $\bigl||I(x)-I(y)|-d(x,y)\bigr|\le(1-\lambda)|g(x)-g(y)|+E\le(1-\lambda)\,2(s+E)+E=3E$. If $|w|\le s-\mu$, then some $y\in B$ has $|g(y)-w|\le\kappa$, and $|I(y)-w|\le(1-\lambda)|g(y)|+\kappa\le E+\kappa$. If $\mu\le s$, every other $w\in(-s,s)$ is within $\mu$ of such a point; if $\mu>s$, every $w\in(-s,s)$ is within $\mu$ of $I(z)=0$. So $\alpha(B)\le(3E+\mu+E+\kappa)/s$.
\end{proof}

We need the estimate of \cref{sec:precision} for all three conditions \ref{R1}--\ref{R3} at a given precision. Let $\gamma$ be a closed $1$-Lipschitz curve of length $L$ with image $\Gamma$, use the notions of \cref{sec:exceptional} for it, and call every point of $\Gamma$ a site; this is allowed by the remark after \cref{thm:precision}. Say that a site $z$ is \emph{irregular at level $j$ and precision $m$} if it violates~\ref{R1} at level $j$, or some arc whose image lies in $B(z,1024r_j)$ is not $(\eta_mr_j/100)$-straight, or $z$ is a chart failure at level $j$ and precision $m$.

\begin{lemma}[Irregular sites at every precision]
\label{lem:irregular}
\Cref{thm:precision} holds, with the same constant, for sets $T_j$ of irregular sites at level $j$ and precision $m$, provided that $r_j\le L$ for all $j\in J$.
\end{lemma}

\begin{proof}
The proof of \cref{thm:precision} uses \cref{lem:sparse-failures} only for subsets of the sets $T_j$, and the proof of \cref{lem:sparse-failures} splits the sites into those that violate~\ref{R1}, the remaining ones that have an arc that is not straight, and the rest. For the first two parts it uses only these properties, except that it uses chart failures to show $\eta r_j<L$, which now holds by assumption. The third part consists of chart failures, as before.
\end{proof}

At a site that is not irregular, the curve passes straight through a ball around the site, and along this passage a chart takes values close to every point of an interval. The next lemma uses this for a space $Y$ that is approximated by $\Gamma$.

\begin{lemma}[Bilateral flatness at regular sites]
\label{lem:alpha}
Let $Y$ be a metric space, and let $\iota\colon Y\to\Gamma$ be a map with $|d(\iota(x),\iota(y))-d(x,y)|\le\xi$ for all $x,y\in Y$, such that every point of $\Gamma$ is within distance $\rho$ of $\iota(Y)$. Let $z\in Y$, $m\ge0$, and $s>0$, and let $j$ be a level with $s\le r_j\le\frac32s$ and $\xi,\rho\le r_j$. If $\iota(z)$ is not irregular at level $j$ and precision $m$, then $\alpha(B^\circ(z,s))\le(10e+5\xi+2\rho)/s$, where $e=\eta_mr_j$. In particular, if $\Gamma=Y$ and $\iota$ is the identity, then $\alpha(B^\circ(z,s))\le15\cdot2^{-m}\eps$.
\end{lemma}

\begin{proof}
Write $R=r_j$ and $p=\iota(z)$. By~\ref{R1}, $d(p,o)>8R$, so \cref{lem:passages}(a) gives a passage $\gamma|_{[a,b]}$ through $B(p,8R)$ that contains $p$. It is $(e/100)$-straight, and its image lies in $\Dom_j(p)$, which has an $e$-chart $f$. We may assume $f(p)=0$ and $f(\gamma_a)\le f(\gamma_b)$, so that $f(\gamma_a)\le-8R+e$ and $f(\gamma_b)\ge8R-e$ by \cref{lem:centered-passage}(a). As in the proof of \cref{lem:arc-in-chart}(b), every $c$ with $f(\gamma_a)+e/100+3e<c\le f(\gamma_a)+d(\gamma_a,\gamma_b)$ is within $e$ of some value $f(\gamma_t)$, $t\in[a,b]$. Since $f(\gamma_a)+e/100+3e<-R$ and $f(\gamma_a)+d(\gamma_a,\gamma_b)\ge f(\gamma_b)-e>R$, every point of $[-R,R]$ is within $e$ of a value of $f$ along the passage.

Let $B=B^\circ(z,s)$ and $g=f\circ\iota$ on $B$. Points of $\iota(B)$ are within $s+\xi\le256R$ of $p$, so $g$ is an $(e+\xi)$-chart of $B$ with $g(z)=0$. Let $\mu=4e+\rho+\xi$ and $|w|\le s-\mu$. Some point $\gamma_t$ of the passage has $|f(\gamma_t)-w|\le e$, and some $y\in Y$ has $d(\iota(y),\gamma_t)\le\rho$, so $|g(y)-w|\le2e+\rho$. Moreover, $d(z,y)\le d(p,\iota(y))+\xi\le|g(y)|+e+\xi\le s-\mu+3e+\rho+\xi<s$, so $y\in B$. \Cref{lem:alpha-chart} with $E=e+\xi$ and $\kappa=2e+\rho$ gives $\alpha(B)\le(10e+5\xi+2\rho)/s$. If $\iota$ is the identity, then $\xi=\rho=0$, and $10e/s\le15\eta_m$.
\end{proof}

To apply this lemma to a space that is not known to be the image of a curve, we approximate it by a walk through a finite sample.

\begin{lemma}[A walk through a finite sample]
\label{lem:sample-walk}
Let $Y$ be a connected metric space with $H=\Hc^1(Y)<\infty$, let $u>0$, and let $S\subseteq Y$ be a finite $u$-separated set. Then there are a finite set $V\supseteq S$ such that every point of $Y$ is within distance $u$ of $V$, and a closed walk that visits all points of $V$, possibly some of them several times, whose steps have length at most $2u$ and whose length is at most $8H$.
\end{lemma}

\begin{proof}
The proof of \cref{lem:sample-tour} gives a finite $u$-separated set $V\supseteq S$ with $|V|\,u/2\le H$ whose balls $B(v,u)$ cover $Y$. It adds the points of $V$ one at a time, each time a point $v'$ at distance at most $2u$ from a point $v$ that is already present. Instead of inserting $v'$ after $v$, we replace an occurrence of $v$ in the walk by $v,v',v$. This adds two steps of length at most $2u$ and increases the length by $2d(v,v')\le4u$. The final walk has length at most $4u(|V|-1)\le8H$.
\end{proof}

Every point of the tour curve of such a walk is within distance $u$ of $V$, since every step has length at most $2u$.

\begin{corollary}[Bilateral flatness without doubling]
\label{cor:alpha}
For all $A\ge1$ and $q>1$ there is a constant $C$ with the following property. Let $Y$ be a connected metric space, and for every $i\in\Z$ let $X_i\subseteq Y$ be a set of points with pairwise distances at least $2^{-i}$. Then the sum of $\alpha(B^\circ(z,A2^{-i}))^q\,A2^{-i}$ over all $i$ and all $z\in X_i$ such that $\diam B^\circ(z,A2^{-i})<\frac1{10}\diam(Y)$ is at most $C\,\Hc^1(Y)$.
\end{corollary}

David and Schul proved this for doubling curves, for $A\ge10$ and with exponents $q>2$~\cite[Corollary~B]{DS21}. Some restriction to small balls is necessary, since $\alpha(B^\circ(z,s))\ge\frac12$ whenever $s\ge\diam(Y)$. The proof below only uses that the balls are different from $Y$.

\begin{proof}
We may assume that $H=\Hc^1(Y)<\infty$. Fix an integer $a\ge0$ with $r_a\ge A$, write $s_i=A2^{-i}$, and let $j(i)$ be the level with $s_i\le r_{j(i)}<\frac32s_i$. The balls in the corollary are different from $Y$. We first show that for every $m\ge0$ and every finite set $E$ of pairs $(i,z)$ with $z\in X_i$, $B^\circ(z,s_i)\ne Y$, and $\alpha(B^\circ(z,s_i))>30\cdot2^{-m}\eps$,
\begin{equation}\label{eq:alpha-level}
  \sum_{(i,z)\in E}s_i\le8\,\Pi_a\,(m+1)\,2^m\,H.
\end{equation}
For every $(i,z)\in E$, choose a point $w\in Y$ with $d(z,w)\ge s_i$, and let $S$ be the set of all these centers $z$ and points $w$. Choose $u>0$ such that $S$ is $u$-separated and $u\le2^{-m}\eps\,s_i$ for all $(i,z)\in E$, and apply \cref{lem:sample-walk}. Let $\gamma$ be the tour curve of the walk, and $L\le8H$ its length. Map every point of $V$ to itself and every other point of $Y$ to a point of $V$ within distance $u$. This map $\iota$ satisfies the assumptions of \cref{lem:alpha} with $\xi=\rho=2u\le r_{j(i)}$. Since $\alpha(B^\circ(z,s_i))>30\cdot2^{-m}\eps\ge15\cdot2^{-m}\eps+14u/s_i$, the center $z=\iota(z)$ is irregular at level $j(i)$ and precision $m$. The walk passes through $z$ and $w$, so $L\ge2d(z,w)\ge2s_i>r_{j(i)}$. As in the proof of \cref{lem:beta-level}, the sets $T_j=\{z:(i,z)\in E,\ j(i)=j\}$ are $\frac23r_{j-a}$-separated, and $(i,z)\mapsto(j(i),z)$ is injective. So \cref{lem:irregular} gives $\sum_{(i,z)\in E}s_i\le\sum_jr_j|T_j|\le\Pi_a(m+1)2^mL$, which proves~\eqref{eq:alpha-level}.

Now fix a finite set of pairs as in the corollary, and discard the pairs with $\alpha=0$. Group the remaining pairs by the smallest $m\ge0$ with $\alpha(B^\circ(z,s_i))>30\cdot2^{-m}\eps$. In group $m$ we have $\alpha\le3\cdot2^{-m}$: for $m=0$ since $\alpha\le3$, and for $m\ge1$ since $\alpha\le60\cdot2^{-m}\eps$. By~\eqref{eq:alpha-level}, the finite sum is at most
\[
  \sum_{m\ge0}\bigl(3\cdot2^{-m}\bigr)^q\cdot8\,\Pi_a(m+1)2^mH=\frac{8\cdot3^q\,\Pi_a}{(1-2^{1-q})^2}\,H,
\]
since $q>1$. The constant grows like $(q-1)^{-2}$ as $q\to1$.
\end{proof}

Why do we obtain every exponent $q>1$, while David and Schul obtain $q>2$? They derive their corollary from their Theorem~A, through a bound of the form $\alpha(B)\lesssim\beta_\infty(B)+\tilde\beta_\infty(\tau)^2$, where $\tilde\beta_\infty$ is a variant of $\beta_\infty$ and $\tau$ is a suitable smaller ball~\cite[Lemmas~6.4 and~6.5]{DS21}. The term $\beta_\infty(B)$ is linear because their map $I$ comes from an order of a net of $B$ whose spacing is proportional to $\beta_\infty(B)\diam(B)$, obtained with an ordering lemma of Hahlomaa~\cite[Lemma~2.3]{Hah05}. With the exponents $p>2$ of Theorem~A, this gives $q>2$. We instead bound $\alpha(B)$ directly by the precision at which the curve is straight near the center (\cref{lem:alpha}), and \cref{thm:precision} counts the centers at which this precision is about $2^{-m}$ with the weight $(m+1)2^m$, which is summable against $(2^{-m})^q$ for every $q>1$. For a single ball, the quadratic relation between triangle defects and charts is not new: Fässler and Violo~\cite[Theorem~4.27]{FV25} showed that a metric space in which $\partial_{\min}(x,y,w)\le D$ for all points $x,y,w$, and which contains five points that are more than $30D$ apart from each other, has a map to $\R$ with additive distortion at most $40D$. What is new is the summation over all balls without doubling.

\paragraph{Nets in $\ell_\infty$.}
The second corollary concerns the Banach space $\ell_\infty$ of bounded sequences of real numbers with the supremum norm, into which every separable metric space embeds isometrically. A \emph{geodesic} in $\ell_\infty$ is the image of an isometric map from a compact interval into $\ell_\infty$. For a set $\Gamma\subseteq\ell_\infty$, sets $X_n\subseteq\Gamma$ for $n\in\Z$, and $A\ge1$, David and Schul measure how close the points of $X_{n+1}$ in a ball $B=B(x,A2^{-n})$ with $x\in X_n$ are to a geodesic~\cite[Section~1.2.2]{DS21}:
\[
  \beta^{\mathrm{net}}(B)=\frac1{A2^{-n}}\inf_G\sup_{y\in X_{n+1}\cap B}\operatorname{dist}(y,G),
\]
where $G$ ranges over all geodesics and the supremum over the empty set is $0$. Taking for $G$ the single point $x$ shows that $\beta^{\mathrm{net}}(B)\le1$. In $\ell_\infty$, a chart of finitely many points gives a geodesic near them. The construction is that of David and Schul~\cite[proof of Lemma~7.1, and Lemmas~7.3--7.5]{DS21}: one coordinate that nearly realizes the distance between two extreme points follows the chart, and the other coordinates are replaced by $1$-Lipschitz envelopes. David and Schul start from an ordered separated tuple of points; we start from a chart.

\begin{lemma}[Charts give geodesics]
\label{lem:chart-geodesic}
Let $N\subseteq\ell_\infty$ be finite and nonempty, and let $f$ be an $e$-chart of $N$. Then for every $\theta>0$ there is a geodesic $G$ with $\operatorname{dist}(x,G)\le2e+\theta$ for all $x\in N$.
\end{lemma}

\begin{proof}
Write $x(k)$ for the coordinates of $x\in\ell_\infty$. Let $a,b\in N$ be points at which $f$ is smallest and largest. Since the norm is a supremum, there are a coordinate $k_0$ and a sign $\sigma\in\{1,-1\}$ with $\sigma\bigl(b(k_0)-a(k_0)\bigr)>\|a-b\|-\theta$. For $x\in N$, the inequalities $|x(k_0)-a(k_0)|\le\|x-a\|\le f(x)-f(a)+e$, $|b(k_0)-x(k_0)|\le f(b)-f(x)+e$, and $\|a-b\|\ge f(b)-f(a)-e$ give
\[
  \bigl|x(k_0)-a(k_0)-\sigma\bigl(f(x)-f(a)\bigr)\bigr|\le2e+\theta.
\]
For every other coordinate $k$, the function $h_k(t)=\min_{y\in N}\bigl(y(k)+|t-f(y)|\bigr)$ is $1$-Lipschitz, and $x(k)-e\le h_k(f(x))\le x(k)$ for $x\in N$, since $|x(k)-y(k)|\le\|x-y\|\le|f(x)-f(y)|+e$. Let $\Phi(t)$ be the sequence whose coordinate $k_0$ is $a(k_0)+\sigma(t-f(a))$ and whose other coordinates are $h_k(t)+e/2$. Then $\|\Phi(t)-\Phi(t')\|=|t-t'|$, because the coordinate $k_0$ changes by exactly $|t-t'|$ and the others by at most this much. So the image $G$ of $[f(a),f(b)]$ under $\Phi$ is a geodesic, and $\|x-\Phi(f(x))\|\le2e+\theta$ for every $x\in N$.
\end{proof}

\begin{corollary}[Nets in $\ell_\infty$ without doubling]
\label{cor:ellinfty}
For all $A\ge1$ and $p>1$ there is a constant $C$ with the following property. Let $\Gamma\subseteq\ell_\infty$ be connected, and for every $n\in\Z$ let $X_n\subseteq\Gamma$ be a set of points with pairwise distances at least $2^{-n}$. Then
\[
  \sum_{n\in\Z}\ \sum_{x\in X_n}\beta^{\mathrm{net}}\bigl(B(x,A2^{-n})\bigr)^p\,\diam\bigl(\Gamma\cap B(x,A2^{-n})\bigr)\le C\,\Hc^1(\Gamma).
\]
\end{corollary}

David and Schul proved this for doubling curves and nested nets $X_n$~\cite[Corollary~C]{DS21}, by bounding $\beta^{\mathrm{net}}(B)$ by a multiple of $\beta_\infty(B)^2$ for balls that are not too large. Their bound orders the net points in a ball by an ordering lemma of Hahlomaa~\cite[Lemma~2.3]{Hah05}. With \cref{lem:chart-geodesic} we need neither the ordering lemma nor \cref{thm:ds}.

\begin{proof}
We may assume that $H=\Hc^1(\Gamma)<\infty$. Then every set of points of $\Gamma$ with pairwise distances at least $u>0$ is finite; by the argument of \cref{lem:sample-tour}, it has at most $4H/u+1$ points. Fix an integer $a\ge0$ with $r_a\ge A$, write $s_n=A2^{-n}$ and $B_{n,x}=B(x,s_n)$, and let $j(n)$ be the level with $s_n\le r_{j(n)}<\frac32s_n$. Let $E$ be a finite set of pairs $(n,x)$ with $x\in X_n$, and let $m\ge0$ be such that $\beta^{\mathrm{net}}(B_{n,x})>3\eta_m$ for all $(n,x)\in E$. Let $S$ be the finite set of all centers $x$ and all points of $X_{n+1}\cap B_{n,x}$, for $(n,x)\in E$, and let $\gamma$ be the tour curve of a tour of $S$ of length $L\le8H$ (\cref{lem:sample-tour}). Every center $x$ is a chart failure at level $j(n)$ and precision $m$. Otherwise its domain, which contains $X_{n+1}\cap B_{n,x}$ since $s_n\le256r_{j(n)}$, has an $\eta_mr_{j(n)}$-chart, and \cref{lem:chart-geodesic} gives $\beta^{\mathrm{net}}(B_{n,x})\,s_n\le2\eta_mr_{j(n)}<3\eta_ms_n$. As in the proof of \cref{lem:beta-level}, \cref{thm:precision} gives
\[
  \sum_{(n,x)\in E}s_n\le8\,\Pi_a\,(m+1)\,2^m\,H.
\]
Now consider a finite set of pairs with $\beta^{\mathrm{net}}>0$, and put each pair into the group of the integer $m\ge0$ with $2^{-m-1}<\beta^{\mathrm{net}}(B_{n,x})\le2^{-m}$. Since $3\eta_m\le2^{-m-1}$, the bound applies to each group. With $\diam(\Gamma\cap B_{n,x})\le2s_n$, the finite sum is at most
\[
  \sum_{m\ge0}2^{-mp}\cdot2\cdot8\,\Pi_a(m+1)2^mH=\frac{16\,\Pi_a}{(1-2^{1-p})^2}\,H.\qedhere
\]
\end{proof}

The third corollary of David and Schul concerns uniformly convex Banach spaces~\cite[Corollary~D]{DS21}. There, Badger and McCurdy proved sharp estimates without a doubling assumption~\cite{BM23a,BM23}.

\section{Lower bounds}
\label{sec:lower}

We now show that no online algorithm for online metric TSP with arbitrary insertions, even a randomized one, is better than $2$-competitive (\cref{sec:lower-ratio}), and that in the array model, even randomized algorithms need $n^{1+\Omega(1/c)}$ cells to be $c$-competitive (\cref{sec:lower-space}).

\subsection{The competitive ratio}
\label{sec:lower-ratio}

We begin with a deterministic warm-up that contains the main idea: a new point that is the midpoint of two points that the algorithm did not place next to each other is expensive to insert.

\begin{proposition}[A deterministic warm-up]
\label{prop:lower-det}
No deterministic online algorithm is better than $5/4$-competitive.
\end{proposition}

\begin{proof}
Present four points at pairwise distance $1$. After the fourth arrival, the tour of the algorithm is a $4$-cycle; let $u,v$ be two points that are not adjacent in it, and let $w,z$ be the other two. The fifth point $x$ has distance $\frac12$ to $u$ and $v$ and distance $\frac32$ to $w$ and $z$. This is a metric: any two distances from $x$ differ by at most $1$ and add up to at least $1$. Since the algorithm uses only the distances between the requests, its tour of the first four requests is the same in this space. Every gap of this tour lies between a point of $\{u,v\}$ and a point of $\{w,z\}$, so every insertion of $x$ increases the length by $\frac12+\frac32-1=1$, from $4$ to $5$. The tour $(u,x,v,w,z)$ has length $4$, and no tour is shorter, since the two edges at $x$ have length at least $\frac12$ and the other three edges have length $1$.
\end{proof}

The adversary in this proof needs to see the tour of the algorithm, in order to put the new point between two points that are not adjacent. A randomized algorithm can hide its tour from the adversary. Formally, a \emph{randomized online algorithm} is a probability distribution over deterministic online algorithms~\cite{BE98}: it is given by a probability space $(\Omega,\mu)$ and, for every outcome $\omega\in\Omega$, a deterministic online algorithm $A_\omega$, such that for every input the length of the tour of $A_\omega$ is a measurable function of $\omega$. The input is fixed in advance, without knowledge of $\omega$, and the cost of the algorithm on an input is the expected length of its tour. A deterministic algorithm is the special case of a probability space with a single point.

For online minimum spanning trees, Megow, Skutella, Verschae, and Wiese showed that no algorithm that changes a constant number of edges per arrival is better than $2$-competitive~\cite[Proposition~4.1]{MSVW16}. Their instance consists of points at pairwise distance $2$, followed by a point at distance $1$ from all of them. It is fixed in advance, and their bound holds for every sequence of trees, so it also holds for randomized algorithms. For tours, such a central point costs nothing to insert, since it lies on a shortest path between any two of the other points. Against a randomized algorithm we therefore present the midpoints of \emph{all} edges of a random cycle. The order of the first points has to be chosen before the cycle is revealed, and most edges of the random cycle connect points that the algorithm did not put next to each other.

\begin{theorem}[A lower bound for randomized algorithms]
\label{thm:lower}
Let $m\ge4$, and let $A$ be a randomized online algorithm. There is an input of $2m$ requests, with all distances between distinct requests in $\{\frac12,1,\frac32,2\}$, on which the expected length of the final tour of $A$ is at least $2-3/\sqrt m-4/m$ times the length of a shortest tour. In particular, for every $c<2$, no randomized online algorithm is $c$-competitive.
\end{theorem}

\begin{proof}
\emph{The metric spaces.} Let $V$ be a set of $m$ points, and let $\Z_m$ be the set of residues modulo $m$. For every bijection $\rho\colon V\to\Z_m$, let $H_\rho$ be the Hamiltonian cycle on $V$ that visits the points of $V$ in the order of their \emph{positions} $\rho(v)=0,1,\dots,m-1$ and then returns to the start. A uniformly random bijection $\rho$ gives a uniformly random Hamiltonian cycle. Let $M_\rho$ consist of the points of $V$ together with $m$ new points $w_0,\dots,w_{m-1}$, where $w_i$ is the midpoint of the edge of $H_\rho$ between the positions $i$ and $i+1$. The metric of $M_\rho$ is the shortest-path metric of the graph in which every two points of $V$ are joined by an edge of length $1$, and every $w_i$ is joined to the two endpoints of its edge by edges of length $\frac12$. Thus two points of $V$ are at distance $1$, the point $w_i$ is at distance $\frac12$ from the endpoints of its edge and at distance $\frac32$ from the other points of $V$, and two points $w_i,w_j$ are at distance $1$ if their edges share an endpoint and at distance $2$ otherwise.

The following description of this metric will be convenient. Replacing the edges between points of $V$ by a new central point, joined to every point of $V$ by an edge of length $\frac12$, does not change the distances in $M_\rho$. The remaining edges form a cycle $C_\rho$ of length $m$ that passes alternately through points of $V$ and midpoints, in the order of $H_\rho$. A shortest path between two points either stays on $C_\rho$ or passes through the central point, so
\begin{equation}\label{eq:lower-metric}
  d(x,y)=\min\{d_C(x,y),\,\zeta(x)+\zeta(y)\},
\end{equation}
where $d_C$ is the distance along $C_\rho$, and $\zeta(x)$, the distance from $x$ to the central point, is $\frac12$ for $x\in V$ and $1$ for the midpoints. In particular, if $d(x,y)<\zeta(x)+\zeta(y)$, then $d(x,y)=d_C(x,y)$. For two points $u,u'\in V$, the distance $d_C(u,u')$ is the number of edges of $H_\rho$ on a shortest path from $u$ to $u'$ along $H_\rho$, that is, the cyclic distance between the positions $\rho(u)$ and $\rho(u')$ in $\Z_m$.

\emph{The input and the optimum.} The input presents the points of $V$ in a fixed order, followed by $w_0,\dots,w_{m-1}$. The tour that follows $C_\rho$ has length $m$. Since all $2m$ points are pairwise at distance at least $\frac12$, no tour is shorter. So the optimum is $m$, for every $\rho$.

\emph{The tour of a deterministic algorithm.} Let $A$ be a deterministic online algorithm. The distances between the points of $V$ do not depend on $\rho$. Therefore the tour of $A$ after the first $m$ arrivals, a cyclic order $\pi$ of $V$, is the same for every $\rho$, and since later insertions do not change the relative order of earlier points, the final tour of $A$ visits $V$ in the cyclic order $\pi$. The points of $V$ split the final tour into $m$ arcs, each leading from a point $u\in V$ to its successor $u'$ in $\pi$. Consider an arc that contains $k\ge0$ of the new points. Its length is the sum of $d(x,y)$ over its $k+1$ steps $(x,y)$. By the list of distances above, $d(x,y)\ge\zeta(x)+\zeta(y)-1$ for any two distinct points $x,y$. The values $\zeta(x)+\zeta(y)$ of the steps of the arc add up to $2k+1$, since every new point of the arc belongs to two steps and $u,u'$ belong to one step each. So the length of the arc is at least $(2k+1)-(k+1)=k$, and it is at least $k+1$ if some step has $d(x,y)=\zeta(x)+\zeta(y)$, which is always the case if $k=0$. Call the arc \emph{exceptional} if its length is less than $k+1$. Then $d(x,y)<\zeta(x)+\zeta(y)$ for every step, so every step follows $C_\rho$ by~\eqref{eq:lower-metric}, and the triangle inequality for $d_C$ shows that $d_C(u,u')$ is at most the length of the arc. Since $d_C(u,u')$ is an integer, $d_C(u,u')\le k$: the endpoints of an exceptional arc are joined by at most $k$ edges of $H_\rho$. Since the arcs contain $m$ new points in total, the final tour has length at least
\[
  \sum_{\text{arcs}}(k+1)-X=2m-X,
\]
where $X$ is the number of exceptional arcs.

\emph{Exceptional arcs are few.} Fix an integer $s\ge1$. An exceptional arc either contains more than $s$ new points, or its endpoints $u,u'$ satisfy $d_C(u,u')\le s$. At most $m/s$ arcs are of the first kind. Hence the final tour of $A$ on the input in $M_\rho$ has length at least $2m-m/s-Y_\rho$, where $Y_\rho$ is the number of points $u\in V$ such that $u$ and its successor $u'$ in $\pi$ satisfy $d_C(u,u')\le s$. We now average over all $m!$ bijections $\rho$. Fix a point $u\in V$. For two points $u',u''\in V$ other than $u$, composing $\rho$ with the transposition of $u'$ and $u''$ is a one-to-one correspondence between the bijections $\rho$ with $d_C(u,u')\le s$ and those with $d_C(u,u'')\le s$. So the number $N$ of bijections $\rho$ with $d_C(u,u')\le s$ is the same for all $m-1$ points $u'\ne u$, and $(m-1)N$ is the number of pairs $(\rho,u')$ with $u'\ne u$ and $d_C(u,u')\le s$. For every $\rho$, at most $2s$ points $u'\ne u$ satisfy $d_C(u,u')\le s$, since at most $2s$ positions $q\ne p$ are at cyclic distance at most $s$ from a position $p$. Hence $(m-1)N\le 2s\cdot m!$. Since $\pi$ does not depend on $\rho$, summing over the $m$ points $u$ shows that the average of $Y_\rho$ over all $\rho$ is at most $2sm/(m-1)$. With $s=\lceil\sqrt m\,\rceil$ and $m\ge4$ we get
\[
  \frac ms+\frac{2sm}{m-1}\le\sqrt m+\bigl(2\sqrt m+4\bigr)=3\sqrt m+4.
\]
So the average over $\rho$ of the length of the final tour of $A$ is at least $2m-3\sqrt m-4$.

\emph{Randomized algorithms.} Now let $A$ be randomized, given by $(\Omega,\mu)$ and the deterministic algorithms $A_\omega$. For every $\omega$, the average over $\rho$ of the length of the final tour of $A_\omega$ is at least $2m-3\sqrt m-4$. These lengths are measurable functions of $\omega$ with values between $0$ and $4m$. Taking the expectation over $\omega$ and exchanging it with the finite average over $\rho$ shows that the average over $\rho$ of the expected length of the final tour of $A$ is at least $2m-3\sqrt m-4$. So for some $\rho$, on the input in $M_\rho$, the expected length of the final tour of $A$ is at least $2m-3\sqrt m-4=(2-3/\sqrt m-4/m)\,m$, while the optimum is $m$. For every $c<2$, the factor $2-3/\sqrt m-4/m$ exceeds $c$ for large $m$.
\end{proof}

For deterministic algorithms, \cref{thm:lower} implies \cref{prop:lower-det}: for $m=36$ the factor is $2-\frac12-\frac19>\frac54$. Algorithms in the array model are insertion algorithms during the first $n$ arrivals: writing a request into an empty cell inserts it, in the order of the cells, between the requests in the nearest occupied cells on its left and on its right. So \cref{thm:lower} also holds for randomized algorithms in the array model, for any number of cells and with $n=2m$, if the cost is the length of the tour that returns from the last occupied cell to the first. If the cost is the length of the path through the occupied cells, then for every outcome this path is shorter than the tour by at most $2$, the length of the returning step, while a shortest path through the input has length $m-\frac12$. So the expected cost is at least $2-3/\sqrt m-6/m$ times the optimum, and the ratio still tends to $2$. Together with \cref{thm:main}, the optimal competitive ratio of online metric TSP with arbitrary insertions, for deterministic and for randomized algorithms, is a constant between $2$ and $C$.

\subsection{Space in the array model}
\label{sec:lower-space}

Azar, Panigrahi, and Vardi~\cite[Section~3]{APV26tsp} showed that a deterministic algorithm in the array model with $n^{1+\delta}$ cells is not better than $\Omega(1/\delta)$-competitive, already for points on a line. Their adversary works in \emph{epochs} at growing scales. Within an epoch it refines a grid of points in stages and watches the algorithm: either the algorithm leaves many long runs of empty cells between the points of the current epoch, or it places these points far from their sorted order, which is expensive. Long runs of empty cells survive into later epochs, and an array with few cells has room for only few of them. The adversary decides when to end an epoch by looking at the array. We show that the same bound holds for randomized algorithms, as Azar, Panigrahi, and Vardi believed~\cite[Section~4]{APV26tsp}. The input is their construction, with their grids and their accounting of empty cells, and with one change: the adversary decides when to end an epoch by the \emph{expected} number of long runs of empty cells. It can compute this expectation in advance, since it knows the probability distribution of the algorithm, although not its random choices. So the input is fixed in advance. Their analysis does not carry over verbatim, since their stopping rule and their counting arguments refer to the actual layout, and a bound on an expectation says nothing about individual outcomes. We therefore prove the two key inequalities (Steps~3 and~4 below) for every outcome of the random choices, and only then take expectations; the stopping stage depends only on the distribution of the algorithm.

A \emph{randomized online algorithm in the array model} for $n$ requests is given, as in \cref{sec:lower-ratio}, by a probability space $(\Omega,\mu)$ and a deterministic algorithm $A_\omega$ in the array model for every $\omega\in\Omega$, such that for every input the contents of the array are a measurable function of $\omega$. The cost on an input is the expected length of the path through the occupied cells.

\begin{theorem}[Space for randomized algorithms]
\label{thm:space-lower}
For every $c\ge1$ there is an $n_0$ such that for every $n\ge n_0$ the following holds. Let $A$ be a randomized online algorithm in the array model for $n$ requests on the real line, with at most $\lceil n^{1+1/(32c+3)}\rceil$ cells. Then there is an input of $n$ distinct requests in the interval $[0,1]$ on which the expected length of the path through the occupied cells of the final array is more than $c$ times the length of a shortest path through the requests.
\end{theorem}

In other words, for large $n$, a $c$-competitive randomized algorithm needs more than $n^{1+1/(32c+3)}$ cells, even if only the final array is scored. So for every fixed $\delta>0$ and large $n$, the competitive ratio with $n^{1+\delta}$ cells is $\Omega(1/\delta)$, and with $n^{1+o(1)}$ cells it is not bounded by any constant. For deterministic algorithms, which are the special case of a probability space with a single point, this is the bound of Azar, Panigrahi, and Vardi, with different constants.

The proof first finds a bad input of at most $n-2$ requests, and then pads it to $n$ requests. Without the padding, it shows more for the benchmark of \cref{thm:array}, which scores every prefix. Since the bad input has at most $n-2$ requests, all in $[0,1]$, the requests $0$ and $1$ can arrive after it. So if every prefix is compared with its own optimum, the bound holds even for algorithms that know in advance that the requests lie in $[0,1]$ and that $0$ and $1$ are among them, which fixes the optimum of the whole input. It does not hold if, in addition, only the final array is scored: on a line, $O(n\log^2n)$ cells then suffice for a constant ratio~\cite{APV26sorting}.

\begin{proof}
\emph{Layouts and gaps.} For an outcome $\omega$ and an input, the \emph{layout} is the list of occupied cells from left to right, together with their requests. Two consecutive occupied cells form a \emph{gap}, and the empty cells between them are its \emph{holes}. The length of a gap is the distance between its two requests, so the cost of a layout is the total length of its gaps. For an integer $h\ge1$ fixed below, a gap is \emph{large} if it has at least $h$ holes, and \emph{small} otherwise. Different gaps have different holes, and all cells have indices below $M=n^{1+1/(32c+3)}$, so every layout satisfies
\begin{equation}\label{eq:space-holes}
  h\cdot\#\{\text{large gaps}\}\le M.
\end{equation}

\emph{Parameters.} Let $k=\lfloor16c\rfloor+1$, $b=\lfloor n^{1/(2k)}\rfloor$, and $h=\lfloor b/4\rfloor$. We use only the following properties, which we verify at the end for large $n$:
\begin{equation}\label{eq:space-params}
  16c<k,\qquad 32c\le b,\qquad 4h\le b,\qquad 2(b^k+3)\le n,\qquad 16M<hn.
\end{equation}
Suppose, for a contradiction, that on every input of at most $n-2$ requests in $[0,1]$ the expected cost of $A$ is at most $c$ times the length of the path that visits the requests in increasing order, which is a shortest path.

\emph{The input.} The input consists of epochs $i=1,2,\dots$, and epoch $i$ works at the scale $D_i=4^{i-n-1}$. Consider an epoch at scale $D$, and let $R$ be the set of requests of the earlier epochs; we will see that they lie in $[0,D/4]$. For $j\ge1$, let $G_j$ be the grid of the $b^j+1$ points $D/2+l\,\Delta_j$, $l=0,\dots,b^j$, in $[D/2,D]$, where $\Delta_j=D/(2b^j)$. The grids are nested, $G_1\subseteq G_2\subseteq\cdots$. In \emph{stage} $j=1,2,\dots$ the epoch presents, in increasing order, the points of $G_j$ that it has not presented before, so that after stage $j$ it has presented exactly the points of $G_j$. Requests of the current epoch, that is, requests in $[D/2,D]$, are \emph{current}. A gap is \emph{current} if both of its requests are current, and \emph{mixed} if exactly one is. Let $\mathcal L_j$ be the (random) layout after stage $j$, and $\mathcal L_0$ the layout after $R$. The epoch ends after the first stage $j\le k$ at which the expected number of large current gaps of $\mathcal L_j$ is at least $b^j/2$; if there is no such stage, it ends after stage $k$. These expectations depend only on the input so far and on the distribution of $A$, so the whole input is determined in advance. New epochs are started as long as fewer than $n/2$ requests have been presented. The requests are distinct, since every stage presents only new points, and different epochs use disjoint intervals.

\emph{One epoch.} Fix an epoch at scale $D\le1$, whose earlier requests $R$ lie in $[0,D/4]$, and with $|R|+b^k+3\le n$. All inputs below have at most $n-2$ requests in $[0,1]$. Let $S_j$ and $N_j$ be the total length and the number of the small current gaps of $\mathcal L_j$, and write $\E$ for the expectation over $\omega$.

\emph{Step 1: few mixed gaps.} After stage $j$, all requests lie in $[0,D]$, so visiting them in increasing order costs at most $D$, and the expected cost of $\mathcal L_j$ is at most $cD$. A mixed gap joins a request in $[D/2,D]$ with a request in $[0,D/4]$, so its length is at least $D/4$. Hence $\mathcal L_j$ has at most $4c$ mixed gaps in expectation.

\emph{Step 2: many current gaps.} The layout $\mathcal L_j$ contains the $b^j+1$ current requests of the grid $G_j$, and each of them except the last one in the layout is the left request of a current gap or of a mixed gap. So $\mathcal L_j$ has at least $b^j$ gaps that are small current, large current, or mixed. In particular $N_j+\#\{\text{large current gaps of }\mathcal L_j\}+\#\{\text{mixed gaps of }\mathcal L_j\}\ge b^j$. On the other hand, $\mathcal L_{j-1}$ has at most $b^{j-1}+1$ current requests, so $N_{j-1}\le b^{j-1}$.

\emph{Step 3: small current gaps get longer.} Distinct points of $G_j$ are at distance at least $\Delta_j$, so every current gap of $\mathcal L_j$ has length at least $\Delta_j$. Let $(x,y)$ be a small current gap of $\mathcal L_{j-1}$. In $\mathcal L_j$ it is split by the new requests between its cells into a chain of current gaps, which are small, since they have fewer holes. The chain has at most $h$ gaps, because $(x,y)$ spans at most $h$ cells, and its total length is at least $d(x,y)$, by the triangle inequality. So the chain contributes at least $d(x,y)-h\Delta_j$ to $S_j-\Delta_jN_j$, the sum of $\text{length}-\Delta_j$ over the small current gaps of $\mathcal L_j$. All other terms of this sum are nonnegative. Hence, for every outcome,
\[
  S_j-\Delta_jN_j\ge S_{j-1}-h\,\Delta_j\,N_{j-1}.
\]
Suppose that $\mathcal L_j$ has fewer than $b^j/2$ large current gaps in expectation. Taking expectations and using Steps~1 and~2,
\[
  \E S_j\ge\E S_{j-1}-h\Delta_jb^{j-1}+\Delta_j\Bigl(b^j-\frac{b^j}2-4c\Bigr)\ge\E S_{j-1}-\frac D8+\frac D4-\frac D{16}=\E S_{j-1}+\frac D{16},
\]
since $\Delta_jb^j=D/2$, $h\Delta_jb^{j-1}\le D/8$ by $4h\le b$, and $4c\,\Delta_j\le D/16$ by $b^j\ge b\ge32c$. If this happened at every stage $j=1,\dots,k$, then $\E S_k\ge kD/16>cD$, which contradicts Step~1, since $S_k$ is at most the cost of $\mathcal L_k$. So the epoch ends at a stage $j^*\le k$ at which $\mathcal L_{j^*}$ has at least $b^{j^*}/2$ large current gaps in expectation.

\emph{Step 4: large gaps accumulate.} A large gap of $\mathcal L_0$ is either still a gap of $\mathcal L_{j^*}$, which is large and not current, or new requests were placed between its cells, and then the gap of $\mathcal L_{j^*}$ that begins at its left cell is mixed. Hence, for every outcome,
\[
  \#\{\text{large gaps of }\mathcal L_0\}\le\#\{\text{large gaps of }\mathcal L_{j^*}\}-\#\{\text{large current gaps of }\mathcal L_{j^*}\}+\#\{\text{mixed gaps of }\mathcal L_{j^*}\}.
\]
Taking expectations, with Step~1, the expected number of large gaps grows during the epoch by at least $b^{j^*}/2-4c\ge(b^{j^*}+1)/8$, where we used $b^{j^*}\ge32c$ and $c\ge1$. The epoch presents $b^{j^*}+1$ requests.

\emph{All epochs.} Let $X_i$ be the requests presented in the first $i$ epochs. By induction over the epochs, as long as $2|X_{i'}|<n$ for all $i'<i$, the requests of $X_i$ lie in $[0,D_i]$, and the expected number of large gaps of the layout after $X_i$ is at least $|X_i|/8$. Indeed, before epoch $i+1$ we have $i\le|X_i|<n/2$, so $D_{i+1}\le1$, the requests of $X_i$ lie in $[0,D_{i+1}/4]$, and $|X_i|+b^k+3\le n$ by~\eqref{eq:space-params}, so Steps~1--4 apply to epoch $i+1$. Every epoch presents at least one request, so there is a first $i_0$ with $2|X_{i_0}|\ge n$. Then the expected number of large gaps after $X_{i_0}$ is at least $n/16$, while~\eqref{eq:space-holes} bounds it by $M/h$. This contradicts $16M<hn$. Since the assumption of competitiveness was used only for the inputs $X_i$ followed by some stages of the next epoch, one of these inputs, say $X$, has expected cost more than $c$ times its optimum.

\emph{Padding.} The input $X$ has at most $n-2$ distinct requests in $[0,1]$. Let $\ell$ and $u$ be its smallest and largest request, so that its optimum is $u-\ell$. Since the expected cost on $X$ is positive, $\ell<u$. Add $n-|X|$ further requests in the open interval $(\ell,u)$, distinct from each other and from the requests of $X$. This does not change the optimum. For every outcome, the requests of $X$ keep their cells, and every new request is written into an empty cell, which by the triangle inequality does not decrease the length of the path through the occupied cells. So on the padded input, which has $n$ distinct requests in $[0,1]$, the expected cost of the final array is still more than $c$ times the optimum.

\emph{The parameters.} Let $\alpha=1/(32c+3)$ and $\beta=1/(2k)$. Since $2k\le32c+2$, we have $\alpha<\beta$, so for large $n$ we have $n^\beta\ge32c+1$, $n^{\beta-\alpha}\ge128$, and $n\ge16$. Then $b\ge32c$, and $b^k\le\sqrt n$ with $\sqrt n\ge4$, so $2(b^k+3)\le n$. Finally $4h+3\ge b>n^\beta-1\ge128\,n^\alpha-1$, so $h>16\,n^\alpha$, and $16M=16\,n^\alpha\cdot n<hn$. The other properties in~\eqref{eq:space-params} are clear.
\end{proof}

\section{Concluding remarks and open problems}
\label{sec:conclusion}

We have shown that online metric TSP admits a deterministic constant-competitive algorithm. The algorithm is simple. It builds a cover tree, lays it out from left to right with children placed by their birth levels, and decides sides with a three-point distance comparison. The analysis compares the tour with the geometry of an optimal tour viewed as a curve. Using the algorithm as a guide, a constant competitive ratio is also possible in an array with $n^{1+\delta}$ cells, and the geometric part of the analysis, at every precision, proves the conjecture of David and Schul. Several questions remain.

\paragraph{The optimal competitive ratio.}
Our constant is astronomically large, and we made no attempt to reduce it. A different analysis, or a different algorithm, may give a small constant. In the other direction, no algorithm is better than $2$-competitive, even with randomization (\cref{thm:lower}). What is the optimal competitive ratio of online metric TSP? Can randomized algorithms achieve a better constant than deterministic ones? With an amortized constant number of edge exchanges per arrival, every ratio larger than $2$ is possible~\cite[Theorem~5.6]{MSVW16}. Can a constant number of exchanges per arrival give a ratio below~$2$? For spanning trees, it cannot~\cite[Proposition~4.1]{MSVW16}.

\paragraph{Space.}
By \cref{thm:array}, $n^{1+\delta}$ cells suffice for a constant competitive ratio, for every fixed $\delta>0$, and by the lower bound of Azar, Panigrahi, and Vardi~\cite{APV26tsp} and its randomized version (\cref{thm:space-lower}), $n^{1+o(1)}$ cells do not suffice. Our constant $C_\delta=\exp(O(1/\delta^2))$ is far from the lower bound of order $1/\delta$; what is the right dependence on $\delta$? If the two endpoints of the range are present from the start, so that the optimum is known, and only the final array is scored, then $O(n\log^2n)$ cells suffice on a line~\cite{APV26sorting}. Do $n(\log n)^{O(1)}$ cells suffice in general metric spaces when the optimum is known?

\paragraph{Simpler proofs and special metrics.}
Our analysis needs a coarse version of the analyst's traveling salesman theorem in general metric spaces, a tracking of chart orientations through the hierarchy, and a credit argument for mistakes. A simpler proof, perhaps for special classes of metrics such as the Euclidean plane, would be very interesting, and might give insight into the right constant.

\paragraph{Metric geometry.}
The proof of \cref{thm:ds} replaces the uses of the doubling assumption by a packing argument along a curve, in which crowds of separated points are paid for by drops of the Hausdorff measure of the curve at different scales (\cref{lem:enlargement,lem:shifted-packing}). It would be interesting to know whether this approach gives other results on rectifiability in general metric spaces without doubling assumptions.

\paragraph{Other problems.}
Online metric TSP is a problem with minimal recourse: each arrival removes one edge and adds two. \Cref{cor:steiner} transfers this to Steiner trees. The ideas used here, namely a hierarchical layout whose decisions agree with the local geometry of an optimal solution, together with an amortized analysis based on the flatness of that solution, might be useful for other online problems in which a solution is maintained under small changes.

\bibliographystyle{alpha}
\bibliography{online-tsp}

\appendix
\crefalias{section}{appendix}

\section{Formal verification}
\label{sec:lean}

We formalized the algorithms and the complete proofs of all results of this paper in Lean~4~\cite{MU21}, using the Mathlib library~\cite{Mathlib20}. The formalization is available at \url{https://github.com/dj3500/online-tsp-lean}. Its development consists of about $31{,}700$ lines in $119$ files, and it builds with Lean v4.35.0 and the corresponding release of Mathlib. The proofs in this paper follow the formal proofs closely, including all constants. This appendix summarizes the formalization; the README of the repository lists the corresponding Lean declarations for every theorem, proposition, lemma, and corollary of this paper, and for the mathematical claims in its remarks.

\paragraph{The statements.}
The file \texttt{Challenge.lean} states our main results using only definitions from Mathlib, so that the statements can be audited without reading the development. An online algorithm is modeled as a single function $A$, defined uniformly for all metric spaces, that maps the list $xs$ of requests received so far, in order of arrival, to the current tour, or to the current contents of the array as a list of pairs of a cell and a request.
\begin{itemize}[leftmargin=*]
\item \lean{OnlineTSP.exists_constant_competitive_online_tsp} is \cref{thm:main}. It asserts that there are a constant $C$ with $0<C<5\cdot10^{24}$ and a function $A$ with the following properties. For every list $xs$ and point $x$ there are lists $l,r$ with $A(xs)=l\,r$ and $A(xs\,x)=l\,x\,r$ (legal insertions). $A(xs)$ is a permutation of $xs$. If a map preserves the distances between the points of $xs$, then it maps $A(xs)$ to the tour of the image of $xs$ (only distances are used). The cyclic length of $A(xs)$ is at most $C$ times the cyclic length of every permutation of $xs$.
\item \lean{OnlineTSP.exists_competitive_online_array} is \cref{thm:array}. For every $\delta>0$ there are a constant $C_\delta$ and, for every number $n$ of requests, a function $A$ in the array model, such that every arrival writes the new request into one cell that was empty, all cells are smaller than $\lfloor n^{1+\delta}\rfloor$, only distances are used, and after each of the first $n$ arrivals, the path through the requests in the order of their cells is at most $C_\delta$ times as long as every path through the requests.
\item \lean{OnlineTSP.david_schul_without_doubling} is \cref{thm:ds}, for every metric space whose underlying set is connected or empty, with closed balls, the one-dimensional Hausdorff measure of Mathlib, and the sum taken in $[0,\infty]$. The constant is chosen before the space.
\item \lean{OnlineTSP.randomized_lower_bound} and \lean{OnlineTSP.no_randomized_competitive_below_two} are \cref{thm:lower}. A randomized algorithm is a probability space $(\Omega,\mu)$ together with an online algorithm $A_\omega$ as in \cref{thm:main} for every $\omega\in\Omega$, such that the length of every tour is a measurable function of $\omega$.
\item \lean{OnlineTSP.randomized_array_space_lower_bound} is \cref{thm:space-lower}, for randomized algorithms in the array model whose contents are measurable functions of $\omega$.
\end{itemize}
The file \texttt{Solution.lean} proves these statements, and Lean's comparator tool (\texttt{lake comparator}) checks that the proofs establish exactly the statements in \texttt{Challenge.lean}, using only the standard axioms of Lean (propositional extensionality, the axiom of choice, and the soundness of quotients). The development contains no unproven statements. All geometric lemmas are proved inside it; they are not hypotheses of the theorems.

\paragraph{Running times.}
The development also proves our bounds on running times, for implementations that are shown to return exactly the same outputs. For the algorithm of \cref{thm:main}, an implementation with exact rational arithmetic uses at most $5000\,(t^3+t\,B^4)$ bit operations for the $t$-th request in the schoolbook cost model, if $B$ bounds the bit lengths of the distances between the first $t$ requests, and an implementation in the unit-cost model of \cref{sec:implementation} uses at most $58t$ operations. For the algorithm of \cref{thm:array} and fixed $\delta$, the number of bit operations over all $n$ arrivals is at most an explicit polynomial in $n$ and $B$, and $C_\delta\le e^{144/\delta^2}$ for $\delta\le1$. In all cases the number of operations is a count that the formalization defines step by step along the implementation, with distances obtained from an oracle; it is not derived from an operational semantics of Lean.

\paragraph{What is not formalized.}
The formalization covers every result of this paper and every mathematical claim made in its remarks. Not formalized are only the figures, the examples that illustrate the algorithm and the analysis, the informal explanations of the ideas, and the discussion of related work, including the comparisons of our results with those of other papers.

\paragraph{Differences in presentation.}
The formal proof of \cref{thm:main} defines the tour order by the keys of \cref{sec:alg-desc}. Instead of the metric graph of \cref{lem:tour-curve}, it maps the requests $S$ into the space $\R^S$ with the maximum norm, by the isometric embedding $x\mapsto(d(x,z))_{z\in S}$ of Fr\'echet~\cite{Fre10}, and realizes the tour edge between consecutive points $a,b$ by the curve $u\mapsto(\min\{d(a,z)+u,\,d(b,z)+d(a,b)-u\})_{z\in S}$ for $u\in[0,d(a,b)]$. This realization has the three properties of \cref{lem:tour-curve}, which are the only properties of the curve that the analysis uses. The quantities $\Hc_s$ and $\Lc_s$ are formalized in equivalent ways. The README describes these and some smaller differences in more detail. \Cref{tab:lean} lists the Lean declarations for our main results.

\begin{table}[tp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Result in this paper & Lean declaration(s) \\
\midrule
\Cref{thm:main} & \lean{OnlineTSP.exists_constant_competitive_online_tsp}; with running times: \lean{deterministic_online_metric_tsp}, \lean{deterministic_online_metric_tsp_unit_cost}, \lean{arrivalCells_polynomial}; path version: \lean{deterministic_online_metric_tsp_path} \\
\Cref{thm:array} & \lean{OnlineTSP.exists_competitive_online_array}; with running time: \lean{Extension.polynomial_array_online_tsp} \\
\Cref{cor:steiner} & \lean{online_steiner_tree_one_swap} \\
\Cref{thm:ds} & \lean{OnlineTSP.david_schul_without_doubling}; \lean{Extension.david_schul_explicit} \\
\Cref{thm:exceptional} (exceptional sites) & \lean{OfflineTour.nonregular_separated_weight} \\
\Cref{prop:order} (order preservation) & \lean{three_paths_order} \\
\Cref{thm:mistakes} (mistake budget) & \lean{SelectedMarks.weight_le} \\
\Cref{thm:distinct} & \lean{Runs.competitive} \\
\Cref{thm:precision} (every precision) & \lean{Extension.chart_failure_weight_variable} \\
\Cref{cor:alpha,cor:ellinfty} & \lean{Extension.bilateral_flatness_without_doubling}, \lean{Extension.ell_infty_nets_without_doubling} \\
\Cref{prop:lower-det} & \lean{LowerBound.no_deterministic_competitive_below_five_fourths} \\
\Cref{thm:lower} & \lean{OnlineTSP.randomized_lower_bound}, \lean{OnlineTSP.no_randomized_competitive_below_two} \\
\Cref{thm:space-lower} & \lean{OnlineTSP.randomized_array_space_lower_bound}; the remark on a known optimum: \lean{LowerBound.randomized_array_space_lower_bound_known_optimum} \\
\bottomrule
\end{tabular}
\caption{Lean declarations for the main results. Names without the prefix \texttt{OnlineTSP} are in the namespace \texttt{DeterministicInsertion}. The README of the repository lists the declarations for all other results.}
\label{tab:lean}
\end{table}

\end{document}